\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Liouville cancellation on quadratic values selected by their divisors},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\HH}{\mathcal H}
\newcommand{\OO}{\mathcal O}
\newcommand{\NN}{\mathrm N}
\newcommand{\PP}{\mathcal P}
\newcommand{\ra}{\mathfrak a}
\newcommand{\rb}{\mathfrak b}
\newcommand{\rd}{\mathfrak d}
\newcommand{\rp}{\mathfrak p}
\newcommand{\rr}{\mathfrak r}
\newcommand{\rv}{\mathfrak v}
\newcommand{\EE}{\mathbb E}
\newcommand{\prob}{\mathbb P}
\newcommand{\prim}{\mathrm{prim}}
\newcommand{\field}{\mathbb K}
\newcommand{\cP}{\mathcal P}
\newcommand{\cD}{\mathcal D}
\newcommand{\cL}{\mathcal L}
\newcommand{\cI}{\mathcal I}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cS}{\mathcal S}
\newcommand{\cR}{\mathcal R}
\newcommand{\cT}{\mathcal T}
\newcommand{\SL}{\operatorname{SL}_2}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cM}{\mathcal M}
\newcommand{\wz}{\omega_0}
\newcommand{\ws}{\omega_*}
\newcommand{\Bf}{\mathsf B}
\newcommand{\ang}{\vartheta}
\begin{document}
\begin{center}
{\LARGE\bfseries Liouville cancellation on quadratic values\\[3pt]
selected by their divisors\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
We study the signs of the Liouville function at $n^2+1$.
Keep $n\ge3$ if $n^2+1$ has a divisor $r$ with
$n/2<r\le n$ and at most $\frac12\log\log n$ distinct
prime factors. We prove that each sign has limiting
frequency $1/2$ on the retained arguments, counted once.
The result holds for every fixed integral quadratic
irreducible over the rationals with positive leading
coefficient. For every fixed $\alpha>0$ the sign
ratio persists if all prime factors are required to be
at most $n^\alpha$. For each sign we obtain at least
$X/(\log X)^{0.088753}$ arguments in $(X,2X]$ satisfying
this smoothness condition for all sufficiently large $X$.
We use a second selection for this bound. Both sets have
density zero. The lower bound also holds for each
M\"obius sign if no prime square divides every value. Before
imposing smoothness, the prime factor sizes have a limit
given by two independent Poisson--Dirichlet lists.
The number of prime factors admits a translated Poisson
approximation in total variation, even after grouping
by the exact largest prime factor.

We first sum on progressions through roots of the quadratic.
In the second moment we redistribute primes between two
quotients. This allows us to average out a congruence on
two primitive vectors and use cancellation in narrow sectors
of a quadratic field. To remove multiplicities we show that,
apart from a small exceptional set, competing divisors
differ only at small primes. Removing one prime of the divisor lets us
pass from long progressions to divisors of size comparable to $n$.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.10em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
{\small\tableofcontents}
\clearpage
\section{A sign test on a set of distinct arguments}\label{sec:values}

For a positive integer $m$ let $\omega(m)$ count its distinct
prime divisors and let $\Omega(m)$ count them with multiplicity.
Write $\lambda(m)=(-1)^{\Omega(m)}$ and $\mu(m)=\lambda(m)$
on squarefree integers, $\mu(m)=0$ otherwise.
Consider the fixed set
\begin{equation}\label{eq:opening}
 \cA=\{n\ge3:\ \exists\, r\mid n^2+1,\quad
          n/2<r\le n,\quad \omega(r)\le\tfrac12\log\log n\}.
\end{equation}
The quotient $(n^2+1)/r$ is unrestricted. Our first result is
\begin{align}
 |\cA\cap[1,X]|&\asymp \frac{X}{(\log X)^{(1-\log 2)/2}\sqrt{\log\log X}},
                 \nonumber\\
 \#\{n\le X:n\in\cA,\ \lambda(n^2+1)=1\}
              &=\left(\tfrac12+o(1)\right)|\cA\cap[1,X]| .
                                                \label{eq:opening2}
\end{align}
On the squarefree part too the two signs are asymptotically
equally frequent. An argument with three eligible divisors
counts once here. A sum over roots modulo $r$ would count
its sign three times.

Throughout the paper let
\begin{equation}\label{eq:poly}
 P(n)=A n^2+B n+C\in\Z[n],\quad A>0,\quad
          \Delta=B^2-4AC\text{ not a square}.
\end{equation}
The coefficients are fixed and need not be coprime. We omit
the finitely many positive arguments with $P(n)\le0$.
Put $L=\log X$, $\ell=\log L$, using natural logarithms, and
\[
  I(x)=1-x+x\log x,\qquad
  \HH(u,v)=(u+v)\log(u+v)-u\log u-v\log v.
\]
Write $\cA(P,v)$ for \eqref{eq:opening} with $P(n)$
in place of $n^2+1$ and $v\log\log n$ in the bound on
$\omega(r)$.

\begin{thm}\label{th:fixed}
Assume \eqref{eq:poly}, $0<v<1$, $I(v)<2\log 2-1$ and
$\HH(1,v)<1$. Write $A_v(X)=|\cA(P,v)\cap[1,X]|$.
Then for every fixed periodic $l$,
\begin{equation}\label{eq:fixedset}
 A_v(X)\asymp \frac{X}{L^{I(v)}\sqrt\ell},\qquad
     \sum_{\substack{n\le X\\n\in\cA(P,v)}}l(n) f(P(n))
              =o(A_v(X))\quad(f=\lambda,\mu).
\end{equation}
The proportion of squarefree values on this set has a
limit, positive if no prime square divides every value
of $P$. The theorem also holds with the equality
$\omega(r)=\lfloor v\log\log n\rfloor$.
\end{thm}

For $v=1/2$, $\HH(1,v)=0.95477\ldots$ and
$I(v)=0.15342\ldots$, giving \eqref{eq:opening2}. Both the count and the
squarefree proportion will be expressed in terms of
local probabilities in Section~\ref{sec:following}.
The difficulty with a divisor comparable to $n$ is that
there may be only one term to sum for a given root.
We first lower the divisor by a small power of $\log X$
to obtain cancellation over roots. Theorem~\ref{th:fixed}
will follow by taking out one prime factor and averaging
over the possible choices.

\subsect{The choice of factors}
Fix $0<s<t$, write $J=(sX,tX]$, and take $X$ large
enough that $P$ is positive on $J$.
Our two choices of factors are specified by
\begin{equation}\label{eq:margins}
 0<v<u\le1,\qquad I(u)<\beta<2u\log 2-1-I(v).
\end{equation}
Take
\begin{equation}\label{eq:params}
  K=L^\beta,\quad Y_0=X/K,\quad Y=XK,\quad T=L/\ell^4,
  \qquad \ws(d)=\#\{p\mid d:\log p\le T\}.
\end{equation}
Here and below $p$ denotes a rational prime. An \emph{incidence}
is a pair $(n,r)$ with $n\in J$, $Y_0<r\le 2Y_0$ and $r\mid P(n)$.
Write $d=P(n)/r$. Choose integers
\[
             i=v\ell+O(1),\qquad j=u\log T+O(1)\quad(u<1).
\]
Require either $\omega(r)=i$ or $\omega(r)\le i$ and, if $u<1$,
require also $\ws(d)=j$. For $u=1$ there is no condition on $d$.
Denote by $\cB_X$ the set of arguments with at least one such
incidence. The symbols
\begin{equation}\label{eq:scale}
 \Pi_a(z)=\frac{(\log z)^a}{z\,a!},\qquad
 p_*=\begin{cases}\Pi_j(T)&u<1,\\1&u=1,\end{cases}
          \qquad \cM=X\Pi_i(L)p_*
\end{equation}
refer to a Poisson mass and the resulting scale of the count.
They retain the effect of integer rounding.

\begin{thm}\label{th:main}
Assume \eqref{eq:poly} and \eqref{eq:margins}, and suppose
\begin{equation}\label{eq:entropy}
                              \HH(u,v)<1 .
\end{equation}
For either choice of condition on $\omega(r)$ there is a constant
$c>0$ such that
\begin{equation}\label{eq:main}
 |\cB_X|\sim (t-s)c\,\cM,\qquad
 \sum_{n\in\cB_X} l(n) f(P(n))=o(\cM)
                  \quad(f=\lambda,\mu)
\end{equation}
for every fixed periodic function $l$ on the integers.
If no prime square divides every value of $P$, the same result
holds on restricting $\cB_X$ to $n$ with $P(n)$ squarefree,
with its own positive constant. The constants are given
in Section~\ref{sec:single}.
\end{thm}

Here we can even keep a record of all eligible divisors
of $P(n)$ together with $n$ modulo each of them.
Theorem~\ref{th:record} gives cancellation after multiplying
by any bounded function of this record, uniformly over
functions of modulus at most one. This additional conclusion
is specific to these lower windows. For example, on
$(X,2X]$ a root at a divisor larger than $X$ would already
determine $n$.

For $u=1$, Stirling's formula gives
$\cM\asymp X L^{-I(v)}\ell^{-1/2}$.
For $(v,\beta)=(1/2,1/5)$ we get the order of magnitude
in \eqref{eq:opening2} with a lower window of divisors.
One can take $v=0.5422$ at the same $\beta$, with $I(v)<0.12591$.
For $u<1$ we have instead
\[
       \cM\asymp X L^{-I(u)-I(v)}\ell^{4I(u)-1}.
\]
An example near the intersection of the three strict bounds is
\begin{equation}\label{eq:example}
        (u,v,\beta)=(0.78537,0.66459,0.0248849).
\end{equation}
Here $I(u)=0.024884345\ldots$, the upper bound on $\beta$
is $0.024885487\ldots$, $\HH(u,v)=0.999999434\ldots$ and
$I(u)+I(v)=0.088752860\ldots$. This gives the size
asserted in the abstract. The cutoff in $\ws$ leaves the
large primes of $d$ free. Counting \emph{all} primes of
both factors by equalities would specify the Liouville sign
on the squarefree part.

\subsect{Averages over roots}
Write
\[
 \cR(r)=\{a\bmod r:P(a)\equiv0\bmod r\},\qquad
 \rho(r)=|\cR(r)|,\qquad
 H_j(d)=\begin{cases}\ind_{\ws(d)=j}&u<1,\\1&u=1.\end{cases}
\]
The following result needs no assumption \eqref{eq:entropy}.

\begin{thm}\label{th:root}
Assume \eqref{eq:poly} and \eqref{eq:margins}. Fix $0<c_1<c_2$.
For any fixed periodic function $l$ of the three integer variables
and $f=\lambda$ or $\mu$,
\begin{equation}\label{eq:root}
 \sum_{\substack{c_1Y_0<r\le c_2Y_0\\\omega(r)=i}}
 \sum_{a\in\cR(r)}
 \abs{\sum_{\substack{n\in J\\n\equiv a\bmod r}}
           l(n,r,d) H_j(d) f(P(n))}=o(\cM).
\end{equation}
Without the sign and with $l=1$, the sum is asymptotic to
a positive constant times $\cM$. The same conclusions hold for
$\omega(r)\le i$.
\end{thm}

With no restriction on the prime factors, we can take progressions
of arbitrarily slowly growing length.

\begin{thm}\label{th:plain}
Assume \eqref{eq:poly}. Let $K\to\infty$ with
$K\le L^{\beta_0}$ for some fixed $0<\beta_0<2\log2-1$.
Use $Y_0=X/K$, and fix $0<c_1<c_2$. With $f,l$ as
in Theorem~\ref{th:root},
\begin{equation}\label{eq:plain}
 \sum_{c_1Y_0<r\le c_2Y_0}\sum_{a\in\cR(r)}
 \max_{\mathcal I\subset J}
 \abs{\sum_{\substack{n\in\mathcal I\\n\equiv a\bmod r}}
          l(n,r,d) f(P(n))}=o(X),
\end{equation}
where $\mathcal I$ ranges over intervals.
The number of incidences on $J$ in this range of $r$ is
asymptotic to $C_P(t-s)X\log(c_2/c_1)$ with $C_P>0$.
\end{thm}

In particular the inner maximum in \eqref{eq:plain} is $o(K)$
outside $o(X/K)$ pairs $(r,a)$. The average has absolute
values \emph{inside} the sum over roots. The weight of an
individual $n$ in the corresponding unsigned count can be large.
Polynomial Chowla would give
$\sum_{n\le X}\lambda(P(n))=o(X)$, omitting initial nonpositive
values. All the selections in Theorem~\ref{th:main} have density
zero, and none of our results gives this unrestricted estimate.

\subsect{An upper bound on every prime factor}
Write $P^+(m)$ for the largest prime factor of $m>1$
and put $P^+(1)=1$. For example, take just the $n$ in
\eqref{eq:opening} for which $P^+(n^2+1)\le n^{1/10}$.
We still get a positive proportion of the set in
\eqref{eq:opening}, with the same limiting sign ratio.

\begin{thm}\label{th:smooth}
Fix $\alpha>0$. In Theorems~\ref{th:fixed} and
\ref{th:main} one may impose the further condition
\begin{equation}\label{eq:smooth}
                       P^+(P(n))\le n^\alpha .
\end{equation}
The counts, both unrestricted by squares and restricted
to squarefree values, are multiplied in the limit by
$R_v(\alpha)R_1(\alpha)>0$ as defined in \eqref{eq:R},
with $u=1$ in the setting of Theorem~\ref{th:fixed}.
More precisely each restricted count is this multiple
of the original count plus $o(A_v(X))$ or $o(\cM)$,
respectively. The signed estimates hold also on these
sets, including the estimate with the list of roots
in Theorem~\ref{th:record} in the second setting.
\end{thm}

\begin{cor}\label{cor:smooth}
Assume \eqref{eq:poly}. For each fixed $\alpha>0$,
each $\epsilon=\pm1$ and all sufficiently large $X$,
\begin{equation}\label{eq:lower}
 \#\{X<n\le2X:f(P(n))=\epsilon,\quad P^+(P(n))\le n^\alpha\}
                       \ \ge\ \frac{X}{(\log X)^{0.088753}}
\end{equation}
for $f=\lambda$, and for $f=\mu$ if no prime square
divides every value of $P$.
\end{cor}

\begin{proof}
Use \eqref{eq:example} with $s=1$, $t=2$, restricting
to squarefree values for M\"obius. At either sign we
get a positive constant times $\cM$ asymptotically.
Here $I(u)+I(v)<0.088753$ strictly, so the resulting
power of $L$ absorbs the factor $\ell^{4I(u)-1}$ and
any fixed constant.
\end{proof}

The proportion of signs among \emph{all} the arguments
satisfying \eqref{eq:smooth} remains undetermined.

\subsect{An exact prime factor}
Let $p_j(m)$ be the prime factor of rank $j$ in
decreasing order with multiplicities, or $1$ after
the list ends. For $w>0$ denote by $\mathrm{PD}(w)$
the Poisson--Dirichlet law obtained by ranking
\begin{equation}\label{eq:PD}
                  1-U_1,\quad U_1(1-U_2),\quad
                    U_1 U_2(1-U_3),\quad\ldots
\end{equation}
in decreasing order. Here the $U_i$ are independent
with $\prob(U_i\le x)=x^w$ for $0\le x\le1$.

\begin{thm}\label{th:ranks}
Let $\mathcal E$ be the set counted in
Theorem~\ref{th:fixed} on $[1,X]$ or in
Theorem~\ref{th:main} on $J$, under the respective hypotheses.
It may also be restricted to squarefree values if no
prime square divides every value. For a uniform $n$
in $\mathcal E$, the list
\[
                        (\log p_j(P(n))/L)_{j\ge1}
\]
converges in distribution in $\ell^1$ to the decreasing
rearrangement of the union of two independent lists of
laws $\mathrm{PD}(v)$ and $\mathrm{PD}(1)$, retaining
multiplicities. Jointly the Liouville sign tends to an
independent fair sign. For each fixed $j\ge1$, fixed
periodic $l$ and $f=\lambda$ or $\mu$,
\begin{equation}\label{eq:exactrank}
     \sum_{p\ \mathrm{prime}}
       \abs{\sum_{\substack{n\in\mathcal E\\p_j(P(n))=p}}
                     l(n) f(P(n))}=o(|\mathcal E|).
\end{equation}
\end{thm}

Thus a rule given the \emph{exact} largest prime factor
can predict the Liouville sign on $\mathcal E$ with
success probability at most $1/2+o(1)$. The estimate
averages over the prime, and the rank must be fixed in
advance. Knowing the list of all exact factors would of
course determine the sign.

\subsect{The complete number of prime factors}
In fact the complete count, including its parity,
has a simple approximation. Write $\pi_X$ for the
probability mass function of
\begin{equation}\label{eq:translate}
  \begin{cases}
     i+\mathrm{Pois}(\ell) & (u=1),\\
     i+j+\mathrm{Pois}(4\log\ell) & (u<1),
  \end{cases}
\end{equation}
where $\mathrm{Pois}(a)$ denotes a Poisson variable of
mean $a$. In Theorem~\ref{th:fixed} use $u=1$ and
$i=\lfloor v\ell\rfloor$.

\begin{thm}\label{th:poisson}
Let $\mathcal E$ be as in Theorem~\ref{th:ranks}.
We may further impose \eqref{eq:smooth} for any fixed
$\alpha>0$. Take $D=\Omega$ or $\omega$, and let $\mathcal W_X(n)$
be $p_h(P(n))$ for any fixed $h\ge1$. In the setting of
Theorem~\ref{th:main} we may instead take for $\mathcal W_X(n)$
the entire list of eligible roots \eqref{eq:record}.
These are two separate choices of observation.
For every fixed periodic $l$,
\begin{equation}\label{eq:countobs}
  \sum_{k\ge0}\sum_o
     \abs{\sum_{\substack{n\in\mathcal E\\\mathcal W_X(n)=o}} l(n)
                   \big(\ind_{D(P(n))=k}-\pi_X(k)\big)}
                                 =o(|\mathcal E|).
\end{equation}
\end{thm}

For $l=1$ this says that in total variation the joint
law of the count and the observation is within $o(1)$ of
the product of $\pi_X$ and the actual law of the observation.
For example on \eqref{eq:opening}, $\Omega(n^2+1)$
has a normal limit after centring at $3\ell/2$ and
dividing by $\sqrt\ell$, by the normal limit for a Poisson
variable. In \eqref{eq:example} the two counts already
determine most of $\Omega$. The remaining fluctuations
have a normal limit about $i+j+4\log\ell$ on the much
smaller scale $2\sqrt{\log\ell}$.

In both cases the residues of the count modulo any fixed
integer $m\ge2$ are asymptotically uniform even after
the grouping in \eqref{eq:countobs}. More generally one
can take $m=o(\sqrt\ell)$ if $u=1$ and
$m=o(\sqrt{\log\ell})$ otherwise. Indeed adding an
independent uniform integer in $[0,m)$ produces a
uniform residue and costs $o(1)$ in total variation
by \eqref{eq:poisTV}. These are separate assertions for
$\Omega$ and $\omega$. On squarefree values the two
counts agree.

\subsect{Related work}
Cassaigne, Ferenczi, Mauduit, Rivat and S\'ark\"ozy
\cite[Conjectures 1 and 2, p.~349]{CFMRS} distinguish
infinitude of the signs at polynomial arguments from
equidistribution. For constructions for quadratics see
Borwein, Choi and Ganguli \cite[Theorems 2.2--2.4]{BCG},
Srinivasan \cite{Sri} and Ter\"av\"ainen
\cite[Theorem 2.3]{Ter}, the last also treating products
of distinct translates of $n^2+1$. Wang \cite[Theorem 4.1]{Wang}
prescribes a sign with small prime divisors by negative Pell
equations. Lin \cite[Theorem 1 and Section 6]{Lin} studies
pairs sharing a root for $n^2+1$, with restrictions on the
other two factors involving primes and almost primes.
For the spacing of normalised roots of
$x^2\equiv D\bmod m$ with $D>1$ squarefree see Marklof
and Welsh \cite[Theorems 1.1 and 1.2]{MW} and Krishnan
\cite[Theorem 1]{Kri}. The former take $D\not\equiv1\bmod4$,
as does \cite[Theorem 2]{Kri} for joint statistics
with angles in a fixed narrow class. Our averages follow successive
lifts of a single root and test a sign on the polynomial value.

For cancellation with varying coefficients see Browning,
Sofos and Ter\"av\"ainen \cite[Theorem 1.5]{BST}.
Wilson \cite[Theorem 1.2]{Wilson} studies higher moments
for random polynomials. Grimmelt, Merikoski, Pandey and Pascadi
\cite[Theorem 1.3]{GMPP} study $\mu(n^2+h)$ on average
over $h$ up to a power close to $1/2$ of the height of
the values. Here we fix all coefficients and select arguments
by a condition on the factorisation of $P(n)$.

In \cite[Theorem 1.1]{Quad} we obtained a positive lower
density for each sign for \eqref{eq:poly}. That argument
constructs four values whose product has negative sign.
The present method gives an asymptotic sign ratio on smaller
sets. A separate result, \cite[Theorem 1.2]{Quad}, combined
with Ford \cite[Theorem 1(v)]{Ford}, gives order
$XL^{-\delta}\ell^{-3/2}$, $\delta=1-(1+\log\log2)/\log2
=0.086071\ldots$, for the number of $n\in J$ with any
divisor in $(Y_0,2Y_0]$ in our ranges. See also Ford and
Qian \cite[Theorem 1 and the conjecture after Corollary 2]{FQ}
for the comparison with integers. For a Poisson--Dirichlet
approximation to the count for ordinary integers with a
divisor in $(y,z)$ see Haddad \cite[Theorem 1]{Haddad},
giving an asymptotic when $z/y\to\infty$.
The example
\eqref{eq:example} comes close in the exponent of $L$, but
still concerns a vanishing proportion of those arguments.
We include the matrix count of \cite[Lemma 2.1]{Quad}
at the scales needed here, and develop the angular
argument of \cite[Sections 3--7]{Farey} with prime factor conditions.

\subsect{Smooth values}
For the unrestricted smoothness problem Martin
\cite[(1.4) and Theorem 1.1]{Martin} gives a prediction
and a conditional result in part of the range.
Dartyge, Martin and Tenenbaum \cite[Theorem 1.1]{DMT}
prove a positive-proportion result for general polynomials,
giving the bound $X^{1+\epsilon}$ on prime factors for
irreducible quadratics on $[1,X]$. See Mounier
\cite[Theorems 1.6 and 1.8]{Mounier} for explicit lower
bounds. For $n^2+1$, following Dartyge \cite{Dartyge}
and his earlier work \cite{Harman08}, Harman
\cite{Harman} obtains a linear lower bound at exponent
$0.567$. For the corresponding question with general
quadratics and threshold $n$ see also
\cite[Proposition 2.10 and end of Section 6]{Ter}.
These lower bounds concern counts without a sign condition.
For \emph{every} exponent $\alpha>0$, Bober, Fretwell,
Martin and Wooley \cite[Corollary 1.2]{BFMW} prove
infinitude for all quadratics by polynomial composition.

A related problem occurs in Del Gobbo \cite[Theorem 1]{DG}.
For $\mu(n^2+1)=1$, with at least four distinct primes
and all of them below $n$, he gives an elementary
construction with lower bound of order $\sqrt X$.
For comparison, one can already deduce a linear lower
bound for both signs under \eqref{eq:smooth} for some
$\alpha<1$ from the proof of \cite[Theorem 1.1]{Quad}.
Here are the details. In the notation of (5.4)--(5.6)
and Sections 9, 11 and 16 of that paper, every output
of the four-argument construction has one of the forms
$D_i r_i,E_i r_i$, where
\[
  D_i,E_i\asymp KX,\qquad r_i\asymp X/K,\qquad
             X^{\theta_0}\le K\le X^{2\theta_0}
\]
up to fixed factors in the choice of height.
The exchange (9.3) leaves $p_i\mid D_i$ and $q_i\mid E_i$
with $q_i$ between powers of exponents $a_i,b_i$
and $p_i=q_i K X^{o(1)}$, where
$1000\theta_0<a_i<b_i<10^{-5}$. Thus $r_i,p_i,q_i,D_i/p_i$
and $E_i/q_i$ are all $O(X^{1-\theta_0})$. The removal
of squares for M\"obius retains this property. On $(X,2X]$
take $\alpha=1-\theta_0/2$. Requiring also four distinct
primes costs $o(X)$ by the second moment of the number
of primes up to $X^{1/5}$ dividing $P(n)$, of mean
$\ell+O_P(1)$ and variance $O_P(\ell)$ by counting roots
and applying the Chinese remainder theorem in pairs.
In \eqref{eq:lower} we allow arbitrarily small fixed
$\alpha$, at the cost of a power of $\log X$.

\subsect{Ranked prime factors}
For uniform integers the limiting law is due to
Billingsley \cite{Bill}. Arratia, Kochman and Miller
\cite[Theorem 4]{AKM} obtain $\mathrm{PD}(v)$ for the
distinct prime divisors of integers with a prescribed
number of distinct prime factors asymptotic to $v\ell$.
For multiplicative weights see Elboim and Gorodetsky
\cite[Theorem 1.1]{EG}. For the harmonic law see also
Bernal, Flores and Jaramillo \cite[Theorem 2.1 and
Lemma 3.3]{BFJ}. Bharadwaj and Rodgers
\cite[Proposition 3, Theorem 7 and Lemma 8]{BR}
prove convergence at level of distribution one for
well-distributed sequences and obtain correlations
on restricted supports at lower levels. They discuss
the case of irreducible polynomials on p.~6 of their
preprint. Here the selection by a divisor leads to a
law of total mass two on the scale $\log X$. Even
after division by two the union of our two lists has
no entry above $1/2$, unlike a single $\mathrm{PD}(1)$
list. The question without selection remains open.

\subsect{Factor counts and large primes}
Ford \cite[Theorem 1]{FPois} gives a total variation
estimate for the counts of factors of ordinary integers
in disjoint sets of primes up to $y$. One error term
requires $\log y=o(\log X)$ for convergence. See also
\cite[Theorems 1 and 2]{FShift} for shifted primes under
the indicated level of distribution on smooth moduli.
For the sign and smoothness of one ordinary integer with
a test on its small prime factors see
\cite[Proposition 5.4]{Reflected}.

For $p-1$ with $p$ prime, OpenAI \cite{OAI} gives a
proof of the Poisson--Dirichlet limit for the ranked
sizes. Kang \cite[Theorems 1.2 and 1.3]{Kang} treats
jointly the residues of the number of factors and the
ranked sizes, including parity with the squarefree
indicator, under Assumption 1.1 there. That joint
question suggested examining the entire count here.
In our quadratic problem we use a prime strictly below
the sizes being observed to separate an independent
Poisson contribution. Theorem~\ref{th:poisson} concerns
the complete count for the selected arguments. It uses
no hypothesis on shifted primes.

\section{Two terms of a progression}\label{sec:architecture}

The progression $21+13\Z$ consists of roots of $n^2+1$ modulo
$13$. Take the terms $21$ and $99$, separated by $6$ steps.
Dividing by $13$ gives
\[
  d=34=2\cdot17,\qquad e=754=2\cdot13\cdot29,\qquad
  M=2d+6\cdot42=320 .
\]
Then $M^2=4de-4\cdot6^2$. The product of the two signs is
$\lambda(de)$. We can exchange $17$ and $29$ without changing
this product or $M$. What happens to the progression?
The new factors $d'=58$, $e'=442$ give
\[
   \frac{M-2d'}{2\cdot6}=17,\qquad
          \frac{d'+e'-M}{6^2}=5 .
\]
Indeed $17^2+1=5\cdot58$ and $47^2+1=5\cdot442$ with
$47=17+6\cdot5$.

Exchanging $17$ and $13$ instead would give $d'=26$, $e'=986$.
Now $(M-2d')/(2\cdot6)$ is not integral. In the first exchange
the ratio $29/17$ was $1$ modulo $6$. In the second the ratio
$13/17$ is $5$ modulo $6$. The second exchange also has a
geometric meaning. For $b=5$ we have
\[
     \frac{M-2bd'}6=10,\qquad \frac{e'-bM+b^2d'}{6^2}=1 .
\]
Thus $26 x^2+10xy+y^2$ represents the two new factors on
$(1,0)$ and $(5,6)$. Keeping this extra residue $b$ allows
us to account for every exchange, even when the norm $d'$
has a common factor with the determinant.

\subsect{Two different averages over exchanges}
On opening the square of a progression sum we will first
use exchanges of the first kind. We keep the residue $1$,
the number of primes assigned to either side and the sizes
of the factors up to small relative errors. The exchange
preserves the sign product exactly. It varies the common
divisor $r$. We use these variations to replace a condition
on the small prime factors of $r$ by its mean. Next we allow
exchanges of the second kind. Most of the congruence
$b=1\bmod k$ for a separation of $k$ steps can then be
replaced by its density. What remains is a sum on pairs of
vectors with small positive determinant. Their angular
difference has order $1/X$. We can take Fourier series and
separate the two vectors.

Here is the size calculation behind \eqref{eq:margins}. The
two quotients contribute about $2u\ell$ movable prime factors.
The number of ways to divide them while preserving the sizes
of the two lists is $L^{2u\log 2+o(1)}$. There are at most
$L^{1+\beta+o(1)}$ choices of logarithmic interval and residue.
Two identical choices of primes in the first averaging argument
can cost the reciprocal probability $L^{I(v)+o(1)}$ of the
selection on $r$. The upper bound on $\beta$ makes the
contribution from this coincidence small. On the other hand
a progression has order $L^\beta$ terms and the quotient
test retains a fraction $L^{-I(u)+o(1)}$. The lower bound
on $\beta$ pays for identical terms of the progression.
We will use the same inequality at a second diagonal, that
of two coincident angles.

\subsect{Counting once}
A second divisor $r'$ of the same value gives
\begin{equation}\label{eq:cross}
    r=am,\qquad d=bl,\qquad r'=al,\qquad d'=bm,\qquad (l,m)=1 .
\end{equation}
The small prime factors of $rd$ now offer about
$L^{\HH(u,v)+o(1)}$ ways to choose the first factor.
Locating one changed prime in an interval of bounded
logarithmic length saves a factor close to $L$ when that
prime is large. At smaller scales we will make the same
comparison using only the primes up to the scale in question.
If all four factors in \eqref{eq:cross} are large, prescribing
their prime factors in one congruence count is too costly.
We then use the progression estimate again, with a centred
test of the large prime factors of $d$.
The test can be chosen from a finite family after seeing $r$.
This will make it possible to use \eqref{eq:entropy} also
for these exchanges.

Sections~\ref{sec:forms}--\ref{sec:weights} develop the
arithmetic of incidences and an unsigned conditional variance
bound. Sections~\ref{sec:averaging}--\ref{sec:sectors}
give the required estimates in the quadratic field.
Sections~\ref{sec:cells}--\ref{sec:transfer} carry out
the two averages over exchanges. In
Sections~\ref{sec:smooth}--\ref{sec:large} we compute
the law of the large primes for the comparison measure
and transfer a count to progressions, removing one prime
of the divisor when the progressions are too short.
Sections~\ref{sec:law}--\ref{sec:following} remove the
multiplicities and identify the constants, including
the passage to the fixed set in \eqref{eq:opening}.
Section~\ref{sec:ranks} proves the results with
observations of prime factors. Throughout, implicit
constants may depend on the fixed polynomial and on fixed
intervals and exponents. A letter such as $C_1$ in a bound
denotes a local constant, unrelated to the coefficient $C$.

\section{Binary forms and a residue on vectors}\label{sec:forms}

Let $\mathcal Q$ denote a list of representatives for the
integral binary quadratic forms of discriminant $\Delta$
under integral changes of basis of determinant one. In the
definite case we take only the positive forms. We allow
imprimitive forms. For a form $Q$ write
\[
  [v,w]_Q=Q(v+w)-Q(v)-Q(w),\qquad
  [a,b,c](x,y)=a x^2+b xy+c y^2 .
\]
We use the proper automorphisms of $Q$, those in $\SL(\Z)$.
A vector in $\Z^2$ is primitive if its entries are coprime.

The list is finite. To see this, realise a given form over
$\R$ on an oriented unimodular lattice for the fixed form
$[1,B,AC]$. Such a real change of coordinates exists by the
signature and discriminant, and one can choose its determinant
positive by a reflection. On nonzero lattice vectors the
absolute value of the form is at least one, by integrality
and the nonsquare discriminant. Thus the shortest vector
has length bounded below, and above by Minkowski's theorem.
Take it as the first vector of a lattice basis and reduce
the second by it. The length of the orthogonal component of
the second vector is the reciprocal of the first length.
All coefficients on the new basis are therefore bounded.

\begin{lem}\label{lem:forms}
Fix an integer $k\ge1$. On all $Q\in\mathcal Q$ consider
pairs of primitive vectors $v,w$ with $\det(v,w)=k$ and
\[
          d=Q(v)>0,\qquad e=Q(w)>0,\qquad M=[v,w]_Q>0 .
\]
Modulo simultaneous proper automorphisms they correspond
bijectively to the data
\begin{align}
 &d,e,M\in\Z_{>0},\quad M^2=4de+k^2\Delta,\quad
          b\in(\Z/k\Z)^\times,\nonumber\\
 & T_b=\frac{M-2bd}{k}\in\Z,\qquad
            E_b=\frac{e-bM+b^2d}{k^2}\in\Z .             \label{eq:orbit}
\end{align}
The residue is defined by $w\equiv b v\bmod k$. If $s_1>0$
is rational, a unit at every prime dividing $k$, and
$s_1d,e/s_1$ are integral, the new data
\begin{equation}\label{eq:change}
                  (s_1d,e/s_1,M,b/s_1\bmod k)
\end{equation}
are admissible as well.
\end{lem}

\begin{proof}
Complete $v$ to an oriented basis. The second coordinate of
$w$ in it is $k$, and the first is prime to $k$ since $w$
is primitive. This defines $b$. With any lift of $b$, the
basis $(v,(w-bv)/k)$ is unimodular and the form on it is
$[d,T_b,E_b]$. Conversely the latter form with columns
$(1,0),(b,k)$ gives the data. A change of lift changes the
basis by an integral shear. This proves bijectivity and the
assertion about lifts. For \eqref{eq:change} choose a lift
of the new residue congruent to $b/s_1$ modulo $k^2$.
The new numerators of $T$ and $E$ are congruent to the old
ones modulo $k^2$, with the second divided by $s_1$.
This proves integrality. The discriminant relation is unchanged.
\end{proof}

Keeping all classes is useful here. A change
\eqref{eq:change} is allowed to change the class of the form.
At $b=1$ the conditions
\begin{equation}\label{eq:integral}
       T_1\equiv B\bmod 2A,\qquad A\mid E_1,\qquad
            n=(T_1-B)/(2A),\quad r=E_1/A
\end{equation}
recover exactly the pairs $n,n+kr$ on our progressions
after imposing the intervals for $n,r$. Indeed
$T_1^2-4d E_1=\Delta$ gives $P(n)=dr$, and
$P(n+kr)=er$. Conversely set $M=2d+k(2An+B)$.
Equivalently, already at a single incidence we have the
form $[d,2An+B,Ar]$. There is a unique orbit of bases
$(x,z)$ on the list giving this form, with
\begin{equation}\label{eq:base}
  \det(x,z)=1,\quad Q(x)=d,\quad Q(z)=Ar,\quad [x,z]_Q=2An+B.
\end{equation}
Then $v=x$ and $w=x+kz$ in \eqref{eq:orbit}.
None of these descriptions requires $(r,A)=1$.

For use below, suppose $s_1\equiv1\bmod kq$, with numerator
and denominator units at the primes of $kq$, and take
$w_1=(s_1-1)/k$. On replacing $d,e$ by $s_1d,e/s_1$
and keeping $b=1$ we get
\begin{equation}\label{eq:newr}
  T'_1=T_1-2w_1d,\qquad
  E'_1=s_1^{-1}Q(z-w_1x).
\end{equation}
The second identity follows by inserting
$e=d+kT_1+k^2 E_1$ in \eqref{eq:orbit}.
Taking $q$ divisible by $2A$ times a required period
therefore preserves \eqref{eq:integral} and the residues
of $n,r,d,e$ in that period.

\subsect{Representatives}
Let $\field=\Q(\sqrt\Delta)$, with positive square root
in the real case and positive imaginary part otherwise.
Write $\OO$ for its ring of integers. Choose the basis of
each $Q=[a,b,c]$ so that $a>0$. We have
\begin{equation}\label{eq:lattice}
 z_v=a v_1+\tfrac12(b+\sqrt\Delta)v_2\in\OO,\qquad
       \NN z_v=z_v\bar z_v=a Q(v).
\end{equation}
The image is a sublattice of fixed index. The proper
automorphisms act as the multipliers of norm one preserving
this lattice. Indeed after dividing an isometry by the image
of $1$ the isometry fixes $1$ and then its orthogonal line
pointwise by the determinant condition. Both a lattice
multiplier and its inverse are integral by their characteristic
polynomials. Thus the group contains the units of norm one
congruent to one modulo any sufficiently divisible fixed
integer, with finite index. In the real case we may further
take totally positive units.

For positive norm, use the angular coordinate
\[
 \ang(z)=\arg z\quad(\Delta<0),\qquad
 \ang(z)=\tfrac12\log(z/\bar z)\quad(\Delta>0).
\]
Choose one half-open period of a fixed such subgroup for the
first vector, using both components in the real case. For
the imaginary case we may simply take the trivial subgroup
with period $2\pi$. The action on a pair is free, so dividing
by the index restores the original count. In these periods
the first vector has size comparable to the square root of
its norm. At \eqref{eq:orbit} with $d,e\asymp Y$, $k\ll L$,
the second vector is $O(\sqrt Y)$ as well. In fact the two
conjugates of $\bar z_v z_w$ are $a(M\pm k\sqrt\Delta)/2$.
The same reasoning in \eqref{eq:base} gives
$|x|\asymp\sqrt Y$, $|z|\asymp\sqrt{Y_0}$ when
$n\asymp X$, $r\asymp Y_0$. Here and below size bounds
refer to the coordinates in a fixed integral basis.

\section{Counting the matrices}\label{sec:boxes}

We describe the precision needed for local tests. In all
comparisons the number of primes in a test may grow with $X$.
We first count matrices in individual residue classes.

\begin{lem}[{\cite[Lemma 2.1]{Quad}}, equal scale case]\label{lem:box}
Write $g=\left(\begin{smallmatrix}a&u\\c&b\end{smallmatrix}\right)$.
Let $a\in I_a$, $u\in I_u$, $c\in I_c$ be interval conditions
with $a\asymp\sqrt V$, $|u|,|c|\ll\sqrt V$.
Require $\det g=k\ge1$, $(a,c)=1$ and one class modulo $q\le V$
of determinant $k$ with $(a,c,q)=1$.
With $J(q)=q^3\prod_{p\mid q}(1-p^{-2})$, the number is
\begin{equation}\label{eq:box}
  \frac{|I_u||I_c|\int_{I_a}\dd t/t}{\zeta(2)J(q)}
            +O_\xi(\sqrt k\,V^{3/4+\xi})\qquad(\xi>0).
\end{equation}
There are $J(q)$ admissible classes.
\end{lem}

\begin{proof}
There are $q^2\prod_{p\mid q}(1-p^{-2})$ first columns,
and each has $q$ possible second columns. These are a
translate of the multiples of the first column, just
the multiples if $q\mid k$. Denote the class entries by
$a_*,u_*,c_*,b_*$. For fixed $a\equiv a_*\bmod q$ we need
\[
 qij+c_* i+u_*j+(k+u_*c_*-a b_*)/q\equiv0\bmod a,
 \qquad u=u_*+qi,\quad c=c_*+qj,
\]
with $(a,c)=1$. Write $a=a_0a_1$, $a_1$ supported on
the primes of $q$ and $a_0$ coprime to $q$. Modulo
$a_1$, $c$ is a unit and $j$ determines $i$. Modulo
$a_0$, $c$ runs over the units and $u=-k/c$. At additive
frequencies $(h,l)$ on $(i,j)$ modulo $a$ the complete
sum is bounded by
\[
       a_1\tau(a_0)\sqrt{a_0(kh,l,a_0)}
                \le a_1\tau(a_0)\sqrt{k a_0(h,l,a_0)}
\]
by the Weil bound for Kloosterman sums, for instance
\cite[Lemma~10.4]{Maynard}. Here $\tau$ counts divisors.

Use interval Fourier expansions with multiplicities
modulo $a$. The normalised coefficients are $O(1)$ at
zero and $O(1/|h|)$ at nonzero centred frequencies $h$.
For $(h,l)\ne(0,0)$ bound $\sqrt{(h,l,a_0)}$ by
$\sum_{t\mid(h,l,a_0)}\sqrt t$. At least one harmonic
sum over nonzero multiples gives $O(\log(2V)/t)$.
Thus the error for this $a$ is
$\ll_\xi\sqrt{ka a_1}V^\xi$. Summing uses
\[
 \sum_{a\ll\sqrt V}\sqrt{a_1}
     \ll \sqrt V\prod_{p\mid q}(1-p^{-1/2})^{-1}
                  \ll_\xi \sqrt V\,V^\xi ,
\]
where one can separate the bounded primes. Decreasing
$\xi$ at the start gives the stated error.

The zero frequency uses the $a_1\varphi(a_0)$ complete
solutions. It gives, with rounding error $O(1)$ per $a$,
\[
       \frac{|I_u||I_c|}{q^2 a}
                  \sum_{\substack{t\mid a\\(t,q)=1}}\frac{\mu(t)}t .
\]
When $(t,q)=1$ the sum of $1/a$ on $I_a$ subject to
$t\mid a$ and $a\equiv a_*\bmod q$ is
$(qt)^{-1}\int_{I_a}\dd s/s+O(V^{-1/2})$.
Sum up to $t\ll\sqrt V$ and extend the main term series
to infinity. The extra error is $O(\sqrt V\log(2V))$,
giving \eqref{eq:box}.
\end{proof}

\subsect{Two volumes}
In \eqref{eq:orbit} with $d,e\asymp Y$, $1\le k\ll L$,
cover the representatives by a bounded number of boxes
in Lemma~\ref{lem:box} with $V=Y$. One can rotate rows
through a multiple of $\pi/2$ and transform the form
accordingly to put a large positive entry at the pivot $a$.
For upper bounds we can drop primitivity of the second vector.
The total volume, meaning the first term of \eqref{eq:box}
summed over the classes, is $O(Y)$. If we prescribe the
multiple $b$ of the first vector modulo $k_1\mid k$, the
main term is $1/k_1$ times this bound. This observation will
also allow us to average upper bounds depending on $b$.

In \eqref{eq:base} use the first column $x$ for the pivot
and $V=Y$. The two entries of $z$ are $O(\sqrt{Y_0})$,
so the volume is now $O(X)$. In this case we need a comparison
with the actual integral for weights of either sign. We give
the details since the dependence of the volume on a shift
will enter a variance estimate.

\begin{lem}\label{lem:grid}
In \eqref{eq:base} take intervals for $n/X,r/Y_0$ in fixed
compact subsets of $(0,\infty)$ and optionally another such
interval for $(n+kr)/X$ with $|k|\ll K$, $1\le K\le L$.
Allow a smooth weight in these coordinates with bounded
supremum and first derivatives $\ll L^{O(1)}$.
In counting the representatives on each form one can impose
a class modulo $q\le X^{1/50}$ of determinant one, with
main term the common volume divided by $J(q)$ and error
$O(X^{4/5}+X^{199/200}/J(q))$ per class. Integrality in \eqref{eq:integral}
for the basis, namely $[x,z]_Q\equiv B\bmod 2A$ and
$A\mid Q(z)$, is imposed by classes at a fixed modulus.
The volume is $O(X)$ and gains a factor $O(\delta)$ on
restricting $n/X$ or $r/Y_0$ to length $\delta$.
For $n,n+kr\in J$ with weight one it is nonincreasing for
$k\ge0$, and also as $-k$ increases for $k\le0$.
\end{lem}

\begin{proof}
Use finitely many disjoint choices of pivot on each period,
breaking ties in a fixed order. In the box coordinates put
\[
 \xi=(a,c)/\sqrt Y,\qquad h=u/(a\sqrt{Y_0/Y}).
\]
Since $ab-cu=1$, the second vector divided by $\sqrt{Y_0}$
is $h\xi+O(1/X)$. On the specified compact ranges
$Q(\xi)$ and $h$ are positive, bounded above and bounded
away from zero. The limiting coordinates are
\[
 \frac nX=\frac{h Q(\xi)}A+O(1/X),\qquad
 \frac r{Y_0}=\frac{h^2 Q(\xi)}A+O(1/X).
\]
The Jacobian with respect to $(Q(\xi),h)$ has absolute
value $h^2 Q(\xi)/A^2$ for the limiting map. The gradient
of $Q(\xi)$ is bounded away from zero there. We can
therefore use the limiting coordinates in the common volume.
The measure $\dd a\,\dd c\,\dd u/a$ in
\eqref{eq:box} becomes $X\dd\xi_1\dd\xi_2\dd h$.
We include $1/\zeta(2)$ and the fixed group index in the
volume. This proves the bounds and the monotonicity by
intersection of intervals.

For the error, partition the three variables
$a/\sqrt Y,c/\sqrt Y,u/\sqrt{Y_0}$ into boxes of side
$X^{-1/100}$. The above Jacobian and the finite straight
boundaries of periods and pivot choices show that the
normalised boundary volume is $O(X^{-1/100})$. For the
shifted interval use the linear combination
$n/X+(k/K)r/Y_0$. The grid also absorbs the coordinate
errors and the variation of the smooth weight.
The error per class is thus
\[
 O\left(\frac{X^{99/100} L^{O(1)}}{J(q)}
                    + X^{3/100}Y^{3/4+\xi_0}\right)
\]
for any $\xi_0>0$. For a power saving sufficient for
\emph{all} the subsequent comparisons the first term is
retained with its denominator. The second is $O(X^{4/5})$
for small $\xi_0$.
\end{proof}

\section{Lists of prime factors}\label{sec:lists}

Call $p$ good if $p>5$ and $p\nmid 2A\Delta$. At a good
prime that splits in $\field$, $Q$ is the product of two
independent linear forms modulo $p$. At an inert good prime
it has no nonzero zero. In either situation all forms of
our list have the same type. Write
\begin{equation}\label{eq:S}
 \begin{gathered}
 Z_0=\exp(\ell^4),\qquad \cS=\{p\text{ split}:Z_0<p\le e^T\},\\
 S(a)=\{p\in\cS:p\mid a\},\qquad \wz(a)=\#\{p\le Z_0:p\mid a\}.
 \end{gathered}
\end{equation}
All primes in $\cS$ are good for large $X$.
In particular $\ws(d)=\wz(d)+|S(d)|$ on our incidences.

\subsect{From classes to arbitrary functions of lists}
The following comparison refers to congruence tests only.
We will not use it to predict a Liouville sign.

\begin{lem}\label{lem:lists}
In the bases of Lemma~\ref{lem:grid}, make local observations
at a set of primes $p\le e^T$, outside the fixed modulus.
Use independent uniform matrices of determinant one modulo
$p^a$, with $a$ bounded. At $p$ record whether an event
of probability $O(1/p)$ occurs and, if it does, allow the
entire matrix there to be recorded. A bounded number of
events at each prime is allowed. For every function of the
recorded data bounded by $L^{C_1}$ in modulus with $C_1$ fixed,
its sum equals the corresponding volume times the expectation
with error $O_N(X L^{-N})$ for every fixed $N>0$.
Fixed congruence conditions are included in the volume.
The following variants hold.
\begin{enumerate}
\item After the first observation one may choose a second
such experiment on the inactive primes. Once the first
record is specified, the new events there must be local
of probability $O(1/p)$ for a fresh uniform matrix.
The expectation in the assertion uses the \emph{same}
matrices at both stages.
\item In a box for \eqref{eq:orbit}, $k\ll L$, the result
holds with error $O_N(Y L^{-N})$, using the uniform matrices
of determinant $k$ with primitive first column. One can
also read the multiple of this column modulo any divisor
of $k$ when the observed primes are coprime to $k$.
\item In the basis count one may in addition sum over
extra moduli $m\le X^{1/100}$ coprime to the observed
primes, with arbitrary tests of the classes bounded by
$L^{C_1}$. The main terms use the uniform classes at those
moduli, conditional on the fixed classes when these
are also imposed. If the moduli overlap, use compatible
classes modulo their least common multiple. The fixed
part changes an upper bound for a probability by at
most a fixed factor. Require that the absolute
test at $m$ be bounded by $L^{C_1}$ times a nonnegative function
of the extra class alone, of supremum at most one, whose
uniform mean is $e_m$ with $\sum_m e_m\ll L^{C_1}$.
The error remains $O_N(XL^{-N})$ after summing over $m$.
\end{enumerate}
\end{lem}

\begin{proof}
Put $h=\lfloor\ell^2\rfloor$. For a specification at $O(h)$
primes, all moduli and the number of terms and classes in
the expansions below, apart from the extra moduli, are
$\exp(O(hT+h\log h))=X^{o(1)}$. In particular the costs
of the matrix errors remain admissible. In part 3 the
second error term with a denominator in Lemma~\ref{lem:grid}
must be summed using the class proportions.
We detail this point at the end of the proof.

The expected number of sets of $h$ active primes is at most
$(C_0\ell)^h/h!$ by the Chinese remainder theorem and
Mertens' estimate. Thus we can discard lists longer than
$h$, by the same upper bound for the actual count using
the matrix estimate at $h$ primes. Specify the set of
active primes and their records. On the other primes
impose absence by inclusion-exclusion up to order $h-1$.
The error is at most the sum at order $h$, also when
multiplying by a complex value bounded in modulus by one.
For a second experiment specify the second set of at
most $h$ activations, imposing initial inactivity on
this set. On the remaining primes impose just one
absence, that of the union of both kinds of events with
the rules fixed. Its complementary event has probability
$O(1/p)$. Summing the remainder over both lists gives
at most
\begin{equation}\label{eq:sieve}
        \left(\sum_{a\le h}\frac{(C_0\ell)^a}{a!}\right)^2
                  \frac{(C_0\ell)^h}{h!}\ll_N L^{-N}
\end{equation}
times the volume, plus the matrix errors. An excessive
second list is handled by prescribing just $h$ of its
activations and ignoring all other absences. These bounds
are uniform in the rule since its first record fixes it.
They also cover a random choice by first fixing the
auxiliary randomness.

For the errors $O(X^{4/5})$ per class one can sum absolutely
over all terms including the $O(X^{4/100})$ extra classes
and moduli in part 3. To justify the remainder estimates
and the uniformity of part 3, use the interior grid boxes
of Lemma~\ref{lem:grid} before replacing weights by the
integral. Grid errors and boundary boxes cost
$O(X^{199/200})$ for the original bounded test, by counting
all classes without list conditions. With extra moduli,
keep their majorants in this bound. This costs a factor
$\sum_m e_m$ in the volume term and uses the same
absolute sum of matrix errors. Within the grid the main
terms of the sieve are exact products of class proportions,
and \eqref{eq:sieve} applies also to the upper bound for
a remainder, with the factor $e_m$ in part 3.
\end{proof}

\subsect{The model in the middle range}
At $p\in\cS$ consider two distinct directions of a matrix
of determinant prime to $p$. Their images in the projective
line are uniform on ordered distinct points, since the special
linear group is transitive on such pairs. The probability of
hitting either isotropic line is $2/(p+1)$ for one image,
and that both images are isotropic is $2/(p(p+1))$.
Given a zero modulo $p$, its lift is a zero modulo $p^2$
with probability $1/p$, by simplicity of the two lines.
For example one can add $p$ times a multiple of the
other column to the vanishing column. The cross term is
a unit by the discriminant identity.
Thus for a bounded number of pairwise distinct directions
the law of the presence indicators differs by $O(p^{-2})$
in total variation from independent trials with parameter
$2/p$. This follows by bounding multiple hits and then
comparing the marginals. On $\cS$ the sum of these errors
is $O(1/Z_0)$. We can disregard squares and intersections
there even with weights of size $L^{O(1)}$. In particular
the directions $x,z,x+kz$ in \eqref{eq:base} have three
independent lists at this precision when $0<|k|\ll K$.

Denote by $\prob_1$ the independent law with parameters
$2/p$ on $\cS$, and set
\begin{equation}\label{eq:weight}
 \Lambda=\sum_{p\in\cS}2/p=\ell-8\log\ell+o(1),\qquad
 p_a=\prob_1(|S|=a),\qquad \Bf_a(m)=\ind_{|S(m)|=a}/p_a .
\end{equation}
The formula for $\Lambda$ follows from the prime number
theorem in fixed progressions. Replacing the trials by
Poisson variables of the same means has total variation
cost $O(\sum_{p\in\cS}p^{-2})$. Conditional on a total
$a$, the Poisson positions are independent draws with
probabilities $2/(p\Lambda)$. If $a=w\Lambda+O(\ell^{2/3})$
for fixed $w>0$, then
\begin{equation}\label{eq:poismass}
 p_a=(1+O_N(L^{-N}))e^{-\Lambda}\frac{\Lambda^a}{a!}
        =L^{-I(w)+o(1)},\qquad p_{a-1}/p_a=w+o(1).
\end{equation}
Here the first approximation has arbitrary precision
because $1/Z_0$ absorbs division by the mass of the
conditioning. Also $p_a\ll e^{-\Lambda}\Lambda^a/a!$
for $0\le a\ll\ell$, by bounding the elementary symmetric
function of the odds $2/(p-2)$ by the corresponding
power sum of first order raised to $a$ and divided by $a!$.

We record two consequences for counts $a,b$ as in
\eqref{eq:poismass}, possibly with different $w$.
In any fixed ranges $r\asymp Y_0$, $n\asymp X$,
\begin{align}
 &\sum_r \rho(r)\Bf_a(r)\ll X/K,\qquad
       \sum_{r,n:\,r\mid P(n)}\Bf_a(r)\Bf_b(d)\ll X,
                                                \label{eq:massone}\\
 &\sum_{r,n:\,r\mid P(n)}
       \Bf_a(r)\Bf_b(d)\Bf_b(P(n+kr)/r)\ll X
                   \quad (1\le k\ll K).            \label{eq:masstwo}
\end{align}
The second estimate of \eqref{eq:massone} gains a factor
$\delta$ for a boundary strip of relative width $\delta$,
up to an error $O_N(X L^{-N})$.
All the estimates allow replacement of individual weights
by one. For the first estimate count $n$ on an enlarged
fixed interval giving $\gg K$ terms per root. The others
follow directly from the three lists and Lemma~\ref{lem:lists}.
For orbits \eqref{eq:orbit} with $d,e\asymp Y$ and
$1\le k\ll L$ the sum of $\Bf_b(d)\Bf_b(e)$ is $O(Y)$,
or $O(Y/k_1)$ if the multiple modulo $k_1\mid k$ is specified.

\subsect{Square divisors}
For fixed $0<\delta<1/4$, at most
$O_P(X^{1-\delta}+X^{2/3}\log X)$ arguments $n\asymp X$
have $p^2\mid P(n)$ for some $p>X^\delta$
\cite[Lemma 4.1]{Quad}. Indeed up to $X^{2/3}$ sum
$O(X/p^2+1)$ by simple roots. Above that point put
$P(n)=l p^2$ with $l\ll_P X^{2/3}$. Then
\[
                    (2An+B)^2-4Alp^2=\Delta .
\]
If $Al$ is square, factor the difference of squares.
Otherwise write $Al=d_1 v_1^2$ with $d_1>1$ squarefree.
The algebraic integer $2An+B+2v_1 p\sqrt{d_1}$ has norm
$\Delta$ and both embeddings have absolute value between
$c_P/X$ and $C_P' X$ for positive constants $c_P,C_P'$.
Its ideal divides $(\Delta)$, with $O_P(1)$ possibilities
uniformly in $d_1$. Generators of one ideal differ by
units. A real quadratic unit of absolute value above one
has absolute value at least $(1+\sqrt5)/2$ by trace and
norm. This gives $O_P(\log X)$ solutions for each $l$.

The divisor bound $X^{o(1)}$ permits counting all incidences
above these $n$ with a power saving. Below that cutoff take
$\delta=1/300$.
For a good prime $p\le X^\delta$ the condition
$p^2\mid rd$ in \eqref{eq:base} has probability $O(p^{-2})$
in determinant-one classes modulo $p^2$, by the same
two-direction calculation. Part 3 of Lemma~\ref{lem:lists}
applies with $m=p^2$ outside the observed lists.
For $p\in\cS$ read the lifts on the lists themselves.
In particular the unweighted count with a square of
prime base $>R$ is
\begin{equation}\label{eq:sqplain}
                     \ll X/R+O_N(X L^{-N})
\end{equation}
for any $R$ above the bad primes. We will also use this
calculation with weights in \eqref{eq:massone}.

\section{Conditional variance along a progression}\label{sec:variance}

In a progression we know $r$ before summing over $n$.
This allows us to select the entire factor count of $r$.
To use the information in the quotient we need a conditional
law at the much smaller primes. The following estimate works
for arbitrary functions of two lists.

Let $\cP$ be any set of good split primes at most $e^T$.
Write $D(m)=\{p\in\cP:p\mid m\}$ and $R=D(r)$, $S'=D(d)$.
Use a law $\cL$ in which the indicators of $R$ are independent
with probabilities $2/(p+1)$ and, given $R$, those of $S'$
are independent with probabilities
\begin{equation}\label{eq:cond}
                         \delta_p(R)=\frac{2-\ind_{p\in R}}p .
\end{equation}
For a complex function $H(R,S')$ put $h(R)=\EE_{\cL}(H\mid R)$
and $H^\circ=H-h$. Until Section~\ref{sec:averaging}
we take $r\in(c_1Y_0,c_2Y_0]$ and $0<\beta<1$, $K=L^\beta$.

\begin{prop}\label{prop:variance}
Suppose $0\le W(R)\le L^C$, $|H|\le L^C$, with $C$ fixed.
Take $1\le q\le K$ coprime to every member of $\cP$.
Choose a representative of each $a\in\cR(r)$. Then
\begin{align}
 &\sum_r W(R)\sum_{a\in\cR(r)}\sum_{b\bmod q}
    \abs{\sum_{\substack{n\in J,\ n=a+rt_0\\t_0\equiv b\bmod q}}
                         H^\circ(R,S')}^2  \nonumber\\
 &\hspace{25mm}\ll_\eps X K^\eps\,\EE_{\cL}(W|H^\circ|^2)
                                  + O_N(X L^{-N})                   \label{eq:variance}
\end{align}
for all $\eps,N>0$, uniformly in the lists, the functions
and $q$. Fixed parameters of the problem are suppressed
in implicit constants.
\end{prop}

\begin{proof}
The sum over $b$ restricts the shifts $n'=n+kr$ on
expanding the square to $q\mid k$. In \eqref{eq:base}
at a prime of $\cP$ fix the second column $z$ first.
It is a uniform nonzero vector. Given $z$, the other
column runs over $x_0+t_1 z$ with $t_1$ uniform modulo $p$.
Exactly two of these values have $Q(x_0+t_1z)=0$ if
$Q(z)\ne0$, and one if $Q(z)=0$. This is the intersection
of an affine line away from the origin with the two
isotropic lines. We recover $\cL$ and the shifted test
uses $t_1+k$ on the same set $E_p$ of one or two points.

Set
\[
  \xi_p(t_1)=\frac{\ind_{E_p}(t_1)-\delta_p}
                      {\sqrt{\delta_p(1-\delta_p)}},\qquad
  \rho_p(k)=\frac{|E_p\cap(E_p-k)|/|E_p|-\delta_p}{1-\delta_p}.
\]
The second expression is the correlation of $\xi_p$ at
separation $k$. It satisfies
\[
 |\rho_p(k)|\le1,\qquad
 \sum_{k\bmod p}\rho_p(k)=0,\qquad
 \sum_{k\bmod p}|\rho_p(k)|\le C_0
\]
with $C_0$ absolute, since the two nonnegative terms in
the numerator each sum to $|E_p|$.

For any nonempty $U'\subset\cP$ and any interval of
integers $h'$ of length $O(K/q)$ we claim that
\begin{equation}\label{eq:period}
        \abs{\sum_{h'}\prod_{p\in U'}\rho_p(q h')}
                                         \ll_\eps K^\eps .
\end{equation}
If $\prod_{p\in U'}p\le K$, complete periods sum to
zero. On the remainder the sum of absolute values is
at most $C_0^{|U'|}\ll_\eps K^\eps$. If a prime of $U'$
exceeds $K$, retain just that prime in the absolute
bound and use $O(1)$ periods. Otherwise multiply
primes until the product first exceeds $K$. Its size is
at most $K^2$, and using only this subproduct in the
absolute bound gives \eqref{eq:period}, again by the
Chinese remainder theorem and the divisor bound.

Fix all the columns $z$ in the model. Expand $H^\circ$
in the orthonormal basis of products of $\xi_p$ on the
presence indicators. The coefficient at the empty set
is zero because the conditional law depends on the $z$
only through $R$. At different subsets a centred factor
appears just once at some prime. Thus the conditional
correlation at shift $k$ equals
\[
 \sum_{\varnothing\ne U'\subset\cP}
       |\widehat H_R(U')|^2\prod_{p\in U'}\rho_p(k),\qquad
 \sum_{U'}|\widehat H_R(U')|^2=\EE_{\cL}(|H^\circ|^2\mid R).
\]

Apply Lemma~\ref{lem:lists} to the original correlation
for each $k$, \emph{before} this expansion.
Only the three lists of $x,z,x+kz$ have to be observed.
The volume for each form and the fixed classes divided by
$X$ has bounded supremum and total variation in $k$ by
Lemma~\ref{lem:grid}. The model matrices can be chosen
once for all $k$. Apply \eqref{eq:period} by partial
summation, use Parseval, and then integrate over the $z$
with weight $W$. Increasing $N$ absorbs the errors summed
over $O(K)$ shifts. This gives \eqref{eq:variance}.
\end{proof}

\subsect{Selecting roots afterwards}
Suppose $\cP$ includes $\cS$, $W=\Bf_a(r)$ and
$|H|\le\Bf_b(d)$ where $a=v\Lambda+O(\ell^{2/3})$,
$b=u\Lambda+O(\ell^{2/3})$. By the two-list comparison,
$\EE_{\cL}(W|H^\circ|^2)\ll1/p_b$. Cauchy's inequality
with \eqref{eq:massone} gives
\begin{equation}\label{eq:variants}
 \sum_r W \sum_{a_0\in\cR(r)}\sum_{b_0\bmod q}
     \abs{\sum_{\substack{n\in J,\ n=a_0+rt_0\\t_0\equiv b_0\bmod q}}
               H^\circ}
   \ll X\sqrt{qK^{-1+\eps}/p_b}+O_N(X L^{-N}).
\end{equation}
When $q\le\ell^{O(1)}$ and $\beta>I(u)$, this saves a
fixed power of $L$ for small $\eps$.
One can now restrict the roots in any manner. Also a
test on $n,r,d$ modulo $q$ is constant on each of the
inner sums, since
\[
                d=P(a_0)/r+(2Aa_0+B)t_0+Ar t_0^2 .
\]
This covers in particular tests at the omitted bad primes,
including valuation tests up to a fixed height.

\section{Counting all prime divisors of the modulus}\label{sec:harmonic}

To use \eqref{eq:variants} we need a count of the roots of
$P$ with $\omega(r)=i$. We include a domination for the
entire list up to $e^T$. A bound losing a power of $\ell$
would not suffice for some of the exchanges of small primes.

For each prime put
\[
 h_p(a)=\rho(p^a)/p^a,\quad h_p(0)=1,\qquad
 t_p(a)=h_p(a)-h_p(a+1),\qquad C_p=\sum_{a\ge0}h_p(a).
\]
We have $t_p(a)\ge0$ by reduction of roots. At good primes
$h_p(a)$ for $a\ge1$ is $2/p^a$ in the split case and
zero in the inert case. At every prime $h_p(a)\ll_P p^{-a}$.
Indeed $(2An+B)^2\equiv\Delta\bmod p^a$ for a root.
At the finitely many bad primes the number of square roots
of a fixed nonzero integer is bounded independently of $a$,
by removing its valuation and solving for a unit. The
linear map has fibres of bounded size there.

In particular $\sum_{r\le z}\rho(r)\sim C_P z$, $C_P>0$.
Away from finitely many factors the Dirichlet series equals
$\zeta(s)L(s,\chi)/\zeta(2s)$ with $\chi$ the primitive
quadratic character of $\field$. The correction factors
are absolutely convergent at $\Re s>0$ and positive at
one. The hyperbola method for $1*\chi$ followed by
convolution proves the assertion. This already gives the
unsigned part of Theorem~\ref{th:plain} by partial summation,
since the rounding error in counting arguments is $O(X/K)$.

\subsect{A local product and a continuous variable}
Let $D_v$ be the sum of the positions of a Poisson point
process on $(0,1]$ with intensity $v\dd x/x$. The expectation
of $D_v$ is $v<1$, so $\prob(D_v\le1)>0$. The variable has
no atom. Indeed on $(\epsilon,1]$ the sum has a density
apart from a mass $\epsilon^v$ at zero, and this part is
independent of the rest. Set
\begin{equation}\label{eq:cv}
  C_{p,v}=1+v(C_p-1),\quad
  C_v=\lim_{z\to\infty}(\log z)^{-v}\prod_{p\le z} C_{p,v},
     \qquad c_v=C_v v\,\prob(D_v\le1).
\end{equation}
The limit exists and is positive by Mertens' estimate in
fixed progressions.

\begin{lem}\label{lem:harm}
For any fixed interval $I_0\subset[\log c_1,\log c_2]$,
\begin{equation}\label{eq:harm}
 \sum_{\substack{\log(r/Y_0)\in I_0\\\omega(r)=i}}
       \frac{\rho(r)}r
            =(c_v|I_0|+o(1))\Pi_i(L),\qquad i=v\ell+O(1).
\end{equation}
For $|I_0|>0$ the joint law of the valuations at finitely
many primes, under this normalised measure, tends to the
product of the laws
\begin{equation}\label{eq:tilt}
            \prob(\alpha_p=a)=h_p(a)v^{\ind_{a>0}}/C_{p,v}.
\end{equation}
\end{lem}

\begin{proof}
Consider first integers $a$ supported on primes up to $X$
with $\omega(a)=i-1$, including $a>X$, weighted by
$\rho(a)/a$. Write $b=i-1$. Their mass is
\begin{align}
 [z^b]\prod_{p\le X}(1+z(C_p-1))
      &=[z^b]e^{\ell z} H_X(z)
          =(C_v+o(1))\ell^b/b!.                         \label{eq:hcoef}
\end{align}
Indeed $H_X$ converges uniformly on compact sets to an
entire function taking the value $C_v$ at $v$.
This follows by correcting the Euler factors by
$\exp(-z(C_p-1))$ and using convergence of
$\sum_{p\le X}(C_p-1)-\ell$. In extracting coefficients
the multiplier of $[z^m]H_X$ after division by $\ell^b/b!$
is the falling factorial $(b)_m/\ell^m$, taken as zero
for $m>b$. It tends to $v^m$ and is bounded by $(v+1)^m$.
Apply Cauchy's bound on a larger disk and dominated
convergence.

In the resulting probability measure, denoted by
$\prob_{\rm harm}$, the variable $\log a/L$ converges in
distribution to $D_v$, independently of the limiting
valuations at fixed primes. For $t_1\ge0$ replace $h_p(j')$
by $h_p(j')\exp(-t_1j'\log p/L)$ in the product. The same
calculation gives an additional factor
\[
           \exp\left(v\int_0^1(e^{-t_1x}-1)\frac{\dd x}x\right).
\]
For the linear term in $1/p$ this follows by partial
summation, the contribution for $\log p\le\epsilon L$
being $O(t_1\epsilon)$. Higher powers are covered by
dominated convergence. This is the Laplace transform
of $D_v$, by first truncating the process at $\epsilon$.
Prescribing any finite set of valuations changes just
their local factors and gives \eqref{eq:tilt}.

In \eqref{eq:harm} we can insert the weight
\begin{equation}\label{eq:mark}
                L^{-1}\sum_{p\parallel r,\ \log p>T}\log p
\end{equation}
at relative error $o(1)$ and additive error $O_N(L^{-N})$.
Indeed all $r$ in the window are below $X$ for large $X$.
In the full harmonic product $\prod_{p\le X} C_p\ll L$ the
normalised moment of
$\prod_{p^j\parallel r}p^{(j-1)/2}$ is bounded, since the
changes at large primes are $O(p^{-3/2})$. We may ignore
a repeated part of logarithm $>\ell^3$ and any square of
prime base $>e^T$. The primes of logarithm $\le T$ then
contribute at most $iT+\ell^3=o(L)$ to $\log r$.
This proves the assertion by positivity, since
$\log r=L+O(\ell)$ and the inserted weight is bounded.

With \eqref{eq:mark} write $r=ap$. At each $a$ the sum of
$2\log p/p$ over split primes $p>e^T$ with
$\log(ap/Y_0)\in I_0$ is bounded by Chebyshev's estimate.
Ignoring $p\mid a$ costs $O(L e^{-T})$ when the sum is
nonempty. For $a\le c_1 Y_0e^{-T}$ the sum is
$|I_0|+o(1)$ uniformly by the prime number theorem in
fixed progressions, and it vanishes for $a>c_2Y_0 e^{-T}$.
Both cutoffs have logarithm divided by $L$ tending to one.
Use the convergence in law, the absence of an atom at
one and
$\ell^{i-1}/(L(i-1)!)=(i/\ell)\Pi_i(L)$.
This gives \eqref{eq:harm} and the assertion for fixed
valuations.
\end{proof}

\subsect{A bound without conditioning on size}
Let $F_0\ge0$ be bounded by $L^C$ and depend on all valuations
at primes up to $e^T$ and on $j_0=\#\{p\mid r:p>e^T\}$.
The same proof, using the Chebyshev upper bound, gives
\begin{equation}\label{eq:dom}
 \frac1{\Pi_i(L)}\sum_{\substack{c_1Y_0<r\le c_2Y_0\\\omega(r)=i}}
                     \frac{\rho(r)}r F_0(r)
       \ll \EE_{\rm harm} F'_0+O_N(L^{-N}),
\end{equation}
where $F'_0$ reads the valuations of $a$ and takes
$j_0=1+\#\{p\mid a:p>e^T\}$. In particular the right side
has no size restriction on $a$. Given $j_0$, the valuations
up to $e^T$ there have exactly the independent laws
$h_p(j')/C_p$ conditioned on $i-j_0$ positive entries.

One may sample the $i-1$ primes in \eqref{eq:hcoef}
independently with probabilities proportional to $C_p-1$,
then give each a positive valuation $a'$ with probability
$h_p(a')/(C_p-1)$ and condition on no prime being repeated.
The probability of this last event is bounded below by
\eqref{eq:hcoef}. This construction works uniformly for
$i$ replaced by $i-b'$ with $0\le b'\le\ell^{1/4}$, since
the coefficient proof used only $i/\ell\to v$.
It follows that $j_0>C_1\log\ell$ has probability
$O_D(\ell^{-D})$ for $C_1$ sufficiently large in terms of
$D$, by the binomial tail with success probability
$(4\log\ell+O(1))/(\ell+O(1))$.

We will use
\begin{equation}\label{eq:excess}
     D_c(r)=\exp\left(c\sum_{p\mid r}1/p\right)\quad(c>0).
\end{equation}
Its moments of every fixed order are bounded in
\eqref{eq:dom}. The primes $>e^T$ contribute $o(1)$ to the
exponent, and the moment factor per independent draw is
$1+O_c(1/\ell)$ since $\sum_p(C_p-1)/p<\infty$.
Designating one draw gives the bounds $O_c(p^{-b'})$
for the same left side with $F_0=D_c\ind_{p^{b'}\mid r}$,
$p\le e^T$, $b'=1,2$, plus $O_N(L^{-N})$.
Also the limsup of the left side with
$F_0=\exp(c\sum_{R<p\le e^T,\ p\mid r}1/p)-1$ is $O_c(1/R)$,
using the tail of the same convergent sum. In applying
\eqref{eq:dom} to these functions we can omit the primes
$>e^T$ in $D_c$ at a bounded multiplicative cost.

\section{The incidence measure and its local limits}\label{sec:weights}

We assemble the unsigned estimates before turning to signs.
Write $\Sigma_i$ for summation over $n\in J$, $r\mid P(n)$,
$c_1Y_0<r\le c_2Y_0$, $\omega(r)=i$, with weight $H_j(d)$.
For later use put $G(d)=1$ if a prime factor of $d$ occurs
in each of the two ranges of split primes
\begin{equation}\label{eq:G}
 \PP_1:\ \ell^{3/10}<\log p\le\ell^{6/10},\qquad
 \PP_2:\ \ell^2<\log p\le\ell^3,
\end{equation}
and put $G(d)=0$ otherwise. We will use the two primes to
factor sums over ideals. Imposing the condition here will
allow us to pay for its failure only once.

Define a local law at each prime by
\begin{equation}\label{eq:local}
 Z_p=\sum_{a,b\ge0} t_p(a+b)v^{\ind_{a>0}}u^{\ind_{b>0}},\qquad
 \prob(\alpha_p=a,\gamma_p=b)
              =\frac{t_p(a+b)v^{\ind_{a>0}}u^{\ind_{b>0}}}{Z_p}.
\end{equation}
Use independent pairs at different primes. As
$\sum_{b\ge0}t_p(a+b)=h_p(a)$, the sum before either
weight is $C_p$. The factor
\begin{equation}\label{eq:cuv}
 c_{u\mid v}=\lim_{z\to\infty}
             (\log z)^{1-u}\prod_{p\le z}\frac{Z_p}{C_{p,v}}
\end{equation}
is positive and equals one for $u=1$. At good split primes
the quotient of local factors is $1+2(u-1)/p+O(p^{-2})$,
and it is one at good inert primes.

\begin{prop}\label{prop:count}
Assume \eqref{eq:margins}. Then
\begin{equation}\label{eq:count}
 \Sigma_i 1\sim(t-s)\log(c_2/c_1)c_v c_{u\mid v}\cM,
          \qquad \Sigma_i(1-G(d))=o(\cM).
\end{equation}
Under the normalised measure, $\log(r/Y_0)$ tends to the
uniform law on $(\log c_1,\log c_2]$, jointly with the
valuations of $r,d$ at any fixed finite set of primes tending
to the independent laws \eqref{eq:local}, independent also
of the logarithmic position. Moreover
\begin{align}
 &\limsup_{X\to\infty}\cM^{-1}
       \Sigma_i\ind_{\exists\,p>R:\,p^2\mid rd}\ll 1/R ,
                                                        \label{eq:square}\\
 &\limsup_{X\to\infty}\cM^{-1}\sum_{b>b_0}\Sigma_{i-b}1
                      \ll_{v_1} v_1^{b_0}\qquad(v<v_1<1),
                                                        \label{eq:deficit}
\end{align}
where a negative subscript gives an empty sum.
\end{prop}

\begin{proof}
\emph{Restriction to central list sizes.}
Let $i_1=|S(r)|$, $j_1=|S(d)|$.
We may keep
\begin{equation}\label{eq:central}
  i-i_1\le\ell^{1/4},\quad \wz(d)\le\ell^{1/4},\qquad
           |j_1-\Lambda|\le\ell^{2/3}\quad\text{if }u=1
\end{equation}
at cost $O_D(\cM\ell^{-D})$ for each fixed $D$.
Indeed we may drop the conditions outside $\cS$ to bound
the contribution of $i_1\le i-\ell^{1/4}$, retaining
$j_1\le j$ if $u<1$. Under $\prob_1$, for any $v<v_1<1$,
\begin{equation}\label{eq:thin}
  \prob_1(|S|\le i-h)\ll \ell^{C_0}\Pi_i(L)v_1^h
                  \qquad(0\le h\le i).
\end{equation}
Use the Poisson upper bound following \eqref{eq:poismass},
the geometric decrease in descending order, and
$\ell-\Lambda=O(\log\ell)$. Similarly
$\prob_1(|S|\le j)\ll\ell^{C_0}p_*$ if $u<1$.
For primes up to $Z_0$ the expected number of good prime
divisors of $d$ in the matrix model is $O(\log\ell)$,
so its exponential moment with exponent one is polynomial
in $\ell$, independently of the middle lists. For $u=1$
the last exclusion in \eqref{eq:central} uses the Chernoff
bound $O(\exp(-c\ell^{1/3}))$. Lemma~\ref{lem:lists}
proves the stated cost. Enlarging $C_0$, we have throughout
the retained range
\begin{align}
 i_1=v\Lambda+O(\ell^{2/3}),&\qquad
 j_1=u\Lambda+O(\ell^{2/3}),\nonumber\\
 p_{i_1}/\Pi_i(L)\ll\ell^{C_0},&\qquad
                   p_{j_1}/p_*\ll\ell^{C_0}.              \label{eq:convert}
\end{align}
The constants here involve no later cutoffs in the large
prime factors of $d$.

\emph{Conditional replacement.}
Put the bad primes and any fixed primes being read separately
into a finite set $E$. Use \eqref{eq:variants} on the
other good split primes up to $e^T$, with the weights for
$i_1,j_1$ in \eqref{eq:convert}. A test bounded by one on
the two lists and supported on these sizes can be divided
by $p_{i_1}p_{j_1}$, putting $\Bf_{i_1}$ into $W$ and
bounding the remaining function by $\Bf_{j_1}$. Restore
the normalisations by \eqref{eq:convert} and sum over
the polynomially many choices in $\ell$. On each root
we may keep the full selection $\omega(r)=i$ and any
further selection on $r$ or the root after the replacement.
Tests at primes of $E$ truncated at fixed valuation heights
use $t_0\bmod q$ for a fixed $q$ by the polynomial identity
after \eqref{eq:variants}. A single extra prime $p\le\ell^D$
may also be placed in $E$ with tests up to valuation two,
by multiplying $q$ by $p^2$. The total error is
$O(\cM L^{-c})$ for some $c>0$, even after summing over
these extra primes. This is the use of $\beta>I(u)$.

We can consequently replace the occurrences of $p\mid d$
outside $E$ up to $e^T$ by independent trials with
parameters $(2-\ind_{p\mid r})/p$ at split primes, zero
at inert primes. At the places of $E$, average over
$t_0\bmod q$ and the roots, when all roots of a given
$r$ are used. At $p$ with $a=\nu_p(r)$ and $h_p(a)>0$
the exact resulting probability of $\nu_p(d)=b$ is
\begin{equation}\label{eq:lift}
                       t_p(a+b)/h_p(a).
\end{equation}
Indeed, given a uniform root modulo $p^a$, uniform lifts
to $p^{a+b+1}$ give this probability. This applies also
at $a=0$. The Chinese remainder theorem gives independence.
At the other good primes \eqref{eq:lift} agrees with the
prescribed probabilities of presence.

Here are bounds justifying this averaging and the removal
of the restrictions \eqref{eq:central} in the model. At
$u<1$ the probability of the required quotient count at
fixed $r$, allowing any bounded shift from the separated
places, is
\begin{equation}\label{eq:upperH}
                          \ll p_* D_{c'}(r)
\end{equation}
for a fixed $c'>0$ and a constant depending on $E$,
uniform if a single additional prime is omitted.
Indeed the product of the absence probabilities is
$\ll T^{-1}\exp(\sum_{p\mid r}1/p)$, and the sum of the
odds is at most $\log T+O(1)$. Bound the elementary
symmetric function by a power divided by a factorial.
For $u=1$ the bound is immediate.
Counting terms of each progression by their length in
each residue class costs $O(q)$ per root before the
probability bound. Thus the loss relative to $\cM$ is
$O(q/K)$ by \eqref{eq:dom} and \eqref{eq:excess}, still
negligible after the indicated sums. This gives
$\Sigma_i 1\ll\cM$.

In the harmonic model for $r$, primes below $Z_0$ or
above $e^T$ have total probability $O(\log\ell/\ell)$
per draw. The binomial tail and Cauchy's inequality
with \eqref{eq:excess} justify removing the first
restriction of \eqref{eq:central}. In the conditional
law for $d$ the sum of the parameters on $\cS$ is
$\Lambda+o(1)$ uniformly since $\omega(r)\le i$.
The same proofs as for \eqref{eq:thin} therefore apply
to the required sizes there, with at most a polynomial
factor in $\ell$ relative to $p_*$. The remaining tails
of \eqref{eq:central} are negligible as before. This
justifies the replacement for bounded tests of the lists,
with separated local tests as described above, up to
$o(\cM)$. If one of the ranges of \eqref{eq:G} is missed,
the odds available for the elementary symmetric function
decrease by at least the sum of $1/p$ on that range,
which is $\gg\log\ell$. This improves \eqref{eq:upperH}
by $\ell^{-c''}$ for some $c''>0$ when $u<1$. For $u=1$
use the product of the absence probabilities on that range.
This proves the second assertion of \eqref{eq:count}.

\emph{Identification of the constant.}
For $u=1$ the first formula of \eqref{eq:count} and
\eqref{eq:local} follow from Lemma~\ref{lem:harm},
\eqref{eq:lift} and the progression length $(t-s)X/r$.
For $u<1$ take $E$ to be all primes up to a fixed $R$
containing all bad and prescribed places. Let $b_R$ be
the number present in $d$ on $E$. Set
\[
  V_R(r)=\sum_{\substack{R<p\le e^T\\p\mid r}}1/p,\qquad
  a_R=\lim_{z\to\infty}
      \left(\log\log z-\sum_{\substack{R<p\le z\\p\ {\rm split}}}2/p\right).
\]
On a fixed disk $|z|\le3$ the probability generating
function of the remaining count divided by
$\exp((z-1)\log T)$ is
\[
       \exp\big((1-z)(a_R+V_R(r))+O(1/R)+o(1)\big).
\]
This follows by summing the squares of the parameters in
\eqref{eq:cond}. At fixed $R$ this analytic factor times
$z^{b_R}$ is uniformly bounded on the disk for bounded
$V_R(r)$. Coefficient extraction as in \eqref{eq:hcoef},
now with $j/\log T\to u$, therefore evaluates it at $u$
up to $o(1)$ after division of the probability by $p_*$.
One may truncate $V_R(r)$ first and then remove its bound
by \eqref{eq:upperH} and the moment estimates following
\eqref{eq:excess}, for each fixed $R$.
Omitting $V_R(r)$ and $O(1/R)$ in that evaluation costs
$O((\log R)^{1-u}/R)$ in the limsup of the normalised
integral, by the last tail estimate for \eqref{eq:excess}
and $a_R=\log\log R+o(1)$.

It remains to average
$\exp((1-u)a_R)u^{b_R}$ together with any fixed local
tests. By \eqref{eq:tilt} and \eqref{eq:lift}, before
inserting $u^{b_R}$ the limiting probabilities are
$t_p(a+b)v^{\ind_{a>0}}/C_{p,v}$. Inserting it gives
the factors $Z_p/C_{p,v}$ and the probability law
\eqref{eq:local}. Letting $R$ tend to infinity gives
\eqref{eq:cuv} and the main term in \eqref{eq:count}.
The argument works for each subinterval of the logarithmic
window and all fixed valuations. Their limiting laws have
total mass one, so truncations can be removed.

\emph{Squares and deficits.}
For $\ell^D<p\le X^{1/300}$ outside $\cS$, the proof of
\eqref{eq:sqplain} with \eqref{eq:thin} on the two
middle lists bounds the total relative cost by
$O(\ell^{2C_0-D})+o(1)$. Choose $D>2C_0+2$.
The primes of $\cS$ and those $>X^{1/300}$ already
have negligible cost after division by $\cM$.
For $R<p\le\ell^D$ separate $p$ in the conditional
replacement. The discarded incidences need only be removed
once before summing this upper bound. After replacement
we can omit the restrictions \eqref{eq:central} by
positivity. By \eqref{eq:upperH} and \eqref{eq:lift}
the cost at this prime, divided by $p_*$, is at most
a constant times
\[
 D_{c'}(r)\left(p^{-2}+\ind_{p\mid r}/p+\ind_{p^2\mid r}\right).
\]
Integrate by \eqref{eq:dom} and the designated draw bound
following \eqref{eq:excess}. This gives \eqref{eq:square}.

For $0\le b\le\ell^{1/4}$ the estimates giving
$\Sigma_i 1\ll\cM$ apply uniformly with $i-b$ and
$\Pi_{i-b}(L)$, with the same $u,v$. Indeed the harmonic
calculation and moment upper bounds are uniform there,
and in \eqref{eq:thin} the comparison of Poisson masses
at the two means costs only $\ell^{O(1)}$ for any such
index. The ratios $\Pi_{i-b}(L)/\Pi_i(L)$ are at most
$v_1^b$ for large $X$. All larger deficits taken together
are covered by the first exclusion of \eqref{eq:central}.
This proves \eqref{eq:deficit}.
\end{proof}

\subsect{Domination for tests involving all small primes}
We give one consequence of the proof separately. A fixed
set $E$ may be read to bounded valuation heights. At
the good primes outside $E$ up to $e^T$ one may read
all the presence indicators in $r,d$, as well as $j_0$,
the number of prime divisors of $r$ above $e^T$.
Bad primes are put in $E$. For upper bounds on a test
of these data between zero and one, the measure
$\Sigma_i/\cM$ is dominated, up to $o(1)$ in mass,
by a bounded multiple of the following mixture.
\begin{enumerate}
\item Draw $j_0$ as in \eqref{eq:dom}, retaining only
$j_0\le C_1\log\ell$ for $C_1$ sufficiently large.
\item On $p\le e^T$ use independent pairs of valuations
with probabilities $t_p(a+b)/C_p$. Condition the first
list to have $i-j_0$ presences and, for $u<1$, the
second to have $j$ presences.
\end{enumerate}
Indeed, by the conditional replacement and
\eqref{eq:dom} we get the first conditioning, followed
by \eqref{eq:lift}, with the second count imposed at
cost $1/p_*$ when required. The mass for $j_0$ beyond
the cutoff is negligible by \eqref{eq:upperH} and the
binomial tail. To verify the bounded normalisation
for the second conditioning, the generating function of
the two counts before conditioning is
\[
 \prod_{p\le e^T}
    \frac{\sum_{a,b\ge0} t_p(a+b) z^{\ind_{a>0}}w^{\ind_{b>0}}}{C_p}
          =\exp((z+w-2)\log T)\,H_T(z,w).
\]
The remaining factor converges locally uniformly to
an entire function positive at $(v,u)$ and $(v,1)$.
Use the local linear term $2(z+w-2)/p$ at split primes.
The coefficient argument of \eqref{eq:hcoef} in both
variables shows that the joint mass is comparable to
$\Pi_{i-j_0}(T)\Pi_j(T)$ uniformly, since
$(i-j_0)/\log T\to v$ uniformly here. The marginal mass
is comparable to $\Pi_{i-j_0}(T)$. This proves the
domination. For $u=1$ we can further condition on the
realised size of the second list, keeping
$\ws(d)=\ell+O(\ell^{2/3})$ by \eqref{eq:central}
with an enlarged constant.

\section{Centring a test of the large prime factors}\label{sec:averaging}

We now prepare the second moment on a progression. After
the exchanges in Section~\ref{sec:architecture} we will have
two independent sums on vectors of given angular difference.
We need cancellation in each vector, for either a Liouville
weight or a centred test of the large prime factors.
This section identifies the correct centre. It has to work
on several different intervals of norms and after passage
to primitive vectors.

In the quadratic field $\field$ let $\NN$ also denote the
norm of a nonzero integral ideal. An ideal is primitive if
it has no factor $(m)$ with $m>1$ a rational integer.
Take
\[
  U=L/\ell^{B_1},\quad B_1>6\text{ fixed},\qquad
       b=u\Lambda+O(\ell^{2/3}),\qquad 0<u\le1.
\]
Let $F$ be any complex function of modulus at most one
depending only on the part of its argument supported on
primes with $\log p>U$. It can depend on $X$. Set
\begin{equation}\label{eq:center}
 c_b(F)=
 \frac{\displaystyle\sum_{Y<\NN\ra\le2Y}
                   \Bf_b(\NN\ra)F(\NN\ra)}
      {\displaystyle\sum_{Y<\NN\ra\le2Y}\Bf_b(\NN\ra)} .
\end{equation}
Both sums use all integral ideals. We allow in addition
a test on smaller primes. Fix any set $\PP_0$ of split primes with
$\ell^{7/10}\le\log p\le\ell^{19/10}$ and put
$S_0(n)=\{p\in\PP_0:p\mid n\}$. This set may be empty.
Its range lies strictly between the two prime ranges
of \eqref{eq:G}. For any function $V_0$ of modulus at
most one on the pairs of a nonnegative integer and
a subset of $\PP_0$, set
\begin{equation}\label{eq:angularweights}
 W(n)=\Bf_b(n)G(n)V_0(\wz(n),S_0(n))\big(F(n)-c_b(F)\big).
\end{equation}
Here $G$ is as in \eqref{eq:G}. The letter $b$ specifies
a count and will be called $j_1$ in the application.
We require uniformity over $F,V_0$. An example of $F$
is the indicator of having exactly $c$ primes above
$e^T$. On a progression the centred estimate will then
give a distribution for this count, from which we will
recover the signs.

\begin{lem}\label{lem:centre}
For fixed $C_1>0$, $m\le\ell^{C_1}$,
$Y\ell^{-C_1}\le Z\le Y\ell^{C_1}$ and $1\le b_0\le 2$,
the weight $W$ in \eqref{eq:angularweights} satisfies
\begin{equation}\label{eq:centre}
 \sum_{\substack{Z<\NN\ra\le b_0Z\\
              \ra\ \prim,\ (\NN\ra,m)=1}} W(\NN\ra)
                              \ll_D Z\ell^{-D}
\end{equation}
for every fixed $D>0$, uniformly in $F,V_0$.
We may drop primitivity, the coprimality test or either
of the two presence conditions in $G$. For fixed $m$
the estimate also holds for $W=\lambda$ alone.
\end{lem}

\begin{proof}
\emph{The lists on ideals.}
The number of integral ideals of norm at most $V$ is
$\kappa V+O(\sqrt V)$ for some $\kappa>0$, by the
hyperbola method for $1*\chi$. For multiples of $\rd$
replace $V$ by $V/\NN\rd$. In any interval
$(V,b_0V]$ with $X^{4/5}\le V\le X^{6/5}$ we may
therefore read the lists of prime ideals over $\cS$
and the ranges of \eqref{eq:G}. The proof of
Lemma~\ref{lem:lists} applies with independent
probabilities $1/p$ for the two ideals over $p$.
The probability on the norm is $2/p-1/p^2$. It follows that
\begin{equation}\label{eq:ideal}
 \sum_{V<\NN\ra\le b_0V}\Bf_b(\NN\ra)
             =\kappa(b_0-1)V+O_N(VL^{-N}) .
\end{equation}
In particular the denominator of \eqref{eq:center}
is asymptotic to $\kappa Y$. Given $D_1>B_1+2$ define
a third range of split primes
\begin{equation}\label{eq:P3}
       \PP_3:\qquad L/\ell^{D_1}<\log p\le L/\ell^{B_1+1}.
\end{equation}
They belong to $\cS$ and leave $F$ unchanged on multiplication.
The contribution in \eqref{eq:ideal} with no prime from
$\PP_3$ is
\begin{equation}\label{eq:missing}
        \ll V\ell^{-u(D_1-B_1-1)+o(1)} .
\end{equation}
Indeed conditioned on $b$ draws, the range has mass
$((D_1-B_1-1)\log\ell+o(1))/\Lambda$ per draw.
This also holds for intervals of small relative length
with the same additive error in \eqref{eq:ideal}.

\emph{Changing scale without varying $F$.}
We show first that
\begin{equation}\label{eq:scaling}
 \frac1Z\sum_{Z<\NN\ra\le b_0Z}\Bf_b(\NN\ra) F(\NN\ra)
    =\frac{b_0-1}Y\sum_{Y<\NN\ra\le2Y}\Bf_b(\NN\ra)F(\NN\ra)
                                +O_D(\ell^{-D})
\end{equation}
even for $|\log(Z/Y)|\le \ell^8$.
Take $D_1$ large enough that \eqref{eq:missing} is
$O(V\ell^{-2D-10})$. Count an ideal divisible by
prime ideals over $\PP_3$ by giving equal weight to all
such prime divisors. Write $w_3(\ra)$ for their number.
Factoring one out, the unnormalised sum on the left is
\begin{equation}\label{eq:scaleprime}
 \sum_{\rb}
  \frac{\ind_{|S(\NN\rb)|=b-1}\,F(\NN\rb)}
       {p_b(1+w_3(\rb))}
  \sum_{\substack{\NN\rp=p\in\PP_3\\Z/\NN\rb<p\le b_0Z/\NN\rb}}1
       +O_D(Z\ell^{-2D-9}).
\end{equation}
In this formula prime ideals are denoted by $\rp$. A
repeated rational prime gives an error bounded by the
count with $p^2\mid\NN\ra$ for $p\in\PP_3$, allowing
a factor $L^{O(1)}$ for weights and choices. The count
is $\ll Z\sum_{p\in\PP_3}p^{-2}$ by taking multiples.

We can keep the same set of cofactors for $Z$ and $Y$.
Require that $\log(Y/\NN\rb)$ lie inside the interval
in \eqref{eq:P3} and at distance $>2\ell^8$ from its
ends. Deleting the boundary contributions costs
$O(Z\ell^{D_1+8}/L)+O_N(Z L^{-N})$ by reinsertion
and \eqref{eq:ideal} with one of the $b$ positions in
a boundary interval. This uses
$\sum_{\log p\in[t,t+h]}1/p\ll (h+1)/t$ by Chebyshev.
For the remaining $\rb$ the prime number theorem in
fixed progressions gives the inner count in
\eqref{eq:scaleprime} as
\[
 \frac{Z}{\NN\rb\,\log(Y/\NN\rb)}
                 \left(b_0-1+O_D(\ell^{-2D-10})\right).
\]
The two ideals over each split prime account for the
coefficient one. Replacing the logarithm here costs
a relative $O(\ell^{D_1+8}/L)$. By \eqref{eq:ideal}
with $F=1$, $Z=Y$, $b_0=2$, positivity bounds the
sum of the main term majorants divided by $Y$ by a
constant. This proves \eqref{eq:scaling}.

For primitivity, omit first the exclusions of $(p)$ for
$p>\ell^{E_1}$ with $E_1>D+2$. Their total cost for
$p\le X^{1/20}$ is $\ll Z\ell^{-E_1}$ by
\eqref{eq:ideal} at scale $Z/p^2$. If $p\in\cS$,
use counts $b,b-1$ with denominator $p_b$, since
$p_{b-1}\ll p_b$. For larger primes use the pointwise
bound and count multiples. All remaining tests for the centred weight,
including $V_0(\wz,S_0)$, are functions of the local indicators
of prime ideals dividing $\ra$ over $p\le Z_0$, adding
the square of the ramified ideal where necessary to
read $(p)\mid\ra$. Expand in products of these indicators
by successive differences. On combining conditions at
one prime each term specifies divisibility by an ideal
whose local exponent is bounded. For rational support
$q$, the number of possibilities and the coefficient
bounds are both $\le C^{\omega(q)}$ for an absolute
constant $C$. Thus the sum of absolute coefficients
divided by the corresponding ideal norms is at most
\[
           \prod_{p\le Z_0}(1+C'/p)\ll\ell^{O(1)} .
\]
Terms supported on more than $\lfloor\ell^2\rfloor$
primes cost less than any power of $L^{-1}$ relatively,
by counting multiples with the pointwise bound
$O(1/p_b)$ and using the factorial tail with parameter
$O(\log\ell)$. The other extracted divisors have
logarithm $O(\ell^6)$ and leave $\Bf_b$ and $F$ unchanged.
Applying \eqref{eq:scaling} at higher precision to
$F$ and to one gives \eqref{eq:centre} for the centred weight.

\emph{The unweighted progression problem.}
For Theorem~\ref{th:plain} we need $W=\lambda$ and
fixed $m$. The series over primitive ideals with
$(\NN\ra,m)=1$ and weight $\lambda(\NN\ra)$ is
\[
  \frac1{\zeta_{\field}(s)}
      \prod_{p\ \mathrm{unramified}}(1-p^{-2s})^{-1}
      \prod_{p\mid m} L_p(s)^{-1}
       \qquad(\Re s>1),
\]
where $L_p$ is the primitive local series before imposing
coprimality. With $x=p^{-s}$ it is $(1-x)/(1+x)$,
$1$ and $1-x$ at split, inert and ramified primes
respectively. This follows by allowing positive powers
of only one prime ideal above a split prime, and only the
first power at a ramified prime. Thus the multiplier of
$\zeta_{\field}^{-1}$ has absolutely summable coefficients
on $\Re s=3/4$. We use
\[
       \sum_{\NN\ra\le V}\mu_{\field}(\ra)\ll_N V(\log V)^{-N}
                                      \quad(V\ge2)
\]
for ideal M\"obius in the fixed field. This is the classical
prime ideal theorem in M\"obius form. It follows also by
Mellin inversion of $1/\zeta_{\field}$, smoothing both
endpoints on relative scale $(\log V)^{-2N-4}$, using
the classical zero-free region up to any fixed power of
$\log V$ and truncating there at a sufficiently large
such power. On that contour the reciprocal is bounded
by a fixed power of $\log V$ in the half-width strip,
and the end errors follow by counting ideals.

Convolve with the multiplier, truncating it at norm
$Z^{1/2}$ and bounding the tail by absolute convergence
on the indicated line. This proves \eqref{eq:centre}
for $\lambda$ and completes the proof.
\end{proof}

\section{Angular sums with a residue condition}\label{sec:angles}

Write $e(t)=\exp(2\pi i t)$. Let $P_m$ be the period in
$\ang$ of units congruent to one modulo $m\OO$, required
to be totally positive in the real case. For the trivial
group in the imaginary case this means $2\pi$. Let
$P_1$ refer to all units with the same sign condition.
Then $g=P_m/P_1$ is a positive integer $\le m^2$.
In this section $z\in\OO$ is primitive, meaning its two
integral coordinates are coprime. In a real field we
require $z$ totally positive. Specify one residue of $z$
modulo $m\OO$, possibly a nonunit. Take one half-open period
of length $P_m$ and the norm range $(Z,b_0Z]$, $1\le b_0\le2$.
For a weight $W$ write
\[
             S_h(W)=\sum_z W(\NN z)e(h\ang(z)/P_m).
\]

\begin{prop}\label{prop:angle}
Let $C_1>0$ be fixed.
\begin{enumerate}
\item For $W$ of \eqref{eq:angularweights},
$K=L^\beta$ with $I(u)<\beta<1$, $m\le\ell^{C_1}$
and $Y\ell^{-C_1}\le Z\le Y\ell^{C_1}$, we have
\begin{equation}\label{eq:angle}
              \sum_{|h|\le X\ell^{C_1}}|S_h(W)|^2
                         \ll_D Z^2\ell^{-D}
\end{equation}
for every fixed $D>0$, uniformly in the weight parameters,
residue, interval and modulus in these ranges.
\item With $W=\lambda$, $m$ fixed, $Z\asymp Y$ and
$K\to\infty$ with $K\le L$,
\begin{equation}\label{eq:angleplain}
              \sum_{|h|\le C_1X}|S_h(\lambda)|^2=o(Y^2).
\end{equation}
\end{enumerate}
\end{prop}

We prove the proposition in this section and the next.
We use the short-interval method of Matom\"aki and
Radziwi\l\l~\cite[Section 5, Lemma 12]{MR} in the angular setting, compare
J\"arviniemi and Ter\"av\"ainen~\cite[Theorem 2.1, Lemmas 2.2 and 3.2]{JT} and
\cite[Theorem 3.1]{Farey}. For the rare counts here,
using only the spacing of angles in the first step would
lose a factor $1/p_b$. We give the substitute first.

\subsect{Characters and fixed lattices}
Let $\psi$ extend $e(\ang(z)/P_1)$ from narrow principal
fractional ideals $(z)$ to all fractional ideals.
Such an extension exists by adjoining generators of the
finite quotient and taking roots in the circle.
For each $0\le h_0<g$ extend $e(h_0\ang(z)/P_m)$ from
the principal narrow ray subgroup at $m$ to the group
of fractional ideals prime to $m$, calling it $\Psi_0$.
Take $\Psi_0=1$ for $h_0=0$.
At $h=h_0+gk$ the characters needed are
\begin{equation}\label{eq:character}
                     \Psi_h=\Psi_0\chi_0\psi^k
\end{equation}
where $\chi_0$ runs over characters of the narrow ray
class group modulo $m\OO$. Their prescribed action on
the principal subgroup makes these unitary Hecke characters.

To reduce the sum to ideals, fix the factor $\rd$ of $(z)$
above the rational primes of $m$ and write $(z)=\rd\ra$.
Both factors are primitive and $(\NN\ra,m)=1$. On a
fixed ray class of $\ra$ the sum of phases of the admissible
generators equals $\Psi_0(\ra)\psi^k(\ra)$ times a constant
of modulus at most $g$. Indeed between two ideals of that
class multiplication by a totally positive generator
of their quotient, congruent to one at the modulus, gives
a bijection of the generators after returning to the period.
This also preserves nonunit residues. Expand the constants
by ray class characters. There are $O_{\field}(m^2)$
classes. The Fourier coefficients can depend on $k$,
but their uniform bounds allow Cauchy's inequality
before summing the squares. For \eqref{eq:angularweights}
the factor $\rd$ translates the first argument of $V_0$
and does not affect $G,F$ or $\Bf_b$, since
all its primes have size $\le\ell^{C_1}$. No prime of $m$
belongs to $\PP_0$. For $\lambda$ alone the extracted
factor gives the constant sign $\lambda(\NN\rd)$.

For sums over $\ra$ with $h_0,\chi_0$ fixed only
$\psi^k$ varies. Split such sums into ordinary narrow
classes. On one class take a fixed integral ideal $\rb$
of the inverse class. Represent $\ra\rb=(z_1)$ by its
generator in a period $P_1$. The points $z_1$ belong to
the fixed lattice $\rb$. Primitivity of $\ra$ means
exactly primitive coordinates there, since
$z_1\in p\rb$ is equivalent to $\ra\subset(p)$.
The form $\NN z_1/\NN\rb$ is integral, and its
discriminant is the field discriminant by the index
of the lattice. The phase $\psi^k(\ra)$ is
$e(k\ang(z_1)/P_1)$ times a factor of modulus one
depending only on the class and $k$. We can therefore
work on a fixed period even when the real period $P_m$
is long.

\begin{lem}\label{lem:band}
For primitive ideals $\ra$ of norm in $(V,2V]$,
$X^{4/5}\le V\le X^{6/5}$, take
$|a_\ra|\le\Bf_b(\NN\ra)$. For any interval of integers
$\cI$ of length $J_1\ge1$ with $V/J_1\le L^{C_2}$,
\begin{equation}\label{eq:band}
   \sum_{k\in\cI}\abs{\sum_\ra a_\ra\psi^k(\ra)}^2
                           \ll V^2+J_1V/p_b .
\end{equation}
The same holds for bounded coefficients with $p_b$ replaced
by one. For the weighted estimate, the $V^2$ term can be
multiplied by the following factors if the coefficients
are supported on the indicated sets, up to $O_N(V^2L^{-N})$.
\begin{enumerate}
\item A relative interval of length $\delta$ in the norm
gives the factor $\delta$.
\item A square of a split prime in $\PP_i$ in the norm
gives $\sum_{p\in\PP_i}p^{-2}$ for $i=1,2,3$.
\item Absence of primes from $\PP_3$ gives
$\ell^{-u(D_1-B_1-1)+o(1)}$.
\end{enumerate}
Bounded shifts of $b$ with the original denominator $p_b$
are permitted.
\end{lem}

\begin{proof}
Work on each of the fixed lattices just described.
Primitive rays up to norm $2V$ have spacing $\gg1/V$
in $\ang/P_1$ on the circle. After returning across an
endpoint a nonparallel pair has nonzero integral determinant.
The sine or hyperbolic sine of the angular gap times
$O(V)$ bounds this determinant. Parallel points give the
same primitive ray, with at most bounded multiplicity.
Thus the ordinary additive large sieve gives
\begin{equation}\label{eq:ordinary}
   \sum_{k\in\cI}\abs{\sum_\ra a_\ra\psi^k(\ra)}^2
                  \ll(V+J_1)\sum_\ra |a_\ra|^2
\end{equation}
even up to norm $2V$. This follows also by duality by
integrating $|T|^2$ on disjoint intervals about these
points for a trigonometric polynomial of degree $O(J_1)$,
with error bounded by the integral of $2|TT'|$.
By \eqref{eq:ideal} this proves the required estimates
when $J_1\ge V$.

For $J_1<V$ absorb the centre into the coefficients and
integrate the square of a moving sum of angular width
$1/(4J_1)$ on the circle. Its interval Fourier coefficient
has modulus $\gg1/J_1$ on the required range, so Parseval
bounds the left side by
\[
        \ll J_1\!\!\!\sum_{\|\theta_\ra-\theta_{\ra'}\|
                                    \le1/(4J_1)}
                       |a_\ra a_{\ra'}|,\qquad
                \theta_\ra=\ang(z_1)/P_1 .
\]
Coincident rays contribute $O(J_1 V/p_b)$.
All remaining pairs have a nonzero determinant of
absolute value $O(V/J_1)$, after one of boundedly many
unit returns. At a fixed determinant use Lemma~\ref{lem:box}
with scale $V$, exchanging the columns or reflecting
coordinates for the sign. By the list argument in
Lemma~\ref{lem:lists}, the two middle lists have the
independent model up to $O_N(L^{-N})$ since
$V/J_1\le L^{C_2}$. In particular for each such determinant we have
$\sum_{\ra,\ra'}\Bf_b(\NN\ra)\Bf_b(\NN\ra')\ll V$
on these pairs.

For a shorter norm interval on the first vector use
the grid of Lemma~\ref{lem:grid} at scale $V$ for
the first norm. Its normalised gradient is bounded
below on the compact region. The same proof works here
with determinant $\ll L^{C_2}$ in place of one, since
only the first vector is cut. For a square at a split
prime, the first vector is uniform primitive locally,
also if the prime divides the determinant. Thus its
square condition costs $O(p^{-2})$. If $p\in\cS$ use
the remaining lists with the count shifted by one
on the first vector, and, for an upper bound, either
count on the other. The determinants are units there.
The primes of $\PP_1,\PP_2$ are outside the lists, so
one can impose the extra condition separately. All
products and extra prime squares here have the same
$X^{o(1)}$ cost as in Lemma~\ref{lem:lists}, with the
square read on activation, or with the additional
condition summed with mean $O(p^{-2})$. Absence on
$\PP_3$ uses \eqref{eq:missing} on the first list.
Summing the nonzero determinants proves the estimates.
\end{proof}

\subsect{A sparse family and a prime sum}
The following estimates are versions of
\cite[Lemmas 5.2 and 5.3]{Farey} and
\cite[proof of Lemma 7.1]{Quad}. We specify the
uniformities used here.

\begin{lem}\label{lem:sparse}
There is $\eta>0$ depending only on the field such that
for $V^{9/10}\le Z'\le V$, $\cT\subset[-V,V]\cap\Z$ of
size $\le V^\eta$ and coefficients on ideals of norm
in $(Z',2Z']$,
\begin{equation}\label{eq:sparse}
       \sum_{k\in\cT}\abs{\sum_\ra a_\ra\psi^k(\ra)}^2
                                    \ll Z'\sum_\ra|a_\ra|^2 .
\end{equation}
\end{lem}

\begin{proof}
By duality we can enlarge the set of generators in a
fixed ordinary class to the entire lattice $\rb$ in the
norm range and a full period $P_1$, omitting all congruence
and primitivity conditions. Diagonal entries of the
Gram matrix are $O(Z')$. For a nonzero frequency difference
$h'$ of size at most $(Z')^{1/4}$, compare with the area
integral, zero by the constant Jacobian in norm and angle.
The error is $O((1+|h'|)\sqrt{Z'})$ by the boundary
length and the gradient bound.

For larger $|h'|$ write the lattice as finitely many
translates of a fixed integer multiple of an integral
basis lattice with basis $1,\xi$. On lines of fixed
second coordinate, the third derivative of the phase
in the first index has absolute value a fixed constant
times
\[
 |h'|\,(\NN z_1)^{-3/2}
 \begin{cases}
       |\sin(3\ang(z_1))|&\Delta<0,\\
       |\sinh(3\ang(z_1))|&\Delta>0 .
 \end{cases}
\]
This follows by differentiating the logarithm three
times. Remove the region where the angular factor is
$\le (Z')^{-1/16}$, containing
$O((Z')^{15/16}+\sqrt{Z'})$ points. On dyadic ranges
of the remaining factor the derivative has magnitude
comparable to $\Lambda_1$ with
$(Z')^{-3/2+3/16}\ll\Lambda_1\ll (Z')^{10/9-3/2}$.
There are boundedly many intervals per line per range.
The third derivative test gives on each
\[
       O\big((Z')^{1/2}\Lambda_1^{1/6}
                       +(Z')^{1/4}\Lambda_1^{-1/6}\big).
\]
Indeed difference to order $\lfloor\Lambda_1^{-1/3}\rfloor$
and apply the second derivative test at shift $s_1$ with
derivative of size $s_1\Lambda_1$, using the trivial
bound on shorter intervals. After summing over the
$O(\sqrt{Z'})$ lines and logarithmically many ranges
this saves a fixed power of $Z'$. Taking $\eta$ small,
the absolute row sum is $O(Z')$, which proves the lemma.
\end{proof}

\begin{lem}\label{lem:prime}
With \eqref{eq:character}, $|h|\le X\ell^{C_1}$,
$m\le\ell^{C_1}$ and $(h,\chi_0)\ne(0,1)$, one has
\begin{equation}\label{eq:prime}
 \sum_{\substack{D_0<\NN\rp\le D'_0\\
                        \NN\rp\ {\rm a\ split\ prime}}}
                    \Psi_h(\rp)\ll_{N,D_1,C_1}D_0L^{-N}
\end{equation}
for $\log D_0\ge L/\ell^{D_1}$, $D_0<D'_0\le 2D_0\le 4X$,
for any fixed $N,D_1>0$.
\end{lem}

\begin{proof}
Use the zero-free strip \eqref{eq:strip} of
Appendix~\ref{sec:strip} with $B_0>D_1+2$ and $A_0>C_1$
to be chosen. The type is $\xi=2\pi h/P_m$.
Set $\delta=\ell^{B_0}/L$. For $|\Im s|\le L^{A_0}$
and $\Re s\ge1-\delta/100$ the logarithmic derivative
is $O(L^3)$. Indeed, take disks of radius $\delta/12$
centred at real part $1+\delta/40$. The Euler product
bounds the central logarithm by $O(\ell)$, and
$O_{A_0,B_0}(L)$ bounds its real part above on the disk
by the estimates in the appendix. Borel--Carath\'eodory
and Cauchy's inequality give the bound in a concentric
disk of radius $\delta/24$. Further right use the Euler
product directly.

Smooth the ideal von Mangoldt sum at both ends on scale
$D_0L^{-B_2}$ with $B_2>N+4$. By counting ideals the
end cost is $O((D_0L^{-B_2}+\sqrt{D_0})L)$. This suffices
directly if the interval is shorter than twice the
transition scale. For a smooth cutoff in the normalised
variable the Mellin transform on $1/2\le\Re s\le2$ is
$\ll_j L^{jB_2}(1+|\Im s|)^{-j}$ for every fixed
integer $j\ge0$. Start on $1+1/L$ and move to
$1-\delta/100$ to height $L^{A_0}$. Take
$A_0>C_1+2B_2+N+10$. The bound with $j=2$ makes
the tails and horizontal segments $O(D_0L^{-N-2})$.
The new vertical integral is
\[
  \ll D_0 L^{A_0+3}
               \exp(-\ell^{B_0-D_1}/100).
\]
Removing prime powers and degree-two primes costs
$O(\sqrt{D_0}L^2)$. Partial summation proves
\eqref{eq:prime}.
\end{proof}

\section{Factoring the angular sums}\label{sec:removal}

We complete Proposition~\ref{prop:angle}. In the reduction
\eqref{eq:character} we must first bound the cost of the
part of $(z)$ above $m$. In what follows the Euclidean
norm on the set of frequencies is denoted by $\|\cdot\|_2$.

\subsect{Removing factors above the modulus}
Put $J_1=X\ell^{C_1}$ in the weighted case. Suppress
powers $\ell^{O_{C_1}(1)}$ for the moment, for the number
of character and frequency classes and their coefficients.
For $d_0=\NN\rd\le X^{1/20}$ put $V=Z/d_0$.
Lemma~\ref{lem:band} gives the bound
\begin{equation}\label{eq:mcomp}
                         \ll V+\sqrt{J_1V/p_b}
\end{equation}
on the Euclidean norm, since $V/J_1\le L^{O(1)}$.
The sum of $1/\sqrt{d_0}$ over $\rd$ is at most
$\prod_{p\mid m}(1-p^{-1/2})^{-2}\ll\ell^{O_{C_1}(1)}$.
For $d_0>\ell^{E_1}$ the sum of $1/d_0$ thus gains
$\ell^{-E_1/2}$. The second term of \eqref{eq:mcomp},
after summation and division by $Z$, saves a power
of $L$ since
\[
             \sqrt{J_1/(Zp_b)}=L^{(I(u)-\beta)/2+o(1)}.
\]
For $d_0>X^{1/20}$, $d_0\le 2Z$, use
\eqref{eq:ordinary} with the maximum $O(1/p_b)$ to get
$\ll p_b^{-1}(V+\sqrt{J_1V})$. Now the sum of $1/\sqrt{d_0}$
gains a power of $X$ by the same product at exponent $1/4$.
This permits us to keep $d_0\le\ell^{E_1}$ for $E_1$
as large as needed. For the unweighted case with fixed $m$
and $J_1=C_1X$ use \eqref{eq:ordinary} directly.
The resulting tail after division by $Z$ is
$O_m(R^{-1/2}+K^{-1/2})$ for $d_0>R$. Here $R$ will be
fixed before $X\to\infty$.

We are left with sums over primitive ideals $\ra$ coprime
to $m$, in $(V,b_0V]$, with characters \eqref{eq:character}.
At $(h,\chi_0)=(0,1)$ Lemma~\ref{lem:centre} applies.
For $\lambda$ alone at fixed $m$ the signed mean in
its proof applies with the coprimality test only.
All remaining frequencies have the prime estimate
\eqref{eq:prime}. We treat one class $h_0\bmod g$ and
one $\chi_0$ at a time.

\subsect{The cost of a high power}
We give the power bound that permits us to move from
one prime range to the next. Let $P(k)$ be an angular
sum with phase $\psi^k$ over prime ideals of split prime
norm in $(D_0,2D_0]$, $D_0\ge2$, and $R(k)$ a sum with
the same phase over primitive ideals of norm at most
$V_0'$. Coefficients have modulus at most one.
If $Z'=D_0^l V_0'\ge V$ and $l\ge1$ is an integer, then
\begin{equation}\label{eq:power}
   \sum_{|k|\le V}|P(k)^l R(k)|^2
       \ll (Z')^2\exp(C l\log(2l))(1+l\log(2D_0))^2 .
\end{equation}
Here the constant is independent of $l$.

For the proof, as in \cite[Lemma 6.2]{Farey}, write
$\rb\rr=(a)\rv$ with $\rb$ the product of $l$ primes
and $\rr,\rv$ primitive, $a$ a positive integer.
Multiplication by $\bar\rb$ shows that $a\mid\NN\rb$
by primitivity of $\rr$. If $\nu$ counts distinct prime
ideals in the chosen range, the coefficient at $(a)\rv$
is therefore at most $(C l+\nu(\rv))^l$ in modulus.
Indeed $\nu((a))\ll l$ by norm comparison and each
ordered choice fixes $\rr$. For $Z''\ge1$ we have
$\sum_{\NN\rv\le Z''}\exp(\nu(\rv))\ll Z''$ by expanding
in divisors and counting their multiples, since the
reciprocal sum over a dyadic prime range is bounded.
Consequently the sum of the squares of the coefficient
bounds is $\ll Z''(C'l)^{2l}$, by $x^{2l}\le(2l)!\exp x$.
Group first by $\rv$, using $\psi((a))=1$. With
$M_0=(2D_0)^l$ the sum of the squares of the grouped
coefficients is at most
\[
  \ll \left(\sum_{a\le M_0}1/a\right)
          \sum_{a\le M_0} a\,\frac{2^lZ'}{a^2}(C'l)^{2l}.
\]
Applying \eqref{eq:ordinary} up to norm $2^l Z'$ gives
\eqref{eq:power}.

\subsect{Three prime ranges for the weighted sums}
Fix any required precision $D_2>0$. Use $\PP_1,\PP_2$
of \eqref{eq:G} and $\PP_3$ of \eqref{eq:P3}, choosing
$u(D_1-B_1-1)>2D_2+10$. In each range separately let
$w_i(\ra)$ count its distinct prime ideal divisors.
Partition logarithms of prime norms into intervals of
length at most $\delta=\ell^{-2D_2-10}$, using equal
lengths apart from the last. Denote the lower endpoint
in norm by $D'$. Write $P_{D'}(k)$ for the sum of
$\Psi_h(\rp)$ over that interval and all indicated
prime ideals.

We apply the prime-divisor identity of Ramar\'e separately
in each range. In the corresponding sum $R_{D'}(k)$
over primitive ideals $\rr$ coprime to $m$ take
$V/D'<\NN\rr\le b_0V/D'$ and character $\Psi_h(\rr)$.
Divide the weight by $1+w_i(\rr)$ and make the following
changes in \eqref{eq:angularweights}.
\begin{itemize}
\item For $i=1,2$ omit the requirement of presence
in $\PP_i$ and replace
$V_0(\wz,S_0)$ by $V_0(\wz+1,S_0)$.
\item For $i=3$ keep $G$ and replace $\Bf_b$ by
$\ind_{|S|=b-1}/p_b$.
\end{itemize}
The tests $F$ and $S_0$ are unchanged at every removal. For sufficiently large $X$,
the ranges avoid every prime dividing $m$.
If $\ra=\rp\rr$ is primitive, its rational prime $p=\NN\rp$
occurs only once and the norm conditions agree, this
procedure gives the original weight divided by $w_i(\ra)$.
Thus the sum over the possible removals restores the
weight when there is at least one choice. Let $S(k)$ be
the original ideal sum. For each of the three ranges
we claim
\begin{equation}\label{eq:remove}
 \sum_{|h|\le J_1}
     \abs{S(k)-\sum_{D'}P_{D'}(k)R_{D'}(k)}^2
                             \ll V^2\ell^{-D_2}
\end{equation}
within the frequency class being treated.

On primitive products, errors are supported on the two
norm boundaries of relative width $O(\delta)$, a repeated
prime, or absence of the third range. The first two ranges
cost nothing for absence because $G$ requires their presence.
At repetitions each choice has reciprocal weight at most
$1/w_i(\ra)$, and the changes in the count from reinsertion
are bounded. All error coefficients are therefore dominated
by a bounded sum of the weights of Lemma~\ref{lem:band}
with shifted indices. That lemma gives the claim for these
errors, including the term
$J_1/(Vp_b)=L^{I(u)-\beta+o(1)}$ after normalisation.

A nonprimitive product has the form $\rp\rr=(p)\rv$,
with $\rv$ primitive since $\rr$ is primitive.
For each fixed $p,\rv$ there are at most two choices
of $\rp$ and then $\rr$ is determined. The coefficients
on $\rv$ are bounded by a constant times the same
weights with bounded shifts. Absorb the character on
$(p)$, constant in $k$. For $\PP_1$ we have
$p^2=L^{o(1)}$. Lemma~\ref{lem:band} at scale $V/p^2$
bounds the Euclidean norm by $O(V/p^2)$, using
$V p_b/(p^2 J_1)\to\infty$. For the two other ranges
\eqref{eq:ordinary} and \eqref{eq:ideal} give
\[
     \ll \frac V{\sqrt{p_b}}
            \left(\frac1{p^2}+\frac1p\sqrt{\frac{J_1}V}\right).
\]
Here $p>\exp(\ell^2)$ and $\sum 1/p\ll\ell$. The sum
over $p$ of these norm bounds saves every power of
$\ell$ relative to $V$. This completes \eqref{eq:remove}.

\subsect{Choosing the range at a frequency}
Fix a small $\alpha>0$ with $4\alpha<\eta$ in
Lemma~\ref{lem:sparse}. If
$|P_{D'}(k)|\le (D')^{1-\alpha}$ on every interval
of $\PP_1$, use \eqref{eq:remove} there.
The norm of $R_{D'}$ over the whole frequency range
is $O(V/D')$ by Lemma~\ref{lem:band}, since
$D'=L^{o(1)}$. The saving
$\exp(-\alpha\ell^{3/10})$ pays for all $\ell^{O_{D_2}(1)}$
intervals and the desired precision.

On the remaining frequencies use $\PP_2$ if
$|P_{D'}(k)|\le (D')^{1-2\alpha}$ on every interval
of that range. Fix an interval beginning at $D_0$
where the first test failed, and one beginning at
$D'$ in $\PP_2$. With $l=\lceil\log D'/\log D_0\rceil$
we have
\[
 |P_{D'}(k)R_{D'}(k)|
 \le (D')^{1-2\alpha}D_0^{-l(1-\alpha)}
                      |P_{D_0}(k)^l R_{D'}(k)|.
\]
As $D'\le D_0^l\le D'D_0$, use \eqref{eq:power} with
$V_0'=2V/D'$, allowing a factor $O(1/p_b)$ in the
coefficient bound for $R_{D'}$. Here $|k|\le V$ for
large $X$. The sum of squares divided by $V^2$ is
bounded by
\[
   \exp\{-2\alpha\log D'+2\alpha\log D_0+
                              O(l\log(2l)+\ell)\}.
\]
Indeed the factor $D_0^l$ of the power estimate cancels
all but the exponent $\alpha l$ in the denominator
before squaring. We have
$l\log(2l)\ll (\log D')\log\ell/\ell^{3/10}$
and $\ell=o(\log D')$. Taking the union over $D_0$
and summing over $D'$ still saves every power of $\ell$.

If the second test also fails, apply \eqref{eq:power}
to that interval alone with $l=\lceil\log V/\log D'\rceil$
and $R=1$. Then $(D')^l=V^{1+o(1)}$ and
$l\log(2l)=o(\log V)$. There are at most
$V^{4\alpha+o(1)}$ remaining frequencies, including the
union over the intervals. Apply \eqref{eq:remove}
in $\PP_3$ on this set. For each of its intervals the
norm of $R_{D'}$ is $O(V/(D'p_b))$ by
Lemma~\ref{lem:sparse} since $D'=V^{o(1)}$.
Lemma~\ref{lem:prime} saves any fixed power of $L$
on $P_{D'}$ at the nonprincipal characters being
considered. This pays for $1/p_b$ and the
$O(L\ell^{2D_2+10})$ intervals.
Thus \eqref{eq:remove} yields the required precision.
We choose $E_1$ first for the tail above the modulus,
then $D_2$ large enough to pay for all remaining
coefficients, classes and divisors $\rd$ and finally
$D_1$ for \eqref{eq:missing}. This proves
\eqref{eq:angle}.

\subsect{Arbitrarily slow growth of the progression length}
For \eqref{eq:angleplain} all moduli and the retained
$\rd$ are fixed. We supply the change of prime ranges
needed without a power gap between $V$ and the frequency
bound. This follows the iteration of
\cite[Section 7]{Farey}. For each ideal sum it suffices to
bound the limsup of the squared norm divided by $V^2$
on $|k|\le V/H$ as $H\to\infty$. Indeed $V/X\to\infty$.
Treat the principal character separately as above.

Take split prime ideals away from $m$ in
$B_2<\log p\le B_3\le(\log V)/10$, with $B_2$ sufficiently
large, and partition with log step $0<\delta\le1/4$.
Use the same removal with $W=\lambda$ alone, no extra
presence tests, and put $M_2=\sum_{\rp}1/\NN\rp$
in this range. For $M_2\ge1$ the squared error, now
over $|k|\le V$, is at most
\begin{equation}\label{eq:plainerror}
             \ll V^2(M_2^{-1}+\delta+B_2^{-1}+V^{-1/5}).
\end{equation}
For absence, count all ideals of norm at most $3V$ with
$(w-M_2)^2/M_2^2$, where $w$ counts distinct prime
ideals of the range. Counting multiples of one or two
of them gives $O(V/M_2+V^{4/5})$, since the distinct
prime main terms factor. Boundary intervals contain
$O(V\delta+\sqrt V)$ ideals and repeated primes cost
$O(Ve^{-B_2})$. Use \eqref{eq:ordinary} on primitive
ideals. In the nonprimitive terms group $(p)\rv$ over
$p$ on each primitive $\rv$ \emph{before} using
\eqref{eq:ordinary}. The sum of the squared grouped
coefficients is
\[
       \ll V\sum_{p,q\ge e^{B_2}}\frac1{\max(p,q)^2}
                                      \ll V/B_2 ,
\]
where $p,q$ are primes. The last bound follows by
Chebyshev on dyadic intervals for the maximum.
This proves \eqref{eq:plainerror}.

Choose a large fixed $B'_1$, put $B'_{j+1}=(B'_j)^4$,
and stop at the first $j$ with $B'_j\ge C_*\log\log V$.
Take $H=\exp(2(B'_1)^2)$. At stage $j$ use
\[
     B_2=B'_j,\quad B_3=(B'_j)^2,\quad
          \delta=(B'_j)^{-2},\qquad
          a_j=a_*(1-1/(j+1)).
\]
Assign a frequency to the first stage where
$|P_{D'}(k)|\le (D')^{1-a_j}$ throughout that stage.
By Mertens' estimate $M_2\gg\log B'_j$. The sum of
the normalised squared errors over the stages is
$O(1/\log B'_1)+o(1)$ by \eqref{eq:plainerror}.
At the first stage $D'\le H$, so \eqref{eq:ordinary}
saves a factor $\exp(-a_1 B'_1)$ in the norm relative
to $V$ per interval.

At each later stage take a failing interval $D_0$ at the
preceding stage. The power argument above now bounds the
normalised sum of squares for fixed $D_0,D'$ by
\[
 \exp\{-2(a_j-a_{j-1})\log D'+2a_{j-1}\log D_0
                       +O(l\log(2l)+\log B'_j)\}.
\]
Here $a_j-a_{j-1}=a_*/(j(j+1))$,
$\log D_0/\log D'\le(B'_{j-1})^{-2}$ and
$l\log(2l)/\log D'\ll(\log B'_{j-1})/B'_{j-1}$.
The number of intervals at stage $j$ is $O((B'_j)^4)$.
The total is therefore $o_{B'_1\to\infty}(1)$ uniformly
in the stopping index. At the final failure,
\eqref{eq:power} with $R=1$ gives at most
$V^{2a_*+O(1/C_*)+o(1)}$ frequencies.
Choose $a_*$ small and $C_*$ large for this to be
$\le V^\eta$. On them use one last range
$\xi\log V<\log p\le(\log V)/20$ with fixed small
$\xi,\delta>0$. Lemmas~\ref{lem:sparse} and
\ref{lem:prime} make its sum of products $o(V)$
in norm, while \eqref{eq:plainerror} costs
$O(1/\log(1/\xi)+\delta)+o(1)$ in normalised square.
Let $\xi,\delta$ tend to zero and $B'_1$ tend to
infinity after taking the limsup. Removing the fixed
truncation on $\rd$ proves \eqref{eq:angleplain}.

\section{Pairs with small determinant}\label{sec:sectors}

We use the angular estimates after averaging the determinant.
For a fixed form $Q$ as in Section~\ref{sec:forms} sum on
the orbits there with $d,e,M,k>0$, allowing $k$ to vary.
Let $\Phi(d/Y,e/Y,M/Y,k/K)$ be smooth, supported with
the first three coordinates in a fixed compact subset of
$(0,\infty)^3$ and the last in $(0,C_1]$.

\begin{prop}\label{prop:pair}
In the weighted setting of Proposition~\ref{prop:angle}
suppose $k/K\ge\ell^{-C_1}$ on the support and
$\|\Phi\|_{C^j}\ll_j\ell^{O_j(1)}$ for each fixed $j$.
For the weight $W$ of \eqref{eq:angularweights} one has
\begin{equation}\label{eq:pair}
       \sum_{v,w} W(d)\overline{W(e)}
             \Phi(d/Y,e/Y,M/Y,k/K)\ll_D KY\ell^{-D}
\end{equation}
for every fixed $D$. One may impose any condition on
the two vectors modulo an integer $\le\ell^{C_1}$ invariant
under simultaneous proper automorphisms.
For $W=\lambda$ alone, $K\to\infty$, $K\le L$, the sum
is $o(KY)$ with fixed modulus and a fixed smooth function
supported away from $k/K=0$.
\end{prop}

\begin{proof}
Use \eqref{eq:lattice} and denote the index of the
lattice by $D_0$. The content $c_0$ of $z_v$ in $\OO$
divides $D_0$, by the adjugate matrix and primitivity
of $v$. Fix this content and write $z_v=c_0 z$ with
$z$ primitive. The conditions that $c_0z$ belong to the
lattice, that $v$ have the desired residues and that $v$
be primitive at primes of $D_0$ are congruences on $z$
at a modulus bounded by a fixed multiple of the original
modulus. At other primes primitivity is automatic. We have
$d=c_0^2\NN z/a$ in the notation of \eqref{eq:lattice}.
The fixed ratio does not affect the middle list, $G$,
$S_0$ or $F$. For $\lambda$ alone it contributes
the sign $\lambda(a)$. In the centred weight the change in
$\wz$ is determined by fixed congruences on $\NN z$.
Indeed only primes dividing $a c_0$ can change
presence, and truncated valuations suffice. The resulting
translation in the first argument of $V_0$ is allowed,
with the list $S_0$ unchanged, extending it by zero when
necessary.

Use a common period $P_m$ preserving the lattice and
the residue conditions on both columns, by taking $m$
sufficiently divisible, still $\le\ell^{O(1)}$ or fixed
in the second assertion. The index of these units in
the proper automorphisms is $O_Q(m^2)$ and we divide by
this index after counting. In real signature the two
elements have the same signs at both embeddings since
$M>0$ and $M^2>k^2\Delta$. We can negate both on the
other component. The identities following
\eqref{eq:lattice} give on the support
\begin{align}
  M/Y&=2\sqrt{de}/Y+O_Q(X^{-2}),\nonumber\\
  \ang(z_w)-\ang(z_v)&=
             \frac{\sqrt{|\Delta|}\, k}{2\sqrt{de}}+O_Q(X^{-3})
                                                  \label{eq:gap}
\end{align}
using the small positive difference. This follows by
taking the inverse sine or inverse hyperbolic sine.
Conversely, for two vectors taken separately modulo the
units there is a unique relative return giving a prescribed
small gap modulo $P_m$, if the gap lies in the support.
This gives one orbit under simultaneous action of those
units. The sign of $k$ is positive for a small positive gap.
All prescribed classes are preserved by the return.
A pair of columns thus obtained with a gap of size $O(1/X)$
has $k=O(K)$, so the bound for pairs following
\eqref{eq:masstwo} applies on a slightly enlarged region.

We are left with smooth tests of $d/Y,e/Y$ and the
scaled gap $X(\ang(z_w)-\ang(z_v))$, extended by zero
near nonpositive gaps. Errors from \eqref{eq:gap} cost
$O(KY X^{-2}\ell^{O(1)})$ in the weighted case by
the same bound on pairs. For $d/Y,e/Y$ use rectangular
steps of mesh $\ell^{-D_3}$, with $D_3$ sufficiently
large for the desired accuracy and the derivatives.
The absolute error from this replacement is arbitrarily
small in powers of $\ell^{-1}$ relative to $KY$.
Use a fixed small mesh in the unweighted assertion and
let it decrease at the end. Split into pairs of residue
classes. The number of terms is polynomial in $\ell$
or fixed, respectively.

For each remaining gap test $\Phi_1$ the Fourier coefficients
of its periodisation after scaling are
\[
        \frac1{XP_m}\widehat\Phi_1\left(\frac h{XP_m}\right),
   \qquad \widehat\Phi_1(\xi)=\int_{\R}\Phi_1(x)e(-x\xi)\dd x .
\]
Up to $|h|\le X\ell^{D_4}$ use Cauchy's inequality and
\eqref{eq:angle}, with the precision increased to pay
for all splits. This gives $O_D(Y^2\ell^{-D}/X)$.
For the tail, over any block of $O(X)$ consecutive
frequencies the squared norm of either vector sum is
$O(Y^2\ell^{O(1)})$. Indeed one may divide the period
into $g$ ordinary periods and split $h$ modulo $g$.
Use \eqref{eq:band} on each fixed lattice, or directly
on primitive generators in $\OO$, with the centre of
the block absorbed in the coefficients. To see this directly, write an angle as
$\theta+jP_1$ with $0\le\theta<P_1$ and fix both $j$
and $h_0$. Multiplying back by the corresponding unit
leaves the norm and primitivity unchanged. The factor
$e(h_0(\theta+jP_1)/P_m)$ is independent of $k$ and
$e(kj)=1$. Within this subperiod the remaining phase is
$e(k\theta/P_1)$. Enlarge the range of $k$ to a block
of length comparable to $X$ if necessary.
Three integrations by parts in $\widehat\Phi_1$ now give
the required bound on choosing $D_4$ sufficiently large.
For the unweighted assertion use \eqref{eq:angleplain}
up to $C_2X$ and \eqref{eq:ordinary} on the tail, letting
$C_2\to\infty$. Since $Y^2/X=KY$, this proves the proposition.
\end{proof}

\section{Averaging the common divisor}\label{sec:cells}

We now return to the progressions. Here is the estimate
needed both for the sign and for detecting competing divisors.
Retain \eqref{eq:margins} and take $i_1,j_1$ as in
the first line of \eqref{eq:convert}. Use
\eqref{eq:angularweights} with $b=j_1$.

\begin{prop}\label{prop:transfer}
For $W$ of \eqref{eq:angularweights} and a fixed
periodic function $l$ of modulus at most one,
\begin{equation}\label{eq:transfer}
 \sum_{c_1Y_0<r\le c_2Y_0}\Bf_{i_1}(r)
      \sum_{a\in\cR(r)}
          \abs{\sum_{\substack{n\in J\\n\equiv a\bmod r}}
                  l(n,r,d)W(d)}
                        \ll_D X\ell^{-D}
\end{equation}
for each fixed $D>0$, uniformly in $F,V_0$ and the counts
in the indicated ranges. The constant may depend on $B_1$.
\end{prop}

\subsect{Opening the square}
By \eqref{eq:massone} it suffices to bound, for any fixed
$D_5>0$, the second moment
\begin{equation}\label{eq:squareprogression}
   \sum_r V(r/Y_0)\Bf_{i_1}(r)\sum_{a\in\cR(r)}
       \abs{\sum_{n\equiv a\bmod r}
                U_0(n/X)l(n,r,d)W(d)}^2
                          \ll_{D_5} XK\ell^{-D_5}.
\end{equation}
Here $V\ge0$ is smooth with compact support in $(0,\infty)$
and majorises the required interval. Smooth the ends in
$n/X$ at width $\ell^{-D-2}$ for \eqref{eq:transfer},
at cost $O(X\ell^{-D-2})$ in that estimate by
\eqref{eq:massone}. Thus $U_0$ and $V$ are bounded
on fixed positive compact sets, with derivatives of each
fixed order bounded by powers of $\ell$.

On expanding, the diagonal costs $O(X/p_{j_1})$ by
\eqref{eq:massone}, sufficient by $\beta>I(u)$.
By conjugation we need only shifts $n'=n+kr$ with
$1\le k\ll K$. Each costs $O(X)$ before cancellation
by \eqref{eq:masstwo}. With a smooth cutoff keep
$k\ge K\ell^{-D_6}$, losing $O(XK\ell^{-D_6})$ for
$D_6>D_5+2$. In the description \eqref{eq:orbit} with
$b=1$ the smooth test is a function of $d/Y,e/Y,M/Y,k/K$,
since
\begin{equation}\label{eq:coords}
 \frac nX=\frac{M/Y-2d/Y}{2A(k/K)}-\frac B{2AX},\qquad
 \frac r{Y_0}=\frac{d/Y+e/Y-M/Y}{A(k/K)^2}.
\end{equation}
Multiply by fixed smooth cutoffs on the first three
variables equal to one on the support. All are in a
fixed compact subset of $(0,\infty)$. The resulting
test has derivatives bounded by powers of $\ell$.
It is defined by the same real formula when $b\ne1$.

\subsect{Redistribution in a group of terms}
At fixed $k$ we first replace $\Bf_{i_1}(r)$ by one.
For any prescribed $D_7>0$ the total cost per $k$ will be
$O(X\ell^{-D_7})$. Call a prime of $\cS$ movable if
$\log p\le U$. Use the actual primes of $d,e$ in that
range. Outside the movable primes keep both parts of the
factorisation fixed. None of $G,F,\wz,S_0$ is changed this
way. Thus the two centred weights stay fixed.

We may restrict to the following situation.
The two lists in $\cS$ are disjoint, the primes there
occur only once in $de$, and the movable counts in
$d,e$ are respectively
\begin{equation}\label{eq:mobile}
                  b_1,b_2=u\ell+O(\ell^{2/3}).
\end{equation}
The notation means both counts are in this range, with
a sufficiently large fixed constant. The exceptions
cost $O_N(X\ell^{-N})$ per shift for any $N$ in either
measure, with $\Bf_{i_1}(r)$ or without it. Use the
independent lists of \eqref{eq:masstwo}. Given total
$j_1$, the excluded part of $\cS$ has mean
$O_{B_1}(\log\ell)$, and a binomial tail suffices.
We do not exclude an incidence according to the new
common divisor in any of the redistributions.

Let $S_*$ be the union of the movable lists. For
$J'\subset S_*$ with $|J'|=b_1$ set
\[
  U_{J'}=\prod_{p\in J'}p,\qquad
       t_{J'}=\sum_{p\in J'}L^{-2}\lfloor L^2\log p\rfloor .
\]
Divide the assignments into cells according to the interval
$[j'\tau,(j'+1)\tau)$ of $t_{J'}$ and the residue of
$U_{J'}$ modulo $kq_*$, with $q_*$ fixed and divisible
by $2A$ times the period of $l$. Use $\tau=\ell^{-D_8}$.
Besides the data already fixed, keep $M$, $S_*$, the
two counts and the cell fixed. Write $J_0$ for the
observed assignment. Every assignment $J'$ in its cell is
possible, by \eqref{eq:change} with
$s_1=U_{J'}/U_{J_0}$ and \eqref{eq:newr}.
Indeed $s_1\equiv1\bmod kq_*$ and the integrality and
periodic tests are unchanged. The change in $\log d$
is at most $\tau+O(\ell L^{-2})$. Complete all groups
meeting the support, allowing zero weight outside the
support. By \eqref{eq:coords} the completed groups still
lie in fixed enlarged compact ranges for $n/X,r/Y_0$,
for $D_8$ sufficiently large. Thus there are no extra
restrictions on the assignments. Replacing the smooth
test by any one of its values in a group costs
$O(X\ell^{-D_7})$ by the bounds on the derivatives and
\eqref{eq:masstwo}, after increasing $D_8$.

\subsect{Variance of the new divisors}
Let $N_C$ be the number of assignments in the observed
cell $C$. Write $r_{J'}$ for the common divisor after
the change. It remains to estimate
\begin{equation}\label{eq:cellavg}
          A_C=\frac1{N_C}\sum_{J'\in C}
                              \big(\Bf_{i_1}(r_{J'})-1\big).
\end{equation}
The value is independent of the starting assignment in
the cell. Every other factor in the difference of the
two frozen sums is fixed there. By Cauchy's inequality
it suffices to save a fixed power of $L$ on $X$ for the
sum of $|A_C|^2$ over the enlarged incidences weighted
by $\Bf_{j_1}(d)\Bf_{j_1}(e)$. Indeed the corresponding
sum of the weights alone is $O(X)$.

Use the basis \eqref{eq:base} and Lemma~\ref{lem:lists}.
First observe the lists of $d,e$ on all of $\cS$, with
lifts modulo $p^2$ on the active primes. Conditional on
the lists, take two independent uniform assignments in
$C$ to expand the square. For either such assignment,
\begin{equation}\label{eq:dir}
  A r_{J'}=s_1^{-1}Q(z-w_1x),\qquad w_1=(s_1-1)/k .
\end{equation}
At an inactive $p$ this is a test of one direction,
distinct from the directions of $x,x+kz$, since $s_1$
and $k$ are units. Conditional on inactivity its
probability of vanishing is $2/p+O(p^{-2})$, by the
two-direction calculation. For two different assignments
the new directions are distinct modulo $p$ unless
$p\mid U_{J'}-U_{J''}$. The numerator is nonzero and
has absolute value $\le\exp(O(\ell T))$. Thus the sum
of $1/p$ over exceptional $p\in\cS$ is $O_N(L^{-N})$.
At all other inactive primes the joint law differs from
independent trials by $O(p^{-2})$, since simultaneous
hits have that bound. The two tests after observation
are allowed by part 1 of Lemma~\ref{lem:lists}.

At an active $p$, the new divisor can be tested using
\[
              A k^2r_{J'}=s_1d+e/s_1-M.
\]
If $p\parallel d$ and $p\nmid e$, then $M$ is one of
the two nonzero square roots of $k^2\Delta$ modulo $p$.
Given this choice and the assignment, the unit $e\bmod p$
is uniform among units in the local model. To see it,
use the two isotropic coordinates. With $x$ on a
specified axis, the determinant fixes one coordinate
of $x+kz$ and the other runs freely. The condition
$p\parallel d$ has the same lift proportion for every
unit $e$. Also $d/p$ is uniform among units modulo $p$
on these lifts by the shear described in
Section~\ref{sec:lists}. If $p$ stays put the new unit
is a known multiple of $e$, and if it moves it is a
known multiple of $d/p$. The calculation with $d,e$
reversed is identical after interchanging the columns
and changing the determinant sign. Hence a new hit at
an active prime has conditional probability $O(1/p)$,
conditioning here only on the lists and assignments.
Even a union over all assignments costs
$O(\ell\,2^{O(\ell)}/Z_0)$.

It follows that distinct choices in the square give
conditional mean $O_N(L^{-N})$ for the centred product
after averaging the active lifts. Indeed both new
lists can be replaced by independent $\prob_1$ lists,
restoring the missing primes at cost $O(\ell/Z_0)$.
One repeated choice costs $O(1/p_{i_1})$. All these
comparisons allow the factors $1/p_{i_1},1/p_{j_1}$
since they grow only as powers of $L$.

Finally, in the independent model with the two
$j_1$ counts imposed, conditional on $S_*$ and the
nonmovable lists, $J_0$ is uniform among the
$\binom{b_1+b_2}{b_1}$ assignments. One can use the
disjoint model obtained by assigning a prime to each
column with probability $2/p$ and to neither otherwise,
with the same negligible error. The number of nonempty
cells is $O(\ell^{O(1)}L k)$ since $t_{J'}=O(L)$.
Consequently
\begin{equation}\label{eq:cellcost}
 \frac1{p_{i_1}}\EE(1/N_C\mid S_*,\text{nonmovable lists})
 \ll\frac{\ell^{O(1)}L k}{p_{i_1}\binom{b_1+b_2}{b_1}}
 \le L^{1+\beta+I(v)-2u\log 2+o(1)}.
\end{equation}
The exponent is negative by \eqref{eq:margins}.
The two weights $\Bf_{j_1}$ pay for conditioning on
the list sizes in the sense that their joint mean is
bounded. The square bound and hence the replacement
of $\Bf_{i_1}(r)$ follow. No averaging of signs in
the congruence model has been used.

\section{Averaging the residue of the second vector}\label{sec:projection}

It remains to pass from the progression condition $b=1$
to a sum to which Proposition~\ref{prop:pair} applies.
The restriction concerns vectors. Dividing by $d$ modulo
$k$ could lose some of the pairs.

Take a fixed integer $m_0$ divisible by $2A$, the
period of $l$ and the conductor of $\chi$. Write
$k=k_0 k_1$, with $k_0$ supported on the primes of
$m_0$ and $(k_1,m_0)=1$. Keep for now
$k_0\le\ell^{D_9}$ for fixed $D_9$. On
\eqref{eq:orbit} impose $b=1\bmod k_0$ and keep the
following tests for $n\equiv u_0$, $r\equiv v_0\bmod m_0$,
including \eqref{eq:integral},
\begin{align}
 M-2d-k(B+2Au_0)&\equiv0\bmod 2A m_0 k_0,\nonumber\\
 d+e-M-Ak^2 v_0&\equiv0\bmod A m_0 k_0^2.            \label{eq:fixed}
\end{align}
Before averaging, $b=1\bmod k_1$ supplies all omitted
divisibilities by $k_1,k_1^2$ via \eqref{eq:orbit}.
Thus these tests are exact there. They specify the
periodic factors given $d,e\bmod m_0$ and $k$.
Use a common modulus $q_0\ll\ell^{O(1)}$ for
\eqref{eq:fixed}, $m_0$ and $k_0$, supported on primes
of $m_0$.

\begin{lem}\label{lem:projection}
In the sum of Section~\ref{sec:cells} for a fixed
$k\ge K\ell^{-D_6}$ after removing $\Bf_{i_1}(r)$,
replace the remaining test $\ind_{b=1\bmod k_1}$ by
$1/\varphi(k_1)$. Retain \eqref{eq:fixed}, the condition
modulo $k_0$, all weights and the smooth test
\eqref{eq:coords} extended as real formulae. The cost
is $O_N(Y\ell^{-N}/\varphi(k_1))$ for any fixed $N$.
For $W=\lambda$ alone the same holds when
$K\le L^{\beta_0}$ with $\beta_0<2\log 2-1$, with the
same smoothness and support assumptions.
\end{lem}

\begin{proof}
Use all orbits of determinant $k$ at once. In particular
the sum is over all form classes. As before we can
require disjoint lists with no repeated primes in
$\cS$, and fix the movable counts in \eqref{eq:mobile}.
In the unweighted case take $u=1$ there and use
Chernoff without conditioning. The cost of the
exceptions is negligible at the claimed precision
on the two positive measures separately. Indeed in the
upper bound of Section~\ref{sec:boxes} the multiple modulo
$k_1$ is uniform over all residues, independently of
the observations on $\cS$.

Keep the same data as in the previous grouping, except
for the cell residue. Now use only a logarithmic cell
$j'$ of width $\tau$ and keep
\begin{equation}\label{eq:inv}
                                b U_{J_0}\bmod k
\end{equation}
fixed. All assignments in the cell are permitted by
\eqref{eq:change} with the appropriate new $b$, prior
to imposing the tests. Complete the groups in a slightly
enlarged compact set of $d/Y,e/Y,M/Y$.
After replacing the smooth test by one value there,
all other factors apart from the varying test on
$b\bmod k_1$ are fixed when $U_{J'}\bmod q_0$ is fixed.
This includes the condition on $b\bmod k_0$ by
\eqref{eq:inv}. The error in the smooth test is bounded
using both positive measures separately, with $\tau$
a sufficiently small negative power of $\ell$ depending
on $N$ and the derivative bounds.

For fixed movable positions give all assignments of
size $b_1$ equal probability. Write $\pi_{j',c_0,c_1}$
for the mass of those in the cell $j'$ with
$U_{J'}\equiv c_0\bmod q_0$, $U_{J'}\equiv c_1\bmod k_1$.
The residues range over $H_{q_0}=\ker\chi$ on units
modulo $q_0$ and all units modulo $k_1$, respectively.
Put
\[
  \pi_{j',c_0}=\sum_{c_1}\pi_{j',c_0,c_1},\qquad
  \pi_{j'}=\sum_{c_0}\pi_{j',c_0},\qquad
  E_{j',c_0,c_1}=
       \abs{\pi_{j',c_0,c_1}-\frac{\pi_{j',c_0}}{\varphi(k_1)}} .
\]
In the independent list model, given the counts of
\eqref{eq:mobile}, we claim that for some $c>0$
\begin{equation}\label{eq:Lone}
           \EE\sum_{j',c_0,c_1} E_{j',c_0,c_1}\ll L^{-c}.
\end{equation}
Here the expectation is over the positions. Conditioning
also on the nonmovable positions \emph{in $\cS$} does
not change the estimate. We do not condition the model
on the entire factorisation outside $\cS$.

To prove this claim, use the law of labelled harmonic
draws on the movable range. Its replacement error in
total variation is $O_N(L^{-N})$ by Poisson approximation,
also given the retained sizes. The two columns have
the same position law. The assignment is therefore
uniform conditionally on the union of positions.
Take a small fixed $\eta'>0$. Above $\log p=L^{\eta'}$
we may take the residues of the positions, given their
rounded logarithms, to be independent uniform elements
of $H_{q_0}\times(\Z/k_1\Z)^\times$ up to the same error.
Indeed, for $q=q_0 k_1$ on a complete interval of
logarithms $[t_1,t_1+L^{-2})$ above this cutoff,
Siegel--Walfisz and partial summation give, for each
allowed residue $a$,
\[
   \sum_{\substack{t_1\le\log p<t_1+L^{-2}\\p\equiv a\bmod q}}
              \frac1p
        =\frac1{\varphi(q)}
               \int_{t_1}^{t_1+L^{-2}}\frac{\dd t'}{t'}
                         +O_{N,\eta'}(L^{-N}) .
\]
The modulus is at most a fixed power of $t_1$ and the
conductor divides $q_0$. There are $O(L^3)$ intervals
and $L^{O(1)}$ residues. End intervals cut by either
endpoint of this range can be left among the unrandomised
positions. By Mertens' estimate and Chernoff the number
of unrandomised positions is at most
$(2u+1)\eta'\ell$ except with probability
$O(L^{-c_{\eta'}})$. The expected number is
$(2u\eta'+o(1))\ell$.

Condition now on all rounded logarithms and the
unrandomised residues. The cells are fixed. In the
squared distance from the uniform residue vector at
each $j'$, any two assignments differing at a randomised
position give zero contribution in expectation. Indeed
the quotient of their products is uniform on the
group, since one independent factor occurs to power
$1$ or $-1$. Subtracting the average in $c_1$ alone
is an orthogonal projection away from a larger space
of constants, so the resulting squared norm is at
most the one just estimated. Hence on the typical
counts
\[
 \EE\sum_{j',c_0,c_1} E_{j',c_0,c_1}^2
       \le \frac{2^{(2u+1)\eta'\ell}}{\binom{b_1+b_2}{b_1}} .
\]
There are at most $L^{1+\beta+o(1)}$ entries, or
$L^{1+\beta_0+o(1)}$ in the unweighted case. Cauchy's
inequality, \eqref{eq:margins} and small enough $\eta'$
give \eqref{eq:Lone}. On exceptional lists the sum
of absolute differences is at most two.

\emph{Using an average over residues for a prescribed residue.}
For a full group in cell $j'$ write $b_*=bU_{J_0}\bmod k_1$.
The absolute error divided by the number of assignments
in the group is at most a constant times
\begin{equation}\label{eq:groupcost}
         \frac1{\pi_{j'}}\sum_{c_0} E_{j',c_0,b_*},
\end{equation}
times $\Bf_{j_1}(d)\Bf_{j_1}(e)$ in the weighted case.
Indeed $b=1\bmod k_1$ selects exactly $c_1=b_*$.
Charge \eqref{eq:groupcost} to every assignment of the
group. It is at most two and is a function only of
the lists and $b\bmod k_1$. We can now use a box
upper bound, ignoring all other conditions, except
that $b\bmod k_1$ must be a unit. In the main term
of the box this multiple is uniform over all $k_1$
residues. For any observed assignment $J_0$, multiplication
by $U_{J_0}$ permutes the units. Averaging over the
multiple therefore gives $1/k_1$ times the sum over
$b_*$. Next the observed cell has probability $\pi_{j'}$,
cancelling the denominator in \eqref{eq:groupcost}.
The total cost is
\[
        \ll\frac Y{k_1}\EE\sum_{j',c_0,c_1}E_{j',c_0,c_1}
                                           +O_N(YL^{-N}).
\]
Here the weighted counts have bounded mass as before.
The replacement by the independent list model is made
on the bounded test \eqref{eq:groupcost} before the
probabilistic computation. By \eqref{eq:Lone} this is
sufficient. This step avoids paying for simultaneous
pointwise estimates at every residue.
\end{proof}

\section{Returning to the progressions}\label{sec:transfer}

\begin{proof}[Proof of Proposition~\ref{prop:transfer}]
We finish \eqref{eq:squareprogression}. The shifts with
$k_0>\ell^{D_9}$ can be discarded at cost
\[
  \ll XK\sum_{\substack{b>\ell^{D_9}\\p\mid b\Rightarrow p\mid m_0}}
                           1/b \ll_{m_0}XK\ell^{-D_9/2}
\]
by \eqref{eq:masstwo} and convergence of the corresponding
sum of $b^{-1/2}$. Choose $D_9>2D_5+4$. For each
remaining $k$ use Section~\ref{sec:cells} and then
Lemma~\ref{lem:projection}, at sufficient precision.
Since
\begin{equation}\label{eq:phi}
 \frac1{\varphi(j)}=\frac1j\sum_{b\mid j}\frac{\mu^2(b)}{\varphi(b)},
       \qquad \sum_b\frac1{b\varphi(b)}<\infty ,
\end{equation}
the sum of $1/\varphi(k_1)$ on the retained range is
$O(1+D_6\log\ell)$ at each $k_0$. This controls the
errors on summing over $k$, since $Y=XK$.

In the main term expand \eqref{eq:phi} at $j=k_1$.
For $b>\ell^{D_{10}}$ the cost is bounded by
\[
    \ll Y\ell^{D_9}(1+D_6\log\ell)
                     \sum_{b>\ell^{D_{10}}}\frac1{b\varphi(b)}
          \ll Y\ell^{D_9-D_{10}/2}(1+D_6\log\ell)
\]
by the $O(Y)$ two-list count at each determinant.
Take $D_{10}$ large enough. Each remaining term has
a factor $1/K$ and a smooth factor containing
$k_0/(k/K)$, with derivatives bounded by powers of $\ell$.
The conditions $k_0\mid k$, $(k/k_0,m_0)=1$, $b\mid k/k_0$,
$w\equiv v\bmod k_0$ and \eqref{eq:fixed} are invariant
conditions on the pair of vectors at a modulus
$\ell^{O(1)}$. This includes the periodic tests by
splitting into residue classes. The weight on the
orbits is $W(d)\overline{W(e)}$. Apply
Proposition~\ref{prop:pair} at a precision sufficient
for the polynomial number of remaining terms.
After division by $K$ this gives
$O_{D_5}(Y\ell^{-D_5})$ as required.
\end{proof}

For the shorter list of hypotheses in Theorem~\ref{th:plain}
we can use $\lambda$ itself. We handle the restrictions
of Theorem~\ref{th:root} in Section~\ref{sec:large}
by computing the law of the count.

\begin{proof}[Proof of Theorem~\ref{th:plain}]
First take $f=\lambda$ and a fixed smooth weight in
$n/X$. Use \eqref{eq:squareprogression} with no list
weights, $W=\lambda$ and target $o(XK)$. The diagonal
now costs $O(X)$ and each shift costs $O(X)$ before
cancellation. Cut off $k/K$ below a small fixed
$\epsilon$ smoothly at cost $O(\epsilon XK)$ and
truncate $k_0$ at a large fixed bound as above.
There is no common divisor weight to average.
Use the unweighted part of Lemma~\ref{lem:projection}.
All its errors sum to $o(XK)$ at fixed cutoffs.
Truncate \eqref{eq:phi} at a fixed large bound,
with arbitrarily small relative error for the preceding
cutoffs. The remaining pair sums are $o(KY)$ by the
second assertion of Proposition~\ref{prop:pair}.
Here we can drop the $B/(2AX)$ in \eqref{eq:coords}
at cost $O(1/X)$ relative to the pair bound to make
the test fixed. Divide by $K$ and release the fixed
cutoffs in reverse order. Cauchy's inequality gives
the required first moment for the smooth test.

A fixed interval is approximated by a smooth weight
on a scale $\epsilon X$ at the ends. For each root
this costs $O(\epsilon K+1)$. For the maximum, round
the two selected endpoints separately on each root to
a grid of mesh $\epsilon X$ at the same cost.
There are only finitely many grid intervals at fixed
$\epsilon$. Their errors tend to zero after division
by $X$, and the sum of the endpoint costs is
$O(\epsilon X+X/K)$ by the mean of $\rho$.
Let $\epsilon\to0$. Finally use fixed square exclusions
and \eqref{eq:sqplain} for M\"obius. The unsigned
assertion was proved in Section~\ref{sec:harmonic}.
\end{proof}

\section{The large primes in the two factors}\label{sec:smooth}

A full count of the primes of the divisor and a count
stopping at $e^T$ on the quotient give different laws
for the remaining factors. We need two conclusions. The logarithms
divided by $L$ have a limiting distribution. In addition
we will separate the number of primes above $e^T$ from
the \emph{exact} large primes in the centre \eqref{eq:center}.
For fixed $0<\sigma<1$ put
\begin{equation}\label{eq:BC}
       B_\sigma(m)=\prod_{\substack{p^a\parallel m\\p>X^\sigma}}p^a,
       \qquad C_T(m)=\#\{p\mid m:p>e^T\}.
\end{equation}
The number $C_T(m)$ does include the distinct primes
of $B_\sigma(m)$ for large $X$.

For $w>0$ let $\Xi_w$ be the decreasing list of
positions of a Poisson point process on $(0,1]$ with
intensity $w\dd x/x$. Let $D_w$ be their sum as in
Section~\ref{sec:harmonic}. Define
\begin{equation}\label{eq:R}
 R_w(\alpha)=
 \begin{cases}
  \displaystyle\alpha^w
    \frac{\prob(\alpha^{-1}-1\le D_w\le \alpha^{-1})}
         {\prob(D_w\le1)} & (0<\alpha\le1),\\[5pt]
  1 & (\alpha>1).
 \end{cases}
\end{equation}
This function is continuous and strictly positive on
$(0,\infty)$. Indeed the sum has finite expectation and
no atom by the argument in Section~\ref{sec:harmonic},
also for $w\ge1$. Every open interval inside $(0,\infty)$
has positive probability. Place finitely many points near
prescribed positions with sum in its interior, forbid
all other points above a small cutoff and use the
expectation below the cutoff.

\begin{lem}\label{lem:scalePPP}
Conditional on $D_w\le1$, adjoining $1-D_w$ to $\Xi_w$
and ranking the points in decreasing order gives the
law $\mathrm{PD}(w)$ of \eqref{eq:PD}. Its largest
entry has distribution function $R_w$.
\end{lem}

\begin{proof}
We give the argument for this form of the scale-invariant
Poisson process description \cite{ABT}. For $0<s\le1$,
the event $D_w\le s$ requires no point in $(s,1]$, of
probability $s^w$. The list below $s$, divided by $s$,
has the original law before imposing the remaining
condition on the sum. Thus
\begin{equation}\label{eq:rescale}
    \EE[\ind_{D_w\le s}F(\Xi_w/s)]
              =s^w\,\EE[\ind_{D_w\le1}F(\Xi_w)]
\end{equation}
for any bounded measurable test. Under $D_w\le1$
the sum has distribution function $s^w$ on $[0,1]$
and the normalised list $\Xi_w/D_w$ is independent
of the sum.

We use the identity
\[
  \EE\sum_{y\in\Xi_w} y\,F(y,\Xi_w\setminus\{y\})
                = w\int_0^1\EE F(y,\Xi_w)\dd y .
\]
For nonnegative measurable $F$, first designate only
points above a cutoff and condition on their number
and on the lower points. The upper positions are
independent with density proportional to $1/y$.
Multiplication of a Poisson mass at $k$ by $k$ gives
its mean times the mass at $k-1$, proving the formula
on taking the cutoff to zero by monotone convergence.

Choose a point with probability equal to its share of
$D_w$. For a bounded test $F$ of its normalised size
and the rest of the list divided by the original sum,
the expectation on $D_w\le1$, before normalisation by
the probability of this event, is
\[
 w\int_0^1 \EE\big[\ind_{D_w\le s}
               F(1-D_w/s,\Xi_w/s)\big]\frac{\dd s}s .
\]
Indeed use the preceding identity with the factor
$1/(y+D_w)$ and change variables to $s=y+D_w$.
By \eqref{eq:rescale} the expression equals
$\EE[\ind_{D_w\le1}F(1-D_w,\Xi_w)]$.
Reuniting the chosen point and the rest, the normalised
list under the condition has the law in the lemma. It
also has the law of the decreasing rearrangement of
$1-U$ and $U$ times an independent copy of the list,
with $\prob(U\le s)=s^w$. Iteration gives \eqref{eq:PD},
as the expected remaining mass after $k$ steps is
$(w/(w+1))^k$.

For the largest entry to be $\le\alpha\le1$ we must
have no point above $\alpha$ in $\Xi_w$ and the remaining
sum must lie in $[1-\alpha,1]$. Rescaling the points below
$\alpha$ gives \eqref{eq:R}.
\end{proof}

\subsect{Keeping the remaining points in the harmonic product}
For integers or ideal norms write
\[
                  \mathcal L_X^+(a)=(\log p_j(a)/L)_{j\ge1}
\]
with zero padding. For now we observe only entries above a
fixed $0<\sigma<1$, still recording the sum of all entries.
In the harmonic measure on $a$ of \eqref{eq:hcoef},
the list above $\sigma$ and the sum converge jointly to
$\Xi_v$ above $\sigma$ and $D_v$. Indeed for $t_1\ge0$
and a nonnegative continuous $g$ of compact support
away from zero, replace the local contribution $h_p(j')$
by
\[
    h_p(j')\exp\big(-j'(t_1\log p/L+g(\log p/L))\big).
\]
The ratio of coefficients tends to
\begin{equation}\label{eq:jointLT}
 \exp\left(w\int_0^1
             (e^{-t_1x-g(x)}-1)\frac{\dd x}x\right),
                    \qquad w=v ,
\end{equation}
by the calculation following \eqref{eq:hcoef}. This also
leaves the limiting fixed valuations independent of the
list and sum. The Laplace transforms suffice, since we
can approximate counts on finitely many intervals away
from zero by continuous tests from above and below, with
no atoms at fixed endpoints.

Reinsert the prime of \eqref{eq:mark}. The sum of the
prime weights at an admissible cofactor gives the
logarithmic interval length as in Lemma~\ref{lem:harm},
apart from the factor $1/L$. Its normalised logarithm
differs from $1-\log a/L$ by $o(1)$ uniformly on this
interval. The cutoff on $\log a/L$ still tends to one.
Thus for the divisor $r$ the limit is obtained by
conditioning on $D_v\le1$ and adjoining $1-D_v$.
For precision one may first use continuous tests of
the point list and omit a fixed small neighbourhood
of one for the sum, using the Chebyshev bound of
Lemma~\ref{lem:harm} there. Shrink the neighbourhood
after the limit. The resulting law above $\sigma$ is
$\mathrm{PD}(v)$ by Lemma~\ref{lem:scalePPP}. The same
argument applies to $r'$ at $Y_0=X$ and for any fixed
deficit. It gives the same independence of the logarithmic
position and the fixed valuations as in \eqref{eq:harm}.

\subsect{The quotient has parameter one}
For the centre \eqref{eq:center}, take first the harmonic
product on all ideals with prime factors of the norm at
most $2Y$ and weight $\Bf_b$. The mass before weighting
is $(C_{\field}+o(1))L$ with $C_{\field}>0$ by Mertens'
estimate in fixed progressions and convergence of the
higher-degree factors. The mean of $\Bf_b$ is $1+o(1)$
as in \eqref{eq:ideal}, since on $\cS$ the presence probabilities
are independently $2/p-1/p^2$. The count condition leaves
primes of logarithm $>T$ untouched. Below $Z_0$ the
expected logarithm of the norm contributed is
$O(\log Z_0)$. On $\cS$ the corresponding bound is
$O(bT)$ by the geometric distributions at an occupied
prime. Both are $o(L)$. Above $e^T$ the Laplace transform
has limit \eqref{eq:jointLT} with $w=1$. Indeed each
split prime contributes twice at first order and
the other terms are negligible by summing $p^{-2}$.
The endpoint $\log(2Y)/L$ tends to one. These assertions
are uniform over the central $b$ and $X\le Y\le XL$.

In the ordinary sum on $Y<\NN\ra\le2Y$ in
\eqref{eq:center}, insert
$L^{-1}\sum_{p\parallel\NN\ra,\ \log p>T}\log p$.
The error is $o(Y)$ for any bounded test. To justify
this, discard squares of prime base $>Z_0$ by counting
multiples with the pointwise bound for $\Bf_b$. The sum
of simple logarithms on $\cS$ is at most $bT=o(L)$.
For $p\le Z_0$ the sum of logarithms with multiplicity
has weighted total $O(Y\log Z_0)$.
Indeed for each prime ideal power of norm $q\le X^{1/10}$
over such a prime the weighted count of multiples is
$O(Y/q)$ by \eqref{eq:ideal} at height $Y/q$.
For larger powers use $O(Y/(p_b q))$ and sum a
geometric tail over $X^{o(1)}$ primes.

Only prime ideals of split norm contribute to the
inserted sum. Removing one of them leaves $\Bf_b$
unchanged. For cofactor $\mathfrak g$ we sum
$2\log p/L$ over split primes
\[
    Y/\NN\mathfrak g<p\le2Y/\NN\mathfrak g,\qquad p>e^T .
\]
We may include primes already in the cofactor by
the same square bound. The prime number theorem in
fixed progressions gives $(1+o(1))Y/(L\NN\mathfrak g)$
for $\log\NN\mathfrak g/L$ below one at any fixed
distance from it. The bound $O(Y/(L\NN\mathfrak g))$
holds throughout. Thus the same reinsertion conditions
on $D_1\le1$ and adds a point at $1-D_1$, where $D_1$
here is the Poisson sum at $w=1$. In particular the
denominator is $(C_{\field}\prob(D_1\le1)+o(1))Y$.
In the centre the list above $\sigma$ therefore tends
to that of $\mathrm{PD}(1)$, uniformly in $b,Y$. This argument for the quotient
also holds with $\Bf_b$ replaced throughout by one.
In that case use $O(T)$ for the expected logarithm
from $\cS$ in the harmonic product by partial summation,
and $O(YT)$ for the total in the ordinary sum by
counting multiples.

\subsect{Separating a count from the exact large primes}
For random variables in a countable space use total
variation distance $d_{\rm TV}$, half the sum of absolute
differences of the probabilities. For $Z$ of Poisson
law of mean $a\ge1$ and an integer $j'$,
\begin{equation}\label{eq:poisTV}
           d_{\rm TV}(Z,Z+j')\ll |j'|/\sqrt a.
\end{equation}
For $j'=1$ this distance is the largest mass, by
unimodality. Use Stirling and the triangle inequality.
Adding an independent Poisson variable of mean $a'$ thus
costs $O(a'/\sqrt a)$ by averaging.

Let $\mathcal Q_{X,\sigma}$ be the law of $B_\sigma(\NN\ra)$
for an ideal uniform on $X<\NN\ra\le2X$.

\begin{lem}\label{lem:extra}
Under the probability measure defining $c_b$ in
\eqref{eq:center}, the joint law of
$(C_T(\NN\ra),B_\sigma(\NN\ra))$ is at total variation
distance $o(1)$ from
\begin{equation}\label{eq:extra}
       \mathrm{Pois}(4\log\ell)\otimes\mathcal Q_{X,\sigma},
\end{equation}
uniformly for $b$ as in Section~\ref{sec:averaging}
and $X\le Y\le XL$.
\end{lem}

\begin{proof}
Fix $0<\delta<\sigma$. In the sum defining the expectation
of any test $H(C_T,B_\sigma)$ of modulus at most one,
designate a prime with $X^\delta<p\le X^\sigma$, giving
equal weight to all choices. The probability of missing
this range tends to the probability of no entry of
$\mathrm{PD}(1)$ in $(\delta,\sigma]$, tending to zero
as $\delta\downarrow0$. This follows from the preceding
calculation and \eqref{eq:PD}. The designated prime
will allow us to change the size of the ideal without
changing $B_\sigma$.

A square of prime base $>e^T$ has cost $o(1)$ even
with the pointwise bound on the weight, as before.
Thus we may remove a prime ideal of split norm $p$,
leaving an ideal $\mathfrak g$ of norm $g$ and weight
$\Bf_b(g)$. Write $w(g)$ for the number of distinct
prime divisors in $(X^\delta,X^\sigma]$. Use the test
\[
           \frac{H(1+C_T(g),B_\sigma(g))}{1+w(g)}
\]
and allow all marked primes in the range with
$Y/g<p\le2Y/g$. Including primes already present costs
$o(1)$ by the square bound, with $O_\delta(1)$ choices
per ideal. Exclude strips of width $2\log(2L)/L$ about
$1-\sigma$ and $1-\delta$ in the variable $t_g$.
For
$1-\sigma<t_g=\log g/L<1-\delta$, the number of choices
including the orientation is $(1+o(1))Y/(gL(1-t_g))$
by the prime number theorem in fixed progressions.
Beyond this interval the number is zero off the strips.
It is $O_\delta(Y/(gL))$ everywhere, including the strips.

In the harmonic measure on $\mathfrak g$, take all
primes up to $2XL$ in the product so that the range
is now common to all $Y$. The mass is still
$(C_{\field}+o(1))L$ and the law of $t_g$ still
converges to that of $D_1$, by the same calculation
as above. Thus we can shrink the two boundary strips
with arbitrarily small limiting loss. Set
\[
       \phi(t)=\begin{cases}
           1/(1-t)&1-\sigma<t<1-\delta,\\
           0&\text{otherwise}.
          \end{cases}
\]
The designated contribution to the expectation is
\begin{equation}\label{eq:harmpois}
   \frac{C_{\field}}\kappa\,
   \EE_{\rm harm}\frac{\phi(t_g)}{1+w(g)}
                 H(1+C_T(g),B_\sigma(g))+o(1),
\end{equation}
where we used \eqref{eq:ideal} for the denominator.
Everything so far holds also with $Y=X$ and weight one.

Fix $0<\tau<\delta$. Replace $t_g$ \emph{only in $\phi$}
by $t_g^+=\log B_\tau(g)/L$.
We have $\EE_{\rm harm}(t_g-t_g^+)\ll\tau+o(1)$ by
the estimate up to $e^T$ already proved and partial
summation up to $X^\tau$. The limsup of the cost goes
to zero with $\tau$ at fixed $\delta$. Indeed use
Markov's inequality at $\sqrt\tau$, the two boundary
strips of that width for $t_g$, and the derivative
bound $1/\delta^2$ in the interior.

The primes $e^T<p\le X^\tau$ are now read only
through their contribution to $C_T(g)$. They are
independent of the primes above $X^\tau$, as the
weight conditions only primes below them. Their presence
probabilities are $2/p-1/p^2$ for split primes and
$1/p^2$ for inert primes. The count differs by $o(1)$
in total variation from a Poisson variable of mean
\[
       \log(\tau L)-\log T+o(1)=4\log\ell+\log\tau+o(1).
\]
Indeed a Bernoulli variable of parameter $p'$ differs
from a Poisson variable of the same mean by $O((p')^2)$
in this distance, and we can sum these bounds.
On the support of $\phi(t_g^+)$ there are at most
$1/\tau$ primes above $X^\tau$. By \eqref{eq:poisTV},
for fixed $\tau$ we may therefore replace $1+C_T(g)$
by an independent variable $Z$ of law
$\mathrm{Pois}(4\log\ell)$, with cost $o(1)$.

What remains in \eqref{eq:harmpois} depends only on
this variable and the harmonic product over the primes
above $X^\tau$. The latter product is independent of
$b,Y$ and is the same for the harmonic measure without
the weight. Apply the same calculation to ideals of
norm in $(X,2X]$ with weight one and test
$\EE_Z H(Z,B_\sigma)$. The resulting expressions agree.
Take limits first in $X$, then in $\tau$ and finally
in $\delta$. All errors are uniform in $H$, as required.
\end{proof}

\section{Removing one prime from a divisor near the argument}\label{sec:marked}

For Theorem~\ref{th:fixed} we need a window of divisors
of size comparable to $X$. Taking $K=1$ directly in
\eqref{eq:squareprogression} would leave the diagonal as
large as the required estimate. Instead take one prime
out of the divisor to get a longer progression. It will
be important to count all the possible primes of one
size in a \emph{single} test on the quotient.

We now take $u=1$, $0<v<1$ and $I(v)<2\log 2-1$.
Write $\Sigma'_i$ for the count on
\begin{equation}\label{eq:atX}
 n\in J,\quad c_1 X<r'\le c_2 X,\quad
      P(n)=r'd',\qquad \omega(r')=i=v\ell+O(1)
\end{equation}
and put $\cM=X\Pi_i(L)$.
Define a comparison measure by giving $r'$ in this range
with the specified count mass
\begin{equation}\label{eq:rprime}
                (t-s)X\rho(r')/r'
\end{equation}
and using the independent conditional laws \eqref{eq:lift}
for the valuations of $d'$.

\begin{prop}\label{prop:atX}
For tests of modulus at most one on the following data
the difference of the two measures is $o(\cM)$, uniformly
in the test. The data are the two presence lists up to
$e^T$, the valuations at finitely many fixed primes up
to fixed heights, and the number of primes in $r'$ above
$e^T$. Also \eqref{eq:square} and \eqref{eq:deficit} hold
with $\Sigma'_i$ in place of $\Sigma_i$.
\end{prop}

The test in the first assertion uses the indicated lists.
In particular it need not be smooth in those lists.
It cannot inspect the individual root of $n$ modulo $r'$.
The endpoints $c_1,c_2$ in \eqref{eq:atX} are arbitrary
fixed positive numbers with $c_1<c_2$.

\begin{proof}
\emph{A prime to remove.}
Fix
\[
  0<\alpha<\beta_1<2\log2-1-I(v),\qquad
  \PP_0=\{p\text{ split}: L^\alpha<p\le L^{\beta_1}\}
\]
and write $\nu_0=|S_0|$ for the corresponding count.
This is a permitted set in Section~\ref{sec:averaging}
for large $X$. If $\nu_0(r')>0$, sum over $p\mid r'$
in this set with weight $1/\nu_0(r')$.
In either measure the missing mass with no such prime is
\begin{equation}\label{eq:nomark}
                    \ll \cM(\alpha/\beta_1)^v+o(\cM)
\end{equation}
with leading constant independent of $\alpha,\beta_1$.
In fact each root contributes $O(X/r')$ arguments at
these sizes. Lemma~\ref{lem:harm} and \eqref{eq:dom}
hold also on taking $Y_0=X$ in that section, using the
harmonic product up to $(1+c_2)X$ instead of $X$.
Its mean parameter changes by $o(1)$ and the same
distinguished prime above $e^T$ is available.
The probability of missing $\PP_0$ in the independent
draws before conditioning on distinctness tends to
\[
       \lim_{X\to\infty}
       \left(1-\frac{\log(\beta_1/\alpha)+o(1)}{\ell+O(1)}
       \right)^{i-1}
                           =(\alpha/\beta_1)^v .
\]
The cost of distinctness is bounded independently of
the range. In the same way \eqref{eq:deficit} follows
by the upper bound per root and the argument with
\eqref{eq:mark}. More explicitly the mass at any
$1\le i'\le i$ is
$\ll X(\ell+O(1))^{i'-1}/(L(i'-1)!)+O_N(X L^{-N})$,
by dropping the distinctness restriction in the upper
bound for \eqref{eq:hcoef}. Descending ratios in this
majorant are at most $v_1$.

We may ignore any $p^2\mid r'd'$ for $p\in\PP_0$ at
cost $O_D(\cM\ell^{-D})$ in either measure.
For the original incidences use Lemma~\ref{lem:lists}
at $K=1$, keeping $|S(r')|\le i$. This costs
$\Pi_i(L)\ell^{O(1)}$ in the local model by
\eqref{eq:thin}, independently of the square at $p$.
Now $\sum_{p\in\PP_0}p^{-2}\ll L^{-\alpha}$.
In the comparison measure use \eqref{eq:lift} and
\eqref{eq:excess}. These estimates permit any fixed
power of $\ell$ in counting repeated choices below.

\emph{The test after removal.}
Divide $\PP_0$ into $O(\ell)$ intervals $K<p\le2K$,
shortening the last one if necessary. Set
\begin{equation}\label{eq:marked}
                 r'=rp,\qquad d=pd',\qquad
             \omega(r)=i-1,\qquad p\nmid r .
\end{equation}
We have $r\asymp X/K$, $K=L^\beta$ with $\beta$ in
a fixed compact subinterval of $(0,2\log2-1-I(v))$.
The bounds in \eqref{eq:variants} and
Proposition~\ref{prop:transfer} are uniform here.
In their proofs the lower bounds for the power savings
use only the distances to the two endpoints.
The new weight is $1/(1+\nu_0(r))$. At a marked
prime the lists of $r',d'$ are read by moving $p$
from $d$ to $r$. In this reading we may ignore a
possible second occurrence in $d$, since that would
be one of the squares already estimated.
The lists on $\cS$ do not change.

In each interval of marks keep
$i_1=|S(r)|=i-1+O(\ell^{1/4})$ with $i_1\le i-1$.
The lost mass is smaller relatively than any power
of $\ell^{-1}$ by \eqref{eq:thin}, and similarly in
the model by \eqref{eq:dom}. At a fixed $r$ the mark
is restricted to an interval in $p/K$ by
$c_1X<rp\le c_2X$. First fix a grid interval for
$p/K$, independent of $r$, allowing any union of
consecutive cells. For the unsigned assertion form a
single function of the two lists of $r,d$ by summing
the given test after \eqref{eq:marked} over $p$ in
this interval with $p\mid d$, $p\nmid r$, including
the new weight. The exterior count of $r'$ is
$i-\ws(r')$, and the fixed valuation tests are unchanged
since $p$ is large. Fix the data at the bad and other
separately read places by residue classes as in
Section~\ref{sec:weights}.

The modulus of this function is bounded by the number
of primes of the interval dividing $d$. It is at most
$L^{O(1)}$ pointwise and has bounded conditional second
moment in \eqref{eq:cond}, uniformly in $r$, since
$\sum_{K<p\le2K}2/p\ll1$. Thus
Proposition~\ref{prop:variance} with $W=\Bf_{i_1}(r)$
and Cauchy's inequality give an error saving a power of
$L$ as in \eqref{eq:variants}, now without the factor
$1/\sqrt{p_b}$. Keep the $r$ of the desired full count
after taking absolute values. Restoring the indicator
on $\cS$ costs $p_{i_1}\ll\Pi_i(L)\ell^{O(1)}$.
After this conditional replacement, rounding the counts
in the fixed residue classes of $t_0$ and averaging over
roots costs $O(q\cM/K)$ per prime interval, with $q$
the modulus of the fixed tests. This uses the harmonic
bound on the roots of $r$ and the uniform first moment
of the mark count. One additional prime up to $\ell^E$
read at height two is permitted at the same precision
after increasing $q$ by its square, for any fixed $E$.

To handle the actual interval for $p/K$, round its ends
on a grid of mesh $\ell^{-D_1}$. Sum the errors over
the polynomially many grid intervals, selecting $r$
after the absolute values. For the two boundary cells
also apply the comparison to their positive mark counts.
In the conditional law each boundary cell costs
$O(\ell^{-D_1}+1/K)$ by the bound $2/p$ and counting
integers. Only two cells are charged per $r$.
Choosing $D_1$ sufficiently large pays for all $O(\ell)$
intervals of marks and any fixed power of $\ell$
needed for the extra small prime. All the errors thus
far on marked incidences can be made $O_D(\cM\ell^{-D})$
for any fixed $D$.

After averaging, the factor for a mark with $p\nmid r$
is $2/p$ independently of the remaining places. Hence
\[
              \frac{\rho(r)}r\,\frac2p=\frac{\rho(rp)}{rp}.
\]
At $p$ we set the quotient presence to zero. Restoring
its probability $1/p$ in the target law costs
$O(\cM L^{-\alpha})$ on the marked incidences.
The discarded repeated marks have the square bound
already proved. Summing $1/\nu_0(r')$ over the allowed
marks now restores precisely the comparison measure
on divisors with a mark, up to the stated errors.
Together with \eqref{eq:nomark} and $\alpha\downarrow0$
at fixed $\beta_1$, this proves the unsigned assertion.

\emph{Squares.}
For \eqref{eq:square} at $R<p_1\le\ell^E$ use the
preceding comparison on the marked incidences with
$p_1$ read to height two. The errors there sum to
$o(\cM)$ by the available precision, and the comparison
measure gives $O(\cM/R)+o(\cM)$ by the proof of
Proposition~\ref{prop:count}. Pay for the absence of a
mark just once, then let $\alpha\downarrow0$.
Above $\ell^E$ use the initial matrix count at $K=1$
with \eqref{eq:thin}, taking $E$ large, exactly as
in the proof of \eqref{eq:square}.

\end{proof}

\section{The complete factor count on incidences}\label{sec:large}

We now have both the estimates for the progressions
and a distribution for the number of primes above
$e^T$ in their comparison measure. We combine them
before counting distinct arguments. Write $\pi_X$ for
the mass function in \eqref{eq:translate}, with $u=1$
at the scale of Section~\ref{sec:marked}.

In the following proposition use $\Sigma$ for either
$\Sigma_i$ of Section~\ref{sec:weights} or $\Sigma'_i$
of Section~\ref{sec:marked}. In both cases write $r,d$
for the original factors, before any removal of a prime.
For $0<\sigma<1$ fixed and each integer $k$ choose two
functions $A_k,J_k$ of modulus at most one. We use $A_k$
with the following argument, writing just $A_k$ for its value:
\[
       (r,n\bmod r)\quad\text{for }\Sigma_i,\qquad
       B_\sigma(r)\quad\text{for }\Sigma'_i .
\]
The second test $J_k$ is on $B_\sigma(d)$ and must be
chosen independently of the first observation.
It may vary with $k$ and $X$, but cannot be chosen
separately for each root or each divisor. The family
$A_k$ may also vary with $X$.

\begin{prop}\label{prop:largesign}
Take $D=\Omega$ or $\omega$ and $l$ a fixed periodic
function of $(n,r,d)$. Uniformly for the tests just specified,
\begin{align}
  &\Sigma\, l\, A_{D(P(n))}
                   J_{D(P(n))}(B_\sigma(d))\nonumber\\
  &\quad =
    \Sigma\, l\,\sum_{k\ge0}\pi_X(k) A_k
               \mathcal Q_{X,\sigma}(J_k)+o(\cM).            \label{eq:lawinc}
\end{align}
Here $\mathcal Q_{X,\sigma}(J_k)$ is the expectation
under the law in Lemma~\ref{lem:extra}. We may replace
this expectation on the right by $J_k(B_\sigma(d))$.
\end{prop}

The last assertion follows from the first with both
families constant in the index, then averaging the
uniform error with $\pi_X$. In particular the proposition
gives both a distribution for a count and a rule for
replacing the test of $B_\sigma(d)$ alone by its mean.

\begin{proof}
\emph{Reducing to distinct primes in each factor.}
First cap valuations at the primes up to a fixed $R$
as in Section~\ref{sec:weights}. We can do so with
arbitrarily small limiting cost also for $\Sigma'_i$
by Proposition~\ref{prop:atX}, \eqref{eq:lift} and
\eqref{eq:tilt}. Fix the retained valuations by
periodic tests. We will use the count
\begin{equation}\label{eq:correct}
     k=i+\wz(d)+b+C_T(d)+e_0,\qquad b=|S(d)| .
\end{equation}
For $D=\Omega$, $e_0$ is the total of
$(\nu_p(r)-1)_++(\nu_p(d)-1)_+$ at $p\le R$.
For $D=\omega$, it is minus the number of these primes
common to both factors. This count agrees with $D(P(n))$
unless $p^2\mid P(n)$ for some $p>R$. By \eqref{eq:square}
it suffices to prove the result with \eqref{eq:correct}
everywhere, with fixed $e_0$, releasing the caps and
$R$ at the end. In particular no restriction at large
squares is needed in applying a comparison on progressions.

\emph{Replacing the primes above $e^T$.}
We first replace $(C_T(d),B_\sigma(d))$ on the left
of \eqref{eq:lawinc} by an independent pair $(Z,B')$
of law \eqref{eq:extra}. We mean here that we average
over that pair \emph{at each incidence}, using it both
in \eqref{eq:correct} and in $J_k$. We keep $b$,
$\wz(d)$ and the observation in $A_k$.

For $\Sigma_i$ keep only incidences satisfying
\eqref{eq:central} and $G(d)=1$, at cost $o(\cM)$ by
Proposition~\ref{prop:count}. Split by $\wz(d),i_1,b$
as there, and by $C_T(d)=c$ with $0\le c\le2\ell^4$
since $d\le X^2$. There are polynomially many choices
in $\ell$. On each, $k$ in \eqref{eq:correct} is fixed.
Take
\begin{equation}\label{eq:replaceF}
             F(d)=\ind_{C_T(d)=c}J_k(B_\sigma(d)).
\end{equation}
This depends only on primes above $e^T$, in particular
above $e^U$. In Proposition~\ref{prop:transfer} take
$V_0$ to specify $\wz(d)$. Apply \eqref{eq:transfer}
with $b=j_1$ and keep the selection on $r$ and the
multiplier $A_k$ after taking absolute values. Restoring
the list indicators costs $p_{i_1}p_b$, at most a fixed
power of $\ell$ times $\Pi_i(L)p_*$ by \eqref{eq:convert}.
As the precision can be increased arbitrarily, we have
replaced $F$ by $c_b(F)$ at total cost $o(\cM)$.

For $\Sigma'_i$, remove a prime as in Section~\ref{sec:marked}.
In this paragraph use the notation of \eqref{eq:marked},
so $r',d'$ are the original factors. Discard $G(d')=0$
using Proposition~\ref{prop:atX} and \eqref{eq:cond}.
The cost is $o(\cM)$ since in each range of \eqref{eq:G}
the conditional probabilities are at least $1/p$.
The large parts $B_\sigma$ of both factors are unchanged
by the removal. Also $G(d)=G(d')$, $C_T(d)=C_T(d')$
and $S(d)=S(d')$. We have $\wz(d)=1+\wz(d')$
on excluding repeated marks at the cost already estimated.
Keep the grid and the weight $1/(1+\nu_0(r))$
of Section~\ref{sec:marked}. Further divide the
marks by residue modulo the fixed period of the test
including the capped valuations. The test on the original
triple becomes periodic on the reduced triple, since
the marked prime is a unit at this modulus.

For \eqref{eq:replaceF} applied to $d$, the coefficient
inside the progression now counts the primes of the given
cell and residue dividing $d$, excluding those dividing
$r$. We can drop this exclusion at negligible cost.
Its failure requires $p^2\mid rd$. In the reduced
basis count impose $|S(r)|\le i-1$ and sum the square
probabilities over the marks, as in Section~\ref{sec:marked}.
Truncate the count of marks at $\ell^2$ and divide
by $\ell^2$. The lost part before truncation is
$O(L)$ per incidence and the factorial moment at
$\lfloor\ell^2\rfloor$ of Lemma~\ref{lem:lists}
saves every power of $L$, even after this loss.
This normalised count, together with the test of
$\wz(d)$, is an allowed $V_0$.

Use \eqref{eq:central} for the reduced incidences
with $i-1$ in place of $i$. The cost remains negligible
after the truncation factor and the sum over mark intervals.
Indeed bound the truncated count by $\ell^2$ and apply the
exception bounds in Section~\ref{sec:weights} on an enlarged
fixed window at each $K$. For each of the retained sizes
use \eqref{eq:transfer} as in the lower window. The
index $k$ from \eqref{eq:correct} is computed with
$i$ and $\wz(d)-1$. All grid and count factors are
polynomial in $\ell$, and $\Pi_{i-1}(L)\asymp\Pi_i(L)$.

In both settings restore the size indicators and sum
the contributions of the centres before using their
limiting law. At fixed small sizes and fixed observation
on the first factor we have
\[
          \sum_{0\le c\le2\ell^4}
             |c_b(\ind_{C_T=c}J_{k(c)}(B_\sigma))|\le1.
\]
Thus undoing the truncations, exclusions and boundary
rounding in the marked case has the same positive bounds
as for the original measure. Restore the exact weights
of the marks. There is now a sum over the retained
incidences, possibly with an average of total weight
one over the marks of an incidence. For each centre
we can use Lemma~\ref{lem:extra} with the test of
$(c,B')$ given by
\[
       \ind_{0\le c\le 2\ell^4} A_{k(c)} J_{k(c)}(B').
\]
Here the first observation is fixed and $k(c)$ is
\eqref{eq:correct} with $c$ in place of $C_T(d)$.
Let $\eps_X$ be the supremum of the total variation
distances in Lemma~\ref{lem:extra} over the allowed $b,Y$.
The error per incidence for this test is at most
$2\eps_X$, even after averaging over its marks.
The total cost with the periodic multiplier is thus
$O_l(\eps_X\cM)=o(\cM)$. The Poisson tail beyond
$2\ell^4$ is negligible. The law \eqref{eq:extra} is
independent of the mark. Use \eqref{eq:nomark}, letting
$\alpha\downarrow0$ for the lower end of that range
after the limit in $X$. All previously discarded
incidences can be restored at the same costs. This
proves the first replacement without amplifying any
unspecified $o(1)$ in the lemma.

\emph{The remaining counts.}
For $u<1$ we have $\wz(d)+b=j$. By \eqref{eq:poisTV}
the bounded translation $e_0$ of $Z$ is negligible
in total variation. This proves \eqref{eq:lawinc}
in that case.

For $u=1$ the new test at fixed $\wz(d),b$ is
\begin{equation}\label{eq:testsmall}
       \EE_Z A_{k(Z)}\,\mathcal Q_{X,\sigma}(J_{k(Z)}).
\end{equation}
Only the observation at the divisor can vary in this
expression once the two small counts are fixed.
We show that $b$ can be replaced here by an independent
Poisson variable of mean $\Lambda$. We use the same
comparison also on the right of \eqref{eq:lawinc}
so that it suffices to compare the two after this step.

In $\Sigma_i$ compare the small lists of the quotient
to \eqref{eq:cond} as in Section~\ref{sec:weights}.
To see explicitly why \eqref{eq:testsmall} is permitted,
fix both counts in \eqref{eq:central}. In \eqref{eq:variants}
use the small count condition divided by $p_b$ on
the event $|S(d)|=b$. Keep the observation on the
divisor and the periodic tests after taking absolute
values. In $\Sigma'_i$ repeat the unsigned comparison
of Section~\ref{sec:marked} in the notation of
\eqref{eq:marked}, retaining the periodic test as above. The observation $B_\sigma(r')$ is again
a function of the reduced $r$ alone. The count $b$ is
unchanged and the small count reads $\wz(d)-1$.
For each of their fixed values keep the factor
\eqref{eq:testsmall} outside the progression sum.
The mark count inside it has bounded conditional second
moment on each interval of marks. Thus the precision
saving a power of $L$ in that comparison still covers
all the choices of the two counts. Use the same grid
and the same division by residue for the marks.

In either conditional model the primes in $\cS$ are
independent of the remaining small tests, including
the count of marks. The sum of squares of their
parameters is $O(1/Z_0)$ and the difference of the mean
from $\Lambda$ is $\le i/Z_0$ by \eqref{eq:cond}.
The Poisson replacement of $b$ therefore costs less
than any power of $L^{-1}$ in total variation. Central
restrictions on $b$ can be removed in this calculation
by \eqref{eq:central} and the Poisson tail bound.
The positive mass of the models is $O(\cM)$, by the
same comparisons for the test one, restoring the weights
per mark before using this bound. The cost of the missing
marks is taken just once and released as above.

Adding $Z$ gives a Poisson variable of mean
$\Lambda+4\log\ell=\ell-4\log\ell+o(1)$.
The remaining translation besides $i$ is $O(\ell^{1/4}+1)$
at fixed caps on the retained range. By \eqref{eq:poisTV}
the cost of these translations and the difference
of means is $O((\ell^{1/4}+\log\ell)/\sqrt\ell)=o(1)$
in total variation. The average of \eqref{eq:testsmall}
is therefore the test on the right of \eqref{eq:lawinc}
up to $o(1)$ uniformly, proving the proposition.
\end{proof}

\subsect{Signs on progressions}
For either factor count, the mean of $(-1)^k$ under
$\pi_X$ tends to zero, since the Poisson part has
mean $a\to\infty$ and contributes $e^{-2a}$.
Use $D=\Omega$ and put this sign in $A_k$, keeping
a further factor independent of $k$ in each test.
We obtain
\begin{equation}\label{eq:signatX}
       \Sigma\, l\, A_\ast\,J_\ast(B_\sigma(d)) f(P(n))=o(\cM),
                     \qquad f=\lambda,\mu ,
\end{equation}
with the two types of observation for $A_\ast$ as above.
Here and in what follows one obtains the M\"obius sum
by excluding squares at a fixed set of small primes
through $l$ and using \eqref{eq:square} for the tail.

\begin{proof}[Proof of Theorem~\ref{th:root}]
Use \eqref{eq:signatX} with $J_\ast=1$ and $A_\ast$ the
conjugate phase of the sum at each root, zero for a zero sum.
For $\omega(r)\le i$ retain finitely many counts $i-b$
with $0\le b\le b_0$, use \eqref{eq:deficit} to bound
the rest, then let $b_0\to\infty$. The unsigned assertions
follow from \eqref{eq:count} and
$\Pi_{i-b}(L)/\Pi_i(L)\to v^b$, giving a factor
$1/(1-v)$ for the inequality.
\end{proof}

\section{How many choices remain at small primes?}\label{sec:law}

We turn to Theorem~\ref{th:main} and henceforth assume
$\HH(u,v)<1$. Start with a fixed nonempty finite set
$\cD$ of allowed deficits $i-\omega(r)$ in
$\Z_{\ge0}$. Take $c_1=1,c_2=2$. An admissible incidence
has this deficit condition and $H_j(d)=1$.
For a fixed $R$, put two admissible divisors at $n$ in
one class if their valuations agree at every prime $>R$.
Let $c_R(n)$ be the number of these classes.
The cost of counting the classes instead of the arguments is
\begin{equation}\label{eq:excessclass}
       E_R=\sum_{n\in J:\ c_R(n)\ge1}(c_R(n)-1).
\end{equation}
We will prove
\begin{equation}\label{eq:excessgoal}
       \lim_{R\to\infty}\limsup_{X\to\infty} E_R/\cM=0.
\end{equation}
First consider the multiplicity within a class.

Use the independent pairs $(\alpha_p,\gamma_p)$ in
\eqref{eq:local} and an independent uniform variable
$x$ on $(0,\log 2]$. At initial deficit $b\in\cD$,
let $M_R(b,\cD)$ count ways of splitting
$\alpha_p+\gamma_p=\alpha'_p+\gamma'_p$ into nonnegative
integers at $p\le R$ so that
\begin{align}
 0&<x+\sum_{p\le R}(\alpha'_p-\alpha_p)\log p\le\log 2 ,
                                                        \label{eq:localwin}\\
 b&-\sum_{p\le R}(\ind_{\alpha'_p>0}-\ind_{\alpha_p>0})\in\cD ,
                                                        \label{eq:localdef}\\
 0&=\sum_{p\le R}(\ind_{\gamma'_p>0}-\ind_{\gamma_p>0})
                              \quad\text{if }u<1.          \label{eq:locald}
\end{align}
The initial choice is included. This definition also
makes sense for $\cD=\Z_{\ge0}$.
With the observed valuations and $x=\log(r/Y_0)$,
these choices give precisely all divisors of the class
of $r$ for fixed $R$ and large $X$.

\begin{lem}\label{lem:local}
For every fixed $b\in\cD$, including the choice
$\cD=\Z_{\ge0}$, the increasing limit $M_\infty(b,\cD)$
of $M_R(b,\cD)$ is almost surely finite.
\end{lem}

\begin{proof}
Almost surely only finitely many places have
$\alpha_p+\gamma_p\ge2$ by \eqref{eq:local}.
Fix the data up to $W_0$ containing all bad primes and
condition on no such repetitions above $W_0$. These
events exhaust probability one as $W_0$ increases.
The remaining states are independent, with choices of
absence or one position in either of two lists.
At good split primes the two presence probabilities
are $2v/p+O(p^{-2})$ and $2u/p+O(p^{-2})$.
Group logarithms in dyadic intervals $(a,2a]$ starting
at $\log W_0$. Almost surely, for all sufficiently large
endpoints $a'=2a$, the numbers $N_r(a'),N_d(a')$
of positions above $W_0$ up to $a'$ in the two lists
are at most
\begin{equation}\label{eq:prefix}
           (v+\epsilon)\log a',\qquad (u+\epsilon)\log a'
\end{equation}
respectively. This follows by the Chernoff bound and
summability on the dyadic sequence. Fix a small
$\epsilon>0$ depending on the strict inequalities.

Condition on all the counts in these intervals.
Within an interval we may label the two sets of
positions and draw their primes with weights
$t_p(1)/t_p(0)=2/p+O(p^{-2})$ on the split primes,
conditioned to be distinct. Indeed the factors $u,v$
cancel given the counts. The draws are independent
between intervals. In a sufficiently high interval
the probability of a repetition before conditioning
is $o(1)$ by \eqref{eq:prefix}.

Consider a reassignment whose highest interval with
a change is $(a,a']$. By \eqref{eq:localdef} the number
of positions to be put in the first list up to $a'$
is at most $N_r(a')+b+O_{W_0}(1)$, regardless of
the upper end of $\cD$. The number of choices is
therefore $O((a')^{1-\delta})$ for some $\delta>0$.
Here and below the choices at $p\le W_0$ cost a fixed
factor depending on the data there. To see the exponent,
increase the total number of positions to
$\lfloor(u+v+2\epsilon)\log a'\rfloor$ and sum binomial
coefficients up to $(v+2\epsilon)\log a'$. This is
strictly below half of the enlarged total for small
$\epsilon$. The bound
\[
           \binom{N}{j}\le
                  \exp\big(\HH(j,N-j)\big)
\]
with $0\log0=0$, homogeneity and continuity of $\HH$
give the assertion by \eqref{eq:entropy}.

For each choice, designate a changed position of the
last interval by its label before seeing the precise
primes. Fix the others and $x$. Condition
\eqref{eq:localwin} confines its logarithm to an interval
of length $\log 2$. The probability is $O(1/a)$ by
Chebyshev's estimate and the lower bound for the
harmonic mass of $(a,a']$ from Mertens' estimate.
The restriction to distinct positions in this interval
costs a bounded factor. Thus the conditional expected
number of choices at high intervals is finite, by
summing $O(a^{-\delta})$ on the dyadic sequence.
Only finitely many choices are possible below any
fixed interval. This proves the lemma.
\end{proof}

\subsect{Two competing divisors}
To prove \eqref{eq:excessgoal} we may discard
$\epsilon_0\cM$ incidences at cost at most this much
in the excess, even if a few whole classes disappear.
Among the remaining incidences it suffices to bound
the number having a competitor in a different class.
We never have to bound the number of ordered pairs of
competitors associated to a discarded incidence.

For two such divisors write \eqref{eq:cross}, with
$a=(r,r')$ and $l,m$ coprime. Then
\begin{equation}\label{eq:ratios}
    |\log(l/m)|\le\log 2,\qquad
       \log(b/a)=2\log K+O_{P,s,t}(1).
\end{equation}
The second estimate follows from $b/a=P(n)/(rr')$.
Fix $\sigma=10^{-6}$. Either one of the pairs
$(l,m)$ and $(a,b)$ has both entries at most $X^{2\sigma}$,
or all four entries exceed $X^\sigma$.
The two cases will use different ways of locating
one of the primes in a short logarithmic interval.

\section{Exchanges involving two small factors}\label{sec:short}

Take $W_0$ large and fixed. By Proposition~\ref{prop:count}
we can discard incidences with $p^2\mid rd$ for any prime
$p>W_0$ at relative cost $O(1/W_0)+o(1)$. At $p\le W_0$
cap the valuations by fixed bounds at further arbitrarily
small relative cost. Here relative costs are measured
against $\cM$. We can retain \eqref{eq:central} for each
of the finitely many deficits, and take at most
$C_1\log\ell$ prime factors of $r$ above $e^T$ by
the domination in Section~\ref{sec:weights}. In particular
\begin{equation}\label{eq:twoctr}
              \ws(r)=(v+o(1))\ell,\qquad
              \ws(d)=(u+o(1))\ell .
\end{equation}
All these requirements may be used for both competitors.
The part of $rd$ on primes up to $Z_0$ has logarithm
$O_{W_0}(\ell^5)$ with fixed caps.

Suppose that one of the pairs in \eqref{eq:ratios}
has both entries at most $X^{2\sigma}$. In the first
pair the primes of $m$ and $l$ move from one factor
to the other. In the second pair the primes of $a,b$
are precisely those which do \emph{not} move above
$W_0$, since their exponents in the product are one.
We call the selected pair the small pair and start
by testing it for primes outside the lists up to $e^T$.

\subsect{A prime of logarithm greater than $T$}
For fixed values of the parts at primes up to $e^T$,
the two exterior parts $a_1,b_1$ of the small pair
satisfy $\log(a_1/b_1)\in I_1$ in a specified interval
of bounded length by \eqref{eq:ratios}. They are
squarefree in product. Uniformly in the centre of $I_1$,
\begin{equation}\label{eq:outside}
 \sum_{\substack{a_1,b_1\le X^{2\sigma},\ a_1b_1>1\\
        \log(a_1/b_1)\in I_1,\ \mu^2(a_1b_1)=1\\
        p\mid a_1b_1\Rightarrow\log p>T}}
        \frac{2^{\omega(a_1b_1)}}{a_1b_1}
                            \ll\ell^{O(1)}/T.
\end{equation}
Indeed designate one prime in either factor and fix the
others. The sum of its reciprocal is $O(1/T)$ by
Chebyshev. The other primes cost at most
$\prod_{e^T<p\le X^{2\sigma}}(1+4/p)\ll\ell^{O(1)}$.
Allowing all designations gives an upper bound.

We explain why this estimate applies here despite
conditioning on the list sizes. Use
Lemma~\ref{lem:lists} in the bases \eqref{eq:base}.
Read the two lists up to $e^T$ and the capped
valuations at the finitely many small places.
At the additional squarefree modulus $a_1b_1\le X^{4\sigma}$
require the prescribed prime divisors of $r,d$.
For any split of that modulus the probability is at most
$2^{\omega(a_1b_1)}/(a_1b_1)$ independently of the lists.
We may combine splits into one test by requiring
membership in exactly one of the two factors at each
of those primes. The majorant for the extra classes is
then simply divisibility of $rd$ by the modulus, of
mean $\le4^{\omega(a_1b_1)}/(a_1b_1)$, summable over these
moduli with cost $\ell^{O(1)}$. This meets part 3 of
Lemma~\ref{lem:lists}. The test of existence of any
admissible internal assignment can be taken as an
indicator before estimating its mean by a union bound.

In fact the number of internal assignments is at most
$L^{\HH(u,v)+o(1)}$. The choice of the positions up to
$e^T$ going to $r'$ has size at most $i$ and the total
number of positions is $(u+v+o(1))\ell$ by
\eqref{eq:twoctr}. Since $v<u$, use the binomial sum
bound of Lemma~\ref{lem:local}. The fixed caps only
give a constant. For a given assignment the parts of
the small pair at those places are determined, so we
can apply \eqref{eq:outside}. In the original count it
suffices to retain $i_1,j_1$ on $\cS$ with the sizes
of \eqref{eq:convert}, omitting other restrictions
when bounding their total mass. The polynomially many
choices and the two probability ratios there cost
$\ell^{O(1)}$. Thus this case costs at most
\[
           \cM L^{\HH(u,v)+o(1)}\ell^{O(1)}/T+o(\cM)=o(\cM).
\]
Here \eqref{eq:entropy} is essential.

\subsect{All primes of the pair are on the lists}
Below $e^T$ we need a bound with no power of $\ell$
lost as we approach the small primes. Use the domination
at the end of Section~\ref{sec:weights} for the first
incidence. Keep the two list sizes in \eqref{eq:twoctr},
conditioning on the realised second size for $u=1$.
Fix the data up to $W_0$. Above $W_0$ the two presence
lists are disjoint on the retained incidences. In the
dominating model impose disjointness, discarding its
probability factor for an upper bound. We need only
the two presence indicators there. Thus we need not
read higher valuations in the conditional replacement.
The ratios of the probabilities for a presence on
just one side to that of absence are the same for
the two sides, namely
\[
             g_p=\frac{\sum_{a\ge1}t_p(a)}{t_p(0)}
                               =2/p+O(p^{-2})
\]
at good split primes. The formula sums all positive
valuations on the occupied side.

Consequently, conditional on the counts left in the
two lists, take independent labelled draws with
probabilities proportional to $g_p$ for
$W_0<p\le e^T$ split, and condition on no repeats.
This last conditioning costs a bounded factor in
upper bounds. Indeed the number of draws is $O(\ell)$,
the sum of the $g_p$ is $\sim\ell$ for $W_0$ fixed,
and $\sum_{p>W_0}g_p^2=O(1/W_0)$. We may hence work
with independent draws throughout the upper bound.
The estimates are uniform for the retained sizes.

Partition the logarithms into intervals $(a_2,a'_2]$
of endpoint ratio two from $\log W_0$ up to $T$,
joining the last interval to the preceding one if
necessary so all ratios lie in $[2,4]$. For any
sufficiently small fixed $\epsilon>0$ the bounds
\eqref{eq:prefix} hold at all endpoints $a'_2\ge\log R$
outside probability $O_{W_0}((\log R)^{-c})$ for some
$c>0$, in the limsup as $X\to\infty$.
Indeed the counts at each endpoint are binomial with
means at most $(v+o(1))(\log a'_2+O(1))$ and
$(u+o(1))(\log a'_2+O(1))$ respectively. Apply Chernoff
and sum over the geometric sequence. Take $R$ large
after $W_0$.

For $(l,m)$, a different class must change a prime
$>R$. If $(a,b)$ is the small pair it must also have
a prime $>R$ for large $X$, since otherwise every
position above $R$ would be reversed and
$\ws(d)-i=(u-v+o(1))\ell\to\infty$. Take the highest
interval containing a prime of the pair. Condition
on the intervals of all labelled draws.
\begin{itemize}
\item For $(l,m)$ the positions above $a'_2$ in
logarithm are unchanged, including those outside the
two lists. Thus the number of positions up to $a'_2$
above $W_0$ to go to $r'$ is
$N_r(a'_2)+O_{W_0,\cD}(1)$.
\item For $(a,b)$ all positions above $a'_2$ are
reversed. The number to go to $r'$ in the same initial
range is at most
\[
        N_d(a'_2)-(\ws(d)-i)+O_{W_0}(1).
\]
Indeed $r'$ already contains all primes from $d$
with $a'_2<\log p\le T$. We need no count of those
above $T$ in $d$. For large $X$ the subtracted
quantity is at least $(u-v-\epsilon)\log a'_2$,
since $\log a'_2\le\log T\le\ell$.
\end{itemize}
In either case there are $O_{W_0,\cD}((a'_2)^{1-\delta})$
potential choices for some $\delta>0$ by the proof of
Lemma~\ref{lem:local}. A position of the pair in
the last interval can again be designated by its
label for each choice. The condition in \eqref{eq:ratios}
has probability $O(1/a_2)$ after all other draws are
fixed, even with the translation by $2\log K$.
This proves an error tending to zero relatively as
$R\to\infty$ by geometric summation. The tests just
used read only the two lists, the capped small places
and the allowed deficits. They do not have to test
whether an assignment really gives another incidence.

We have thus proved the bound required in
\eqref{eq:excessgoal} for the small pairs, apart from
the initial exclusions. Their relative cost can be
made arbitrarily small by the choice of $W_0$ and the
valuation caps before passing to the limit in $R$.

\section{When all four factors are large}\label{sec:outer}

Assume now $a,b,l,m>X^\sigma$ in \eqref{eq:cross}.
We cannot impose both exchanged factors as small
extra moduli. Instead we will use $r$ to choose a
short interval for a divisor of $d$, and average
over $d$ on the progression by Proposition~\ref{prop:transfer}.

\subsect{Two restrictions on both incidences}
Retain the exclusions of Section~\ref{sec:short} and
$G(d)=1$, the latter at cost $o(\cM)$.
Take $C_1$ sufficiently large. We may suppose the number
of primes with $\log p>T$ in $rd$ is at most
$C_1\log\ell$ outside $o(\cM)$ incidences.
We proved this for $r$. To verify it for $d$, suppose
$d$ has $>C_1(\log\ell)/2$ such primes. The product
of the least $m_1=\lfloor C_1(\log\ell)/2000\rfloor$
of them is $\le X^{1/500}$ by averaging their logarithms,
since $d\asymp XK$. In Lemma~\ref{lem:lists} retain
$i_1,j_1$ of \eqref{eq:convert} and impose that
product as an additional divisor of $d$. The extra
moduli have total mean at most
\begin{equation}\label{eq:largecount}
       \frac1{m_1!}
           \left(\sum_{e^T<p\le X^{1/500}}2/p\right)^{m_1}
                         \le\frac{(C_2\log\ell)^{m_1}}{m_1!}.
\end{equation}
This dominates the cost of the selections without the
normalisation, by independence in the matrix model.
Choosing $C_1$ sufficiently large pays for the fixed
power of $\ell$ in \eqref{eq:convert} and for the
number of sizes. Use the same cutoff $C_1(\log\ell)/2$
for $r$.

Now choose a large fixed $B_1>6$ and use $U=L/\ell^{B_1}$
as in Section~\ref{sec:averaging}. Set
\[
  \cJ=\{p:U<\log p\le T\},\qquad h_0=(B_1-4)\log\ell,
  \qquad N_r=\#\{p\in\cJ:p\mid r\},
\]
and similarly $N_d$. Fix a small $\epsilon>0$. Retain
only incidences with
\begin{equation}\label{eq:upperband}
     |N_r-vh_0|\le\epsilon h_0,\qquad
                   |N_d-uh_0|\le\epsilon h_0.
\end{equation}
The loss is $o(\cM)$ for fixed $B_1,\epsilon$ by the
domination in Section~\ref{sec:weights}. Indeed with
the disjoint lists and fixed lower data of
Section~\ref{sec:short}, the binomial means are
$(v+o(1))h_0$ and $(u+o(1))h_0$ by Mertens' estimate,
and the variances are $O(h_0)$. We require
\eqref{eq:upperband} on the competing incidence too.
This avoids having to bound multiplicities of any
discarded incidence.

\subsect{A list of tests determined before observing the quotient}
The primes of logarithm at most $T$ in $rd$ account
for $O(\ell T)=o(L)$ in its logarithm, by the caps,
square exclusions and \eqref{eq:twoctr}.
Each of the four factors thus has a prime of logarithm
at least
\[
                  V_1=\frac{\sigma L}{2C_1\log\ell}>T .
\]
Write $l_+,m_+$ for the parts of $l,m$ on primes
of logarithm $>U$. Fix $r$. For $m_+\mid r$ with
$z$ primes of $\cJ$ there are at most
\begin{equation}\label{eq:mchoices}
                     2^{C_1\log\ell}\binom{N_r}z
\end{equation}
choices. By \eqref{eq:ratios},
$\log l_+$ is confined to an interval $I_1$ of length
$O(\ell U)$ about $\log m_+$, because the whole part
below this cutoff has logarithm $O(\ell U)$.
Round the centre to a multiple of $\ell U$ and enlarge
the interval by a fixed factor. There are $O(\ell^{B_1})$
such intervals. If $l_+$ has $w$ primes from $\cJ$,
the second divisor has $N_r-z+w$ there, whence
\begin{equation}\label{eq:zandw}
                      |N_r-z+w-vh_0|\le\epsilon h_0.
\end{equation}

For $w,I_1$ fixed let $F(d)$ test existence of a divisor
$l_+\mid d$ as above with $\log l_+\in I_1$ and
exactly $w$ primes from $\cJ$. Require both $l_+$ and
$d/l_+$ to contain a prime of logarithm at least $V_1$.
Impose also $N_d\le N_d^+=\lfloor(u+\epsilon)h_0\rfloor$,
at most $C_1\log\ell$ primes above $e^T$ in $d$, and
no repeated prime of logarithm $>U$ in $d$. These are
tests on the indicated large part alone, and the full
family has size $\ell^{O_{B_1,C_1}(1)}$.
The condition using $d/l_+$ is available because the
factor $b$ in \eqref{eq:cross} is large.

\subsect{Cost under the ideal measure}
Uniformly in this family and the retained $j_1$, we claim
\begin{equation}\label{eq:barF}
      c_{j_1}(F)\ll
       2^{C_1\log\ell}\binom{N_d^+}{w}
                 \frac{\ell U}L(\log\ell)^2 .
\end{equation}
In the numerator of \eqref{eq:center} choose a prime
of logarithm at least $V_1$ in $l_+$ and one outside,
calling them $p,q$. They occur only once, so they
come from prime ideals of degree one. Remove the two
prime ideals, leaving $\rb$. The weight
$\Bf_{j_1}(\NN\rb)$ is unchanged. For fixed $\rb$
the rest of $l_+$ is chosen in at most
$2^{C_1\log\ell}\binom{N_d^+}{w}$ ways. Given this
choice, the sum of $1/p$ for the admissible primes
is $O(\ell U/V_1)$ by Chebyshev on unit log intervals.
The number of possible $q$ at fixed $p$ is
$O(Y/(pV_1\NN\rb))$. There are at most four choices
of the prime ideals over these primes. Finally
\[
         \sum_{\NN\rb\le 2Y}\frac{\Bf_{j_1}(\NN\rb)}{\NN\rb}
                                                       \ll L .
\]
Indeed enlarge to the Euler product on prime ideals
of norm $\le2Y$, of mass $O(L)$ by Mertens' estimate
for split primes. In that product the rational
presence probabilities on $\cS$ are $2/p-1/p^2$
independently, giving bounded mean for $\Bf_{j_1}$.
Divide by the denominator in \eqref{eq:center}, of order
$Y$, to obtain \eqref{eq:barF}.

\subsect{Summing the tests}
At each allowed $i_1,j_1$ use weights
$\Bf_{i_1}(r)\Bf_{j_1}(d)G(d)$ for an upper bound,
restoring the normalisation at cost in total
$\ell^{C_3}$ relative to $\cM/X$ by \eqref{eq:convert}.
Here $C_3$ is independent of $B_1,C_1$. Retain the
restrictions on $r$. For each $r$ use the union over
\eqref{eq:mchoices} and \eqref{eq:zandw}.
Proposition~\ref{prop:transfer} permits replacement
of each $F(d)$ by $c_{j_1}(F)$ at total cost $o(\cM)$.
Indeed for each fixed test the repetition coefficient
at a root is bounded by a fixed power of $\ell$ by
\eqref{eq:upperband}. Sum the absolute errors over
the family of tests with the precision increased
accordingly. No choice from an unrestricted family
after seeing $r$ is required.

The remaining positive measure has mass $O(X)$ by
\eqref{eq:massone}. Combining the two binomial factors,
\begin{align*}
 \binom{N_r}z\binom{N_d^+}w
     &\le \binom{N_r+N_d^+}{N_r-z+w}\\
     &\le \exp\big((\HH(u,v)+O_{u,v}(\epsilon))h_0\big).
\end{align*}
The first inequality chooses the old positions retained
and the new ones. The second uses \eqref{eq:zandw}
and continuity with bounded derivatives near the two
positive parameters. There are $O_{B_1}((\log\ell)^2)$
pairs $z,w$. The total relative bound is
\[
  \ll \ell^{C_3+2C_1\log 2+1-B_1+
               (B_1-4)(\HH(u,v)+O_{u,v}(\epsilon))+o(1)}+o(1).
\]
Choose $\epsilon$ small enough to keep the coefficient
of $B_1-4$ below one, then $B_1$ sufficiently large.
The bound tends to zero. This last choice affects only
the auxiliary tests, leaving the set being counted
unchanged. Together with Section~\ref{sec:short},
and then making the initial exclusions arbitrarily small,
this proves \eqref{eq:excessgoal}.

\section{Counting once and retaining the list of roots}\label{sec:single}

We can keep more than the indicator of $\cB_X$ in the
signed sum. Record the whole nonempty set
\begin{equation}\label{eq:record}
       \cL_X(n)=\{(r,n\bmod r):(n,r)
                          \text{ is an admissible incidence}\}.
\end{equation}
We use the admissibility of Section~\ref{sec:law}, now
also allowing $\cD=\Z_{\ge0}$. Write $\cB_X$ for the
resulting arguments. The equality and inequality in
Theorem~\ref{th:main} correspond to $\cD=\{0\}$ and
$\cD=\Z_{\ge0}$ respectively.

\begin{thm}\label{th:record}
Under the hypotheses of Theorem~\ref{th:main}, for
$\cD$ nonempty finite or $\Z_{\ge0}$, $l$ fixed periodic
and $f=\lambda$ or $\mu$,
\begin{equation}\label{eq:recordsum}
   \sum_{\cL'\ne\varnothing}
     \abs{\sum_{\substack{n\in\cB_X\\ \cL_X(n)=\cL'}}
                       l(n) f(P(n))}=o(\cM).
\end{equation}
The count in \eqref{eq:main} has constant
\begin{equation}\label{eq:explicit}
  c=(\log 2)c_v c_{u\mid v}
       \sum_{b\in\cD} v^b\,
                    \EE\left(\frac1{M_\infty(b,\cD)}\right).
\end{equation}
For the squarefree count insert
$\ind_{\alpha_p+\gamma_p\le1\ \forall p}$ in the numerator
inside the expectation, with zero count if the local
condition fails at any prime.
\end{thm}

\begin{proof}
First take $\cD$ finite. For each incidence of deficit
$b$ use the reciprocal of the number of admissible divisors
of its class at level $R$. The weights sum to one per
class. The class size is given by
\eqref{eq:localwin}--\eqref{eq:locald} on the observed
data. For bounded valuations at primes $p\le R$ this
reciprocal is a function of finitely many local states
and a step function of $x=\log(r/Y_0)$ with finitely
many endpoints. By Proposition~\ref{prop:count} and
$\Pi_{i-b}(L)/\Pi_i(L)\to v^b$, the limit of
$\sum_n c_R(n)/((t-s)\cM)$ is \eqref{eq:explicit}
with $M_R$ in place of $M_\infty$. To pass to all
valuations use the limiting probabilities at the fixed
primes, of total mass one. The endpoints have limiting
measure zero. We can insert any fixed number of square
exclusions in the same calculation, and then use
\eqref{eq:square} to pass to all primes. Now let
$R\to\infty$ using \eqref{eq:excessgoal} and dominated
convergence. This gives the count.

By Lemma~\ref{lem:local} the inverse multiplicity in
\eqref{eq:explicit} is strictly positive almost surely.
If no prime square divides every value, each event
$\alpha_p+\gamma_p\le1$ has positive probability by
\eqref{eq:local}, and the failure probabilities are
summable. Thus the squarefree constant is also positive.

For the signs, multiply by any function $A_X$ of the
list \eqref{eq:record} of modulus at most one.
Temporarily use the list of each class separately.
Fix $R$ and discard $n$ where $\nu_p(P(n))>H$ at
some $p\le R$. The number of incidences discarded,
relative to $\cM$, has limsup tending to zero with $H$.
For the remaining incidences put
\[
                        q_R=\prod_{p\le R}p^{H+1}.
\]
Given a root $(r,a)$, its deficit, and $n,r,d$ modulo
$q_R$, the \emph{whole class list} at $R$ is determined.
Indeed the local changes prescribe all possible $r'$.
The root modulo the part of $r'$ above $R$ is given
by $a$ since that part is unchanged. For the other
part use $n\bmod q_R$. This works even if a valuation
in $r$ has increased in $r'$.

Divide $A_X$ of the class list by its cardinality and
use this as a multiplier at the incidence. After fixing
the residue data and deficit this is an arbitrary
bounded function of $(r,a)$. By \eqref{eq:root} with
the periodic tests, the signed sum is $o(\cM)$ at
fixed $R,H$, uniformly in $A_X$. The weights add to
$A_X$ of each class list. Replacing the sum of these
values at $n$ by the single value on its full list
costs nothing if $c_R(n)=1$. Otherwise it costs at most
$c_R(n)+1\le3(c_R(n)-1)$ before the fixed multiplier
$l(n)$. Let $H$ tend to infinity and then $R$ to
infinity, using \eqref{eq:excessgoal}. Taking $A_X$
to be the conjugate phase of the inner sum in
\eqref{eq:recordsum}, zero when that sum is zero,
proves the asserted estimate.

Finally for $\cD=\Z_{\ge0}$ first allow $0\le b\le b_0$.
The number of arguments whose list changes on removing
larger deficits is at most the number of removed
incidences. For any $A_X$ of modulus at most one the
cost is bounded by twice that number times $\|l\|_\infty$.
Use \eqref{eq:deficit} and let $b_0\to\infty$.
For each fixed $b$, the local multiplicities with
deficits up to $b_0$ increase to $M_\infty(b,\Z_{\ge0})$
since each finite change is eventually allowed if it
satisfies the one-sided condition. Dominated convergence
with the summable weights $v^b$ proves \eqref{eq:explicit}
in this case. This proves Theorem~\ref{th:record} and,
by summation, Theorem~\ref{th:main}.
\end{proof}

For instance, take $P(n)=n^2+1$ and
$(u,v,\beta)=(1,1/2,1/5)$ in Theorem~\ref{th:main}.
A rule given all the eligible divisors and the residue of $n$ at each
of them can do no better than $1/2+o(1)$ in predicting
the Liouville sign for a uniform retained argument.
Indeed the gain over $1/2$ of the best rule is the
left side of \eqref{eq:recordsum} for $l=1$, divided by
$2|\cB_X|$. There is no individual guarantee for one
prescribed list. The missing case of the empty list
contains almost all arguments. Its signed sum remains
the main obstacle to an unrestricted result.

\section{A window that follows the argument}\label{sec:following}

We finish Theorem~\ref{th:fixed}. First consider divisors
of size comparable to $X$ in a fixed interval, with the
same deficits as in Section~\ref{sec:single}.

\begin{prop}\label{prop:near}
Let $c_1>0$ be fixed and assume the hypotheses of
Theorem~\ref{th:fixed}. For $n\in J$ require a divisor
$r'\mid P(n)$ with $c_1X<r'\le2c_1X$ and
$i-\omega(r')\in\cD$ with $i=v\ell+O(1)$.
Here $\cD$ is a fixed nonempty finite subset of
$\Z_{\ge0}$ or all of $\Z_{\ge0}$.
The number of such $n$ counted once is asymptotic to
\[
                        (t-s)c\,X\Pi_i(L)
\]
with $c$ of \eqref{eq:explicit} at $u=1$.
The squarefree formula there also holds. Both signed
sums in \eqref{eq:main} are $o(X\Pi_i(L))$ on this set.
\end{prop}

\begin{proof}
Take first a finite $\cD$. Proposition~\ref{prop:atX}
and the harmonic law in Section~\ref{sec:harmonic}
give the same limiting local data \eqref{eq:local}
with $u=1$, and the uniform logarithmic coordinate
is now $\log(r'/(c_1X))$. The domination at the end of
Section~\ref{sec:weights} follows from the unsigned
comparison in Proposition~\ref{prop:atX} by
\eqref{eq:dom} and \eqref{eq:lift}. Here the comparison
is needed for the lists and the count exterior to them.
For the reciprocal of the class size, after capping
valuations at fixed primes, only fixed periodic tests
and log intervals of the divisor are needed. Thus
\eqref{eq:signatX} suffices in the proof of
Theorem~\ref{th:record} when the multiplier of the
class is just one. We must check \eqref{eq:excessgoal}.

For two eligible divisors $r',r''$ take the decomposition
\eqref{eq:cross} with first pair $r',d'$.
In \eqref{eq:ratios} the second logarithm is now $O(1)$.
Section~\ref{sec:short} applies without other changes.
For the exterior part of a small pair use the basis
count at $K=1$, and for the internal part the domination
just noted. In particular disjointness and the caps
are used exactly as there. This also covers a large
complementary factor shared by the two decompositions.

In the case of four large factors impose the preliminary
restrictions of Section~\ref{sec:outer} on both incidences.
The case of many exterior primes in $d'$ uses
\eqref{eq:largecount} at $K=1$. The upper band restrictions
follow from the two lists in Proposition~\ref{prop:atX}.
We can require $G(d')=1$ by that proposition.
Omit also the incidences with no mark as in
\eqref{eq:nomark}, with relative cost
$O((\alpha/\beta_1)^v)+o(1)$ for the excess.

For the first incidence lift to \eqref{eq:marked} on a
dyadic interval of marks. All primes of logarithm $>U$
stay on their original sides. In particular the choices
of $m_+$ in \eqref{eq:mchoices} are determined by $r$,
the event $F(d')$ equals $F(d)$ for each test in
Section~\ref{sec:outer}, and \eqref{eq:zandw} still uses
the second original divisor. The counts on $\cS$ and
the requirement $G$ are unchanged. For an upper bound
forget the mark conditions after this lifting.
One $(n,r)$ accounts for at most $1+\ell^{1/4}$ retained
possibilities for $(n,r')$ since $\wz(d')\le\ell^{1/4}$
and $p\mid d$. We count only the existence of a
competitor for each such incidence.

Now apply the summation of Section~\ref{sec:outer}
to $r,d$ at this $K$. Its ideal upper bound
\eqref{eq:barF} is uniform over these scales.
The factors $1+\ell^{1/4}$ and $O(\ell)$ intervals of
marks add just a fixed power of $\ell$ independent of
$B_1$ to the final bound. The coefficient of $B_1$ in
the exponent remains negative by $\HH(1,v)<1$ with
$\epsilon$ sufficiently small. Take $B_1$ large and
then the precision in Proposition~\ref{prop:transfer}
large enough for all the tests. This bounds the
remaining excess by $o(\cM)$. Release the unmarked
exception by letting $\alpha\downarrow0$, and release
the small-prime caps and cutoffs as in
Section~\ref{sec:short}. Thus \eqref{eq:excessgoal}
holds. Counting once by reciprocal class sizes and
then using the deficit tail of Proposition~\ref{prop:atX}
gives the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:fixed}]
For $n\in J$ replace $c_1X<r'\le2c_1X$ by
$n/2<r'\le n$. For the moment keep $i$ fixed on $J$.
Partition $n/X$ into intervals of length at most
$\epsilon$, using $O_{s,t}(1/\epsilon)$ intervals,
and freeze the window at each midpoint. The symmetric
difference in the divisor condition lies in two
intervals of logarithmic length $O_s(\epsilon)$.
Over one argument interval their incidence count is
$O_{P,s,t}(\epsilon^2 X\Pi_i(L))+o_\epsilon(X\Pi_i(L))$
by Proposition~\ref{prop:atX} and Lemma~\ref{lem:harm},
first for bounded deficits and then using the geometric
tail. This bounds also the cost in counts of distinct
arguments, squarefree counts and signed sums.
The constant $c$ in Proposition~\ref{prop:near} is
independent of the midpoint. Summing and letting
$\epsilon\to0$ gives the same formula on $J$.

The moving threshold $i(y)=\lfloor v\log\log y\rfloor$
has at most one jump on $J$ for large $X$.
Treat the two indices separately, rounding the position
of a jump to a fixed grid of mesh $\epsilon X$. The
cost of the one boundary interval is bounded using the
larger threshold with the inequality. The Poisson
masses for the two indices are comparable. Hence the
count for either choice of $\cD=\{0\},\Z_{\ge0}$ is
\begin{equation}\label{eq:moving}
            c\int_{sX}^{tX}\Pi_{i(y)}(L)\dd y
                        +o\big(X\Pi_{i(X)}(L)\big).
\end{equation}
The corresponding signed sums have only the error term.
The squarefree count uses its own constant in
\eqref{eq:moving}. Thus the ratio of the two constants
does not depend on the rounding.

Finally split $[1,X]$ into dyadic intervals from the
right. On each of size $Y'\ge\sqrt X$ the order of the
count is $\ll Y'\Pi_{i(X)}(L)$ by Stirling's formula
and $\log Y'\asymp\log X$. On the last interval
$(X/2,X]$ there is the corresponding lower bound.
It is enough to sum over a fixed number of the last
intervals, then let that number tend to infinity, since
the part below $\sqrt X$ is negligible. This gives
\eqref{eq:fixedset} and the limiting squarefree
proportion, completing the proof.
\end{proof}

\section{Observing one prime exactly}\label{sec:ranks}

The estimates at a fixed cutoff will now serve two
purposes. They give a limit in distribution for the
sizes of the primes, and they allow cancellation even
when grouping by the \emph{value} of a single prime.

\begin{proof}[Proof of Theorems~\ref{th:ranks}, \ref{th:smooth} and \ref{th:poisson}]
Work on $sX<n\le tX$ with the windows of
Propositions~\ref{prop:count} and \ref{prop:atX}.
Fix a deficit, using $r,d$ for the factors also in
\eqref{eq:atX} before removing the mark. On each side
partition $(\sigma,2]$ into finitely many fixed intervals
and record the numbers of entries of $\mathcal L_X^+$
in them. We always count with multiplicity.
There are boundedly many possible records.

\emph{The two sides on incidences.}
Each record indicator depends only on $B_\sigma$ of
the corresponding factor. The calculation in
Section~\ref{sec:smooth} gives convergence under
$\mathcal Q_{X,\sigma}$ to the record probability for
$\mathrm{PD}(1)$. No entry of a limiting list can be at
a fixed endpoint with positive probability, by
\eqref{eq:PD}. Apply \eqref{eq:lawinc} with both tests
independent of the index, retaining the record test for
the divisor. In the proof of Proposition~\ref{prop:count}
the latter test can be kept on $r$ after taking absolute
values in the conditional replacement. In the proof
of Proposition~\ref{prop:atX}, after \eqref{eq:marked},
it too can be kept on the reduced divisor at that step
since the mark is smaller than $X^\sigma$.
Thus the calculation for the divisor in
Section~\ref{sec:smooth} applies.

Consequently the two records have as limit the records
of independent $\mathrm{PD}(v)$ and $\mathrm{PD}(1)$
lists. The joint limit is independent of the logarithmic
position and the limiting fixed valuations of $r,d$.
With a sign, periodic tests and fixed subintervals for
the logarithmic position, the sums on each pair of
records are negligible by \eqref{eq:signatX}.
In the lower window the estimate holds in the sum of
absolute values over roots. The second test is chosen
before this sum.

\emph{Passing to arguments.}
For a joint observation that uses only the union of
the two lists, the test value is identical at all
incidences of an argument. At a fixed cutoff $R$ for
local changes and fixed valuation caps as in
Section~\ref{sec:single}, the reciprocal of the class
size is a function of the capped valuations, the deficit
and the logarithmic position. Only a fixed partition
of the logarithmic interval is needed. Weighting by
this reciprocal leaves the limiting record law unchanged
on the union and multiplies the count by the same
class factor as before. In the signed sum we can use
the same weighting on each pair of records, since capped
valuations are periodic data. Reassemble the pairs before
applying the bound on the excess in \eqref{eq:excessgoal}.
This also permits the multiplier of the class list
in Theorem~\ref{th:record} in the lower window.
The errors on lifting caps, taking $R\to\infty$ and
restoring the deficit tail are bounded by the unrestricted
positive estimates. Squarefree restrictions use
\eqref{eq:square} in the same way.

In particular the bound $P^+(P(n))\le X^\alpha$,
$\alpha>0$, has limiting probability $R_v(\alpha)R_1(\alpha)$
by taking $\sigma<\min(\alpha,1)$ and using
Lemma~\ref{lem:scalePPP}. The two records can likewise
be used to locate the first $k$ entries of the union
to any fixed precision, assigning zero to any entries
below the cutoff. Letting $\sigma$ and the mesh decrease
gives the joint limit at each finite set of ranks, also
with the sign. The total of the list is $\log P(n)/L=2+o(1)$
on these intervals, and the limit list has mass two
almost surely. Thus the expected tail after $k$ entries
has limit tending to zero as $k\to\infty$. Truncation
of bounded Lipschitz tests on $\ell^1$ proves the claimed
convergence in this space.

\emph{Arbitrary tests of the count.}
By taking phases, \eqref{eq:countobs} amounts to replacing
a test $a(D(P(n)),\mathcal W_X(n))$ of modulus at most one by
$\sum_k\pi_X(k)a(k,\mathcal W_X(n))$ with total error $o(|\mathcal E|)$,
uniformly in $a$. At any fixed deficit the reference
law in Proposition~\ref{prop:largesign} may be taken to be
$\pi_X$, by \eqref{eq:poisTV}. For the observation of the
list of roots use $a(k,\cdot)$ on the reconstructed class
list as a multiplier at the root, exactly as in the proof
of Theorem~\ref{th:record}. Given the fixed local data
and the deficit this is an allowed $A_k$. A fixed ceiling
$P^+(P(n))\le X^\alpha$ can be included by two indicators,
one in $A_k$ and one in $J_k$, at any $\sigma<\min(\alpha,1)$.
Apply the last assertion of Proposition~\ref{prop:largesign}
and pass from the classes to the arguments as before.

For the other observation fix the rank $h$. Discard
pairs of records with fewer than $h$ points in total
above $\sigma$ or with two points in the same interval
of a common partition, counting both sides. Each decision
depends only on the union, so all incidences of the
same argument are retained or discarded together.
At fixed $\sigma$, the limiting probability of a shared
interval tends to zero with the mesh. Indeed the lists
are almost surely simple even after taking their union.
In \eqref{eq:PD} the later of two entries before sorting
has a continuous conditional law given the earlier draws.
There are also infinitely many strictly positive entries,
so the loss for too few entries tends to zero as
$\sigma\downarrow0$.

For each remaining record pair we know the side and
the rank on that side of $p_h(P(n))$. Hence
$a(k,p_h(P(n)))$ times the two record indicators is a
product of the two allowed tests in
Proposition~\ref{prop:largesign}. Only the winning side
reads a prime exactly. Include the two ceiling indicators
if requested. Use the last assertion of the proposition
with the class weights as before. Reassemble the pairs
before bounding the excess. The bound is uniform in $a$
for a fixed partition. All discarded incidences are
charged at most twice their unsigned mass for the
difference. Refine the partition and let $\sigma$ decrease
to zero. This proves the claimed replacement. Taking
$a(k,p)=(-1)^k a_1(p)$ with $a_1(1)=0$, using $D=\Omega$
and choosing conjugate phases for $a_1$ gives
\eqref{eq:exactrank}, with squarefree restrictions
as before for M\"obius.

\emph{Moving the bounds.}
For the window following $n$ and the moving threshold use
the partition in Section~\ref{sec:following}. Positive
boundary costs suffice for all the tests just used.
On $sX<n\le tX$ we can pass to $n^\alpha$ in
\eqref{eq:smooth} by sandwiching between
$X^{\alpha-\epsilon}$ and $X^{\alpha+\epsilon}$.
The differences in the count tests on both sides
and in signed sums, including the sum of
absolute values over root lists in the lower window,
are bounded by a constant times the count in this band.
Its limiting relative mass tends to zero with $\epsilon$.

Finally on the fixed set use the dyadic summation of
Section~\ref{sec:following}. On each of finitely many
last intervals replacing the logarithmic denominator
by $\log X$ changes the lists by $o(1)$ in $\ell^1$.
The earlier intervals have arbitrarily small relative
mass as the number of last intervals grows. The mean of the Poisson variable changes by $o(1)$
on these intervals and the translation $i$ by $O(1)$.
These changes have negligible cost by \eqref{eq:poisTV}.
This proves all three theorems.
\end{proof}

\subsect{The square-root threshold}
For $1/2\le\alpha\le1$ one has
\[
                    R_w(\alpha)
              =1-w\int_\alpha^1\frac{(1-t)^{w-1}}{t}\dd t.
\]
Indeed the point-sum identity in Lemma~\ref{lem:scalePPP}
gives $xG'_w(x)=w(G_w(x)-G_w(x-1))$ on $x>0$ for
$G_w(x)=\prob(D_w\le x)$, since the right side is a
continuous density of $x\dd G_w(x)$. Also
$G_w(x)=x^wG_w(1)$ for $0\le x\le1$.
Differentiating \eqref{eq:R} at $x=1/\alpha>1$ gives
\[
       \frac{\dd}{\dd x}R_w(1/x)
           =-w x^{-w}(x-1)^{w-1}R_w(1/(x-1)).
\]
Since $R_w(1/x)=1$ on $0<x\le1$, for $w=1$ this
identifies $R_1(1/x)$ with the Dickman
function. Integrating on $1\le x\le2$ gives the formula
above. For the set \eqref{eq:opening}, the fraction at
each sign with all primes below or equal to $\sqrt n$
therefore tends to
\[
          (1-\log(1+\sqrt2))(1-\log 2)=0.036400849\ldots .
\]
This is a proportion within the selected set. In fact
for $X<n\le2X$ and $P(n)=n^2+1$ an individual prime
$p>4X$ dividing the value would determine $n$, since
the two possible roots are opposite modulo $p$.
On either of our selected sets such a prime occurs
with probability tending to zero by the two list laws.

\appendix
\section{A zero-free strip for the prime estimate}\label{sec:strip}

This appendix proves the limited uniformity needed in
Lemma~\ref{lem:prime}. An estimate of Vinogradov--Korobov
type would give more than we need. For that approach see
Coleman \cite{Coleman} and the formulation in
\cite[Section 1.1 and Theorem 2.5]{KOP}.
We give the argument here to specify the convention on
rational generators. For example in $\Q(i)$ the congruence
$z\equiv1\bmod5$ permits $z=-4$, on which $z/|z|$ is $-1$.
We need the odd types as well.

Fix $A_0,B_0>0$, $m\le\ell^{A_0}$ and take a nonprincipal
character $\Psi$ on ideals prime to $m$ such that
\[
  \Psi((z))=\exp(i\xi\ang(z)),\qquad |\xi|\le X^2,
\]
for generators congruent to one at $m\OO$ and totally
positive in the real case. The angle is $\arg z$ or
$\frac12\log(z/\bar z)$, respectively. Thus there is no
norm component. This includes the nonprincipal characters
in \eqref{eq:character} with $\xi=2\pi h/P_m$. Put
\[
       \delta=\ell^{B_0}/L,\qquad
       W=\exp(L/\ell^{B_0+2}),\qquad r_0=1/\log W .
\]
We prove for large $X$ that
\begin{equation}\label{eq:strip}
       L(s,\Psi)\ne0\qquad
       (\Re s\ge1-\delta/10,\quad |\Im s|\le 2L^{A_0}).
\end{equation}
All series for characters at modulus $m$ omit its primes.

\subsect{A polynomial estimate with varying degree}
For $d\ge2$ write $D=d(d+1)/2$ and let $J_{s,d}(H)$
count equal power sums of orders $1,\ldots,d$ for two
lists of $s$ integers each in $[1,H]$. We record the
elementary iteration of Vinogradov's method to keep
track of constants. See \cite[Theorem 3]{FordInt} for a
much more precise quantitative treatment. For some
$s\ll d^2\log(2d)$,
\begin{equation}\label{eq:moment}
 J_{s,d}(H)\le \exp(O(d^{10}))H^{2s-D+10^{-4}}.
\end{equation}
Start with $s=D$ and defect $\Delta_1=D$ in place of
$10^{-4}$. A step from $s$ to $s+d$ multiplies the
defect by $1-1/d$. If the first list at the new order
has fewer than $d$ distinct values, there are at most
$H^{d-1}d^{s+d}$ choices. After fixing $s$ terms of the
other list, the remaining $d$ are determined up to a
permutation by Newton's identities. This contribution
is admissible since $s\ge D$.

Otherwise choose $d$ positions with distinct values.
One of the first $d^3+1$ primes $p>\max(d,H^{1/d})$
separates them modulo $p$, by considering the product
of their differences. By Bertrand's postulate we have
$p\le\exp(O(d^3))H^{1/d}$. Write
$f(\boldsymbol\theta)=\sum_{n\le H} e(\sum_{j=1}^d\theta_j n^j)$
and let $F_p$ be $f^d$ restricted to tuples separated
modulo $p$. Orthogonality on the $d$-torus and Cauchy's
inequality bound the contribution for this choice by
\[
        J_{s+d,d}(H)^{1/2}
                \left(\int|F_p|^2|f|^{2s}\right)^{1/2}.
\]
In the integral it suffices by convexity to use $p^{2s}$
times the maximum with $f$ restricted to one residue
$c\bmod p$. Translate by $-c$. The two tuples of $F_p$
have matching power sums of order $j$ modulo $p^j$.
The first tuple costs $H^d$. For the second, completing
all power sums modulo $p^d$ costs $p^{D-d}$, after
which there are at most $d!$ preimages. Indeed use
Newton's identities modulo $p$ and the invertible
Vandermonde Jacobian at each lift, with $p^d\ge H$.
The remaining variables after division by $p$ cost at
most $J_{s,d}(\lceil H/p\rceil)$, even for prescribed
differences of power sums, by orthogonality and the
triangle inequality.

For $H>\exp(10d^4)$ we can take $p\le H$ in this argument.
The exponent obtained after squaring and cancelling is
\[
 2s-D+\Delta_1+d+(d^2-\Delta_1)/d
                   =2(s+d)-D+(1-1/d)\Delta_1 .
\]
The cost in the logarithm of the constant per step,
including the square of the number of choices of
positions and prime, is $O(d^5+s\log(2d))$.
For smaller $H$ a logarithmic cost $O(d^6)$ in the
trivial bound suffices at any step. Iterating
$\lceil d\log(10^5d^2)\rceil$ times proves \eqref{eq:moment}.

For a real polynomial $Q_1$ of degree $k\ge3$ with
leading coefficient $\alpha$ assume
\[
                   H^{1/100}\le M_1=|\alpha|H^k\le H^{1/5}.
\]
Then for an absolute $c>0$,
\begin{equation}\label{eq:Weyl}
       \abs{\sum_{n\le H}e(Q_1(n))}
                \ll \exp(O(k^{10}))H^{1-c/k^3}.
\end{equation}
Take $d=k-1$ and $s$ from \eqref{eq:moment}. Translating
by any integer $h\le H/\sqrt{M_1}$ changes the sum by
$O(H/\sqrt{M_1})$. The coefficient of degree $d$ varies
by $k\alpha h$, with that of degree $k$ unchanged.
For $H>\exp(10 k^4)$ a step of $\lceil H/(kM_1)\rceil$
gives $\gg\sqrt{M_1}$ translates with these degree-$d$
coefficients separated modulo one by $\ge H^{-d}$.
The total variation is less than $1/2$.
For the $s$th power of a translated sum, group by the
power sums of orders $1,\ldots,d-1$, at most
$(2s)^{d-1}H^{D-d}$ possibilities. Use Cauchy's
inequality on these groups and the additive large
sieve \cite{MV} on the last power sum, of length
$\le sH^d$. The terms of degree $k$ are fixed phases in the
coefficients. The sum of the $2s$th powers of the moduli
over the translates is at most
$(C s)^d H^D J_{s,d}(H)$. Division by the number of
translates and \eqref{eq:moment} give \eqref{eq:Weyl}.
The constant covers the smaller $H$ as well.

\subsect{Cancellation on lines}
Suppose $\xi\ne0$. For $N\ge W$, $N<N'\le2N$, uniformly
also with $|\xi|\le 2X^2$ and $|t|\le 6L^{A_0}$, we claim
\begin{equation}\label{eq:Heckesum}
 \sum_{N<\NN\ra\le N'}\Psi(\ra)(\NN\ra)^{-it}
                     \ll N^{1-c_1/\ell^{C_3}}
\end{equation}
for fixed positive $c_1,C_3$.
In each ordinary narrow class take a fixed integral ideal
$\rb$ of the inverse class. Use generators $z$ of
$\ra\rb$ in a single period of the units, totally
positive in the real case. Split the lattice $\rb$
into classes modulo $m\rb$. The condition $(\NN\ra,m)=1$
is determined there, as it requires the valuation of $z$
to be that of $\rb$ above all primes of $m$. The ratio of
two such elements of the same residue is congruent to
one at the modulus. Thus up to a constant on the class
the phase is
\[
              \exp(i(\xi\ang(z)-t\log\NN z)).
\]
Put $S=\sqrt N$ and $R=\max(|\xi|,|t|)$.

If $R\le S^{1/4}$, replacing the sums by integrals costs
$O_{\field}(m^2(1+R)S)$ by the boundary length and
the gradient on the period. The sum of the integrals
vanishes. Indeed if $\exp(i\xi P_1)=1$, integrate in
angle at each norm, using the constant Jacobian in
norm and angle. Otherwise multiplication by a unit of
angle $P_1$ permutes the allowed residue classes and
multiplies their phase constants by $\exp(-i\xi P_1)$.
Here the constants are defined on the residue classes
before reduction to a period. This proves the claim in
the first case.

Let $R>S^{1/4}$ and put
\[
  \gamma=\frac{\log R}{\log S},\qquad k=\lceil 8\gamma\rceil+1,
   \qquad H=\lfloor S^{1-\gamma/(k+1/2)}\rfloor,\qquad
                  \nu=\frac{\gamma}{2k+1}.
\]
Thus $3\le k\ll\ell^{B_0+2}$, $1/36\le\nu\le1/16$.
Take as a primitive vector of $\rb$ the least positive
rational integer $c_2$ in it. On a line in one residue
the step is $mc_2$. For the phase in units of $2\pi$,
the Taylor coefficient of order $k$ at $z$ is, up to
a sign and the factor $(mc_2)^k/(2\pi k)$,
\[
 \Re\big((-2t-i\xi) z^{-k}\big)
  \quad\text{or}\quad
 (-t+\xi/2)z^{-k}+(-t-\xi/2)\bar z^{-k},
\]
respectively. Delete angles within $S^{-1/200}$ of
a zero of this expression, including a zero just outside
the period. There are $O_{\field}(k)$ such intervals,
costing $O_{\field}(k(S^{2-1/200}+S))$ lattice points.
In the imaginary case the angular factor is sinusoidal.
In the real case the two exponentials have at most one
cancellation. With opposite signs, division by the term
of larger absolute value leaves a factor of modulus
$1-\exp(-2k|\ang(z)-\theta_0|)$ for a zero $\theta_0$.
This gives on the remaining lines, for the coefficient
$\alpha_k$,
\[
        R S^{-k-1/200-o(1)}\le|\alpha_k|\le R S^{-k+o(1)}.
\]
Powers of $m^k$ and factors $\exp(O_{\field}(k))$
are absorbed in $S^{o(1)}$ uniformly.

There are $O_{\field}(k)$ components per line. Use full
blocks of $H$ indices, dropping $O_{\field}(m^2 k S H)$
points in incomplete blocks. On each block the logarithm
series gives a remainder
$\ll R(C_{\field}mH/S)^{k+1}=S^{-\nu+o(1)}$
for the degree-$k$ approximation, whereas
\[
        S^{\nu-1/200-o(1)}
             \le |\alpha_k|H^k\le S^{\nu+o(1)} .
\]
These bounds are between $H^{1/100}$ and $H^{1/5}$.
Translation of the initial index does not change the
leading coefficient. Apply \eqref{eq:Weyl} to each block.
Since $\log S\ge L/(2\ell^{B_0+2})$ dominates any fixed
power of $\ell$, the exponential constant in $k$
is absorbed, proving \eqref{eq:Heckesum}.

\subsect{The local disk}
For $\xi\ne0$, $\Re s\ge1-r_0$ and $|\Im s|\le6L^{A_0}$,
\[
                 |L(s,\Psi)|+|L(s,\Psi^2)|\ll\log W .
\]
Count ideals up to $W$ and then sum \eqref{eq:Heckesum}
dyadically with partial summation for the real power.
This also gives holomorphy on the disks below.
The square still has nonzero type. For $\xi=0$ the
classical convexity bound for Hecke $L$-functions gives
$L^{O(1)}$ on this strip for both characters, with the
factor $1+|s-1|^{-1}$ allowed for a principal square.
Here the field is fixed, the norm of the conductor
is $\le m^2$, and the height is polynomial in $L$.

Consider $s_0=1+\delta+it$ with $|t|\le2L^{A_0}$.
If $\Psi^2$ is principal suppose first $|t|\ge L^{-1/5}$,
so the disk at $1+\delta+2it$ of radius $r_0/2$ avoids
the pole by $\gg L^{-1/5}$. The Euler product gives
$|L(s_0,\Psi)|\gg\delta$. We have
\begin{equation}\label{eq:disk}
 -\Re\frac{L'}{L}(s_0,\Psi)
 \ \le\ -\sum_{|\rho-s_0|\le r_0/4}\Re\frac1{s_0-\rho}
                +O(\ell/r_0).
\end{equation}
Indeed, use the disk of radius $r_0/2$. Jensen's
formula counts $O(\ell)$ zeros up to radius $r_0/4$.
Divide out their Blaschke factors in the larger disk.
The upper bound on the boundary is unchanged, and the
central modulus has not decreased. A logarithm of the
quotient exists in the half-radius disk. Its derivative
at the centre is $O(\ell/r_0)$ by Borel--Carath\'eodory.
The denominators of the Blaschke factors contribute
$O(1/r_0)$ each.

All the real parts in the sum of \eqref{eq:disk} are
nonnegative. If $\beta_1+it$ with $\beta_1\ge1-\delta/10$
is a zero, keep that term. Use the same estimate, dropping
all zeros, at $1+\delta+2it$ for $\Psi^2$. Positivity of
$3+4\cos x+\cos(2x)$ at prime ideal powers and the simple
pole of $\zeta_{\field}$ give
\[
    0\le 3/\delta-4/(1.1\delta)+O(1+\ell/r_0),
\]
impossible for large $X$ since $\delta\ell/r_0=1/\ell$.

There remains a nonprincipal real character of type zero
with $|t|<L^{-1/5}$. By class field theory its primitive
character corresponds to a quadratic extension of
$\field$ of absolute discriminant $O_{\field}(m^2)$
by the conductor-discriminant formula. The quotient of
zeta residues gives $L(1,\Psi_{\rm prim})\gg_{\field}1/m$
by the class number formula. Regulators in bounded degree
are bounded below, by Northcott's finiteness theorem for
the shortest nonzero logarithmic unit vector and Minkowski's
theorem on the regulator lattice. Convexity and Cauchy's
estimate bound the derivative of the primitive function
in $|s-1|\le1/8$ by a fixed power of $m+1$. Hence its
value cannot vanish within $2L^{-1/5}$ of one. The omitted
Euler factors have no zero here. This proves \eqref{eq:strip}.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance in developing
the arguments, drafting the manuscript, testing finite identities,
checking the references and conducting internal reviews.
These are proposed proofs. No part is claimed to have been
verified and understood by a human. The results in this paper
have not been formally verified in Lean.


\begin{thebibliography}{99}
\raggedright
\interlinepenalty=10000
\setlength{\itemsep}{2.5pt}

\bibitem{ABT}
R.~Arratia, A.~D.~Barbour and S.~Tavar\'e,
\emph{The Poisson--Dirichlet distribution and the
scale-invariant Poisson process}, Combin. Probab. Comput.
\textbf{8} (1999), 407--416. \doi{10.1017/S0963548399003910}.

\bibitem{AKM}
R.~Arratia, F.~Kochman and V.~S.~Miller,
\emph{Extensions of Billingsley's theorem via multi-intensities},
2014. \arp{1401.1555v1}.

\bibitem{BFJ}
V.~Bernal, D.~Flores and A.~Jaramillo,
\emph{Attenuated Poisson Dirichlet approximations for
divisibility configurations}, 2026. \arp{2606.30349v1}.

\bibitem{BR}
A.~Bharadwaj and B.~Rodgers, \emph{Large prime factors
of well-distributed sequences}, Canad. Math. Bull.,
published online 17 April 2026. \doi{10.4153/S0008439526101982}.
Cited version \arp{2402.11884v4}.

\bibitem{Bill}
P.~Billingsley, \emph{On the distribution of large prime
divisors}, Period. Math. Hungar. \textbf{2} (1972), 283--289.
\doi{10.1007/BF02018667}.

\bibitem{BFMW}
J.~W.~Bober, D.~Fretwell, G.~Martin and T.~D.~Wooley,
\emph{Smooth values of polynomials}, J. Aust. Math. Soc.
\textbf{108} (2020), 245--261. \doi{10.1017/S1446788718000320}.
Cited version \arp{1710.01970v1}.

\bibitem{BCG}
P.~Borwein, S.~K.~K.~Choi and H.~Ganguli,
\emph{Sign changes of the Liouville function on quadratics},
Canad. Math. Bull. \textbf{56} (2013), 251--257.
\doi{10.4153/CMB-2011-166-9}. Cited version \arp{1109.3107v1}.

\bibitem{BST}
T.~Browning, E.~Sofos and J.~Ter\"av\"ainen,
\emph{Bateman--Horn, polynomial Chowla and the Hasse principle
with probability 1}, J. Reine Angew. Math., published online
25 August 2026. \doi{10.1515/crelle-2026-0062}.
Cited version \arp{2212.10373v2}.

\bibitem{CFMRS}
J.~Cassaigne, S.~Ferenczi, C.~Mauduit, J.~Rivat and A.~S\'ark\"ozy,
\emph{On finite pseudorandom binary sequences IV: The Liouville
function, II}, Acta Arith. \textbf{95} (2000), 343--359.
\doi{10.4064/aa-95-4-343-359}.

\bibitem{Coleman}
M.~D.~Coleman, \emph{A zero-free region for the Hecke $L$-functions},
Mathematika \textbf{37} (1990), 287--304.
\doi{10.1112/S0025579300013000}.

\bibitem{Dartyge}
C.~Dartyge, \emph{Entiers de la forme $n^2+1$ sans grand
facteur premier}, Acta Math. Hungar. \textbf{72} (1996),
1--34. \doi{10.1007/BF00053694}.

\bibitem{DMT}
C.~Dartyge, G.~Martin and G.~Tenenbaum, \emph{Polynomial
values free of large prime factors}, Period. Math. Hungar.
\textbf{43} (2001), 111--119. \doi{10.1023/A:1015237700066}.

\bibitem{DG}
D.~Del Gobbo, \emph{Positive M\"obius values of $n^2+1$.
An elementary three-norm construction with small prime factors},
version 0.1, 2026. \doi{10.5281/zenodo.24575161}.

\bibitem{EG}
D.~Elboim and O.~Gorodetsky, \emph{Multiplicative
arithmetic functions and the generalized Ewens measure},
Israel J. Math. \textbf{262} (2024), 143--189.
\doi{10.1007/s11856-024-2609-x}. Cited version \arp{1909.00601v3}.

\bibitem{Ford}
K.~Ford, \emph{The distribution of integers with a divisor in
a given interval}, Ann. of Math. (2) \textbf{168} (2008), 367--433.
\doi{10.4007/annals.2008.168.367}. Cited version \arp{math/0401223v5}.

\bibitem{FordInt}
K.~Ford, \emph{Vinogradov's integral and bounds for the Riemann
zeta function}, Proc. London Math. Soc. (3) \textbf{85}
(2002), 565--633. \doi{10.1112/S0024611502013655}.
Cited version \arp{1910.08209v1}.

\bibitem{FQ}
K.~Ford and G.~Qian, \emph{The distribution of divisors of polynomials},
Mathematika \textbf{66} (2020), 395--415.
\doi{10.1112/mtk.12033}. Cited version \arp{1910.02832v2}.

\bibitem{FPois}
K.~Ford, \emph{Joint Poisson distribution of prime factors
in sets}, Math. Proc. Cambridge Philos. Soc.
\textbf{173} (2022), 189--200. \doi{10.1017/S0305004121000499}.
Cited version \arp{2006.12650v3}.

\bibitem{FShift}
K.~Ford, \emph{Poisson approximation of prime divisors of
shifted primes}, Int. Math. Res. Not. IMRN (2025), no. 7,
rnaf079. \doi{10.1093/imrn/rnaf079}.
Cited version \arp{2408.03803v4}.

\bibitem{GMPP}
L.~Grimmelt, J.~Merikoski, M.~Pandey and A.~Pascadi,
\emph{Primes and the M\"obius function over quadratic
polynomials}, 2026. \arp{2610.41356v1}.

\bibitem{Haddad}
T.~Haddad, \emph{Poisson--Dirichlet approximation for counting
integers with divisors in an interval}, 2026. \arp{2512.13669v3}.

\bibitem{Harman08}
G.~Harman, \emph{On values of $n^2+1$ free of large prime
factors}, Arch. Math. (Basel) \textbf{90} (2008), 239--245.
\doi{10.1007/s00013-007-2404-z}.

\bibitem{Harman}
G.~Harman, \emph{Two problems on the greatest prime factor
of $n^2+1$}, Acta Arith. \textbf{213} (2024), 273--287.
\doi{10.4064/aa230710-18-12}.

\bibitem{JT}
O.~J\"arviniemi and J.~Ter\"av\"ainen,
\emph{Gaussian almost primes in almost all narrow sectors},
Rev. Mat. Iberoam. \textbf{40} (2024), 1293--1350.
\doi{10.4171/RMI/1452}. Cited version \arp{2303.05822v2}.

\bibitem{Kang}
M.~Kang, \emph{Factor-count residues and Poisson--Dirichlet
limits for prime predecessors}, 2026.
\doi{10.5281/zenodo.23270419}.

\bibitem{KOP}
T.~Khale, C.~O'Kuhn, A.~Panidapu, A.~Sun and S.~Zhang,
\emph{A Bombieri--Vinogradov theorem for primes in short intervals
and small sectors}, J. Number Theory \textbf{229} (2021), 142--167.
\doi{10.1016/j.jnt.2021.04.004}. Cited version \arp{2008.09677v3}.

\bibitem{Kri}
N.~Krishnan, \emph{Effective statistics for quadratic congruences},
2026. \arp{2612.12934v1}.

\bibitem{Lin}
K.~Lin, \emph{Unconditional disjoint common-root pairing of
primes and $P_3$ almost-primes for $n^2+1$}, 2026.
\doi{10.5281/zenodo.24950483}.

\bibitem{MW}
J.~Marklof and M.~Welsh, \emph{Fine-scale distribution of
roots of quadratic congruences}, Duke Math. J. \textbf{172}
(2023), 2303--2364. \doi{10.1215/00127094-2022-0081}.
Cited version \arp{2105.02854v3}.

\bibitem{Martin}
G.~Martin, \emph{An asymptotic formula for the number of
smooth values of a polynomial}, J. Number Theory
\textbf{93} (2002), 108--182. \doi{10.1006/jnth.2001.2722}.
Cited version \arp{math/9909180v2}.

\bibitem{MR}
K.~Matom\"aki and M.~Radziwi\l\l,
\emph{Multiplicative functions in short intervals},
Ann. of Math. (2) \textbf{183} (2016), 1015--1056.
\doi{10.4007/annals.2016.183.3.6}. Cited version \arp{1501.04585v4}.

\bibitem{Maynard}
J.~Maynard, \emph{Primes in arithmetic progressions to large
moduli III: Uniform residue classes}, Mem. Amer. Math. Soc.
\textbf{306} (2025), no. 1544. \doi{10.1090/memo/1544}.
Cited version \arp{2006.08250v1}.

\bibitem{MV}
H.~L.~Montgomery and R.~C.~Vaughan,
\emph{The large sieve}, Mathematika \textbf{20} (1973), 119--134.
\doi{10.1112/S0025579300004708}.

\bibitem{Mounier}
A.~Mounier, \emph{Un crible minorant effectif pour les
entiers friables}, Acta Arith. \textbf{220} (2025),
121--159. \doi{10.4064/aa240514-8-4}.
Cited version \arp{2402.13198v3}.

\bibitem{OAI}
OpenAI, \emph{The Poisson--Dirichlet law for prime predecessors},
24 September 2026. \doi{10.83295/r6yb-rhj3}.

\bibitem{Reflected}
B.~Pouly, \emph{Reflected Liouville correlations and
joint smoothness laws}, 2026. \doi{10.5281/zenodo.24578924}.

\bibitem{Farey}
B.~Pouly, \emph{Both Liouville signs on monic quadratic
polynomials}, 2026. \doi{10.5281/zenodo.25442297}.

\bibitem{Quad}
B.~Pouly, \emph{Liouville signs and divisors in intervals
for quadratic values}, 2026. \doi{10.5281/zenodo.25447186}.

\bibitem{Sri}
A.~Srinivasan, \emph{Infinitely many sign changes of the Liouville
function on $X^2+D$}, Proc. Amer. Math. Soc. \textbf{150}
(2022), 3799--3809. \doi{10.1090/proc/15939}.
Cited version \arp{2104.15004v2}.

\bibitem{Ter}
J.~Ter\"av\"ainen, \emph{On the Liouville function at polynomial
arguments}, Amer. J. Math. \textbf{146} (2024), 1115--1167.
\doi{10.1353/ajm.2024.a932436}.
Cited version \arp{2010.07924v4}.

\bibitem{Wang}
L.~Wang, \emph{Three-point counting tensors for quadratic
polynomial values, sieve parity, and arithmetic tensor geometry},
2026. \href{https://hexagonmath.org/2612.02382v1}{Hexagon 2612.02382v1}.

\bibitem{Wilson}
C.~Wilson, \emph{Higher moments for polynomial Chowla},
Int. Math. Res. Not. IMRN (2025), no. 8, rnaf097.
\doi{10.1093/imrn/rnaf097}. Cited version \arp{2408.08726v2}.

\end{thebibliography}
\end{document}